\RequirePackage{iftex}
\ifPDFTeX
  \pdfoutput=1
  \input glyphtounicode
\fi
\documentclass[justified,notoc,twoside,nobib,nofonts]{tufte-handout}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\ifPDFTeX
  \usepackage[tracking]{microtype}
\else
  \usepackage{microtype}
\fi
\usepackage{amsmath,amssymb,mathtools}
\usepackage{amsthm,thmtools,thm-restate}
\usepackage[nomath,oldstylenums,nott]{kpfonts}

\DeclareTextFontCommand{\texttt}{\ttfamily\upshape}
\edef\KPbodyfamily{\rmdefault}
\renewcommand{\rmdefault}{zpltlf}
\usepackage{newpxmath}
\let\rmdefault\KPbodyfamily

\newcommand{\PaperHeading}{%
  \fontencoding{T1}\fontfamily{jkposn}%
  \fontseries{m}\fontshape{n}\selectfont}
\titleformat{\section}[hang]
  {\PaperHeading\fontsize{15}{18}\selectfont}
  {\thesection}{1em}{}
\titleformat{\subsection}[hang]
  {\PaperHeading\fontsize{13}{16}\selectfont}
  {\thesubsection}{1em}{}
\titleformat{\paragraph}[runin]
  {\PaperHeading}{\theparagraph}{1em}{}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\maketitle}{\LARGE\itshape\@title}
  {\PaperHeading\fontsize{22}{26}\selectfont\raggedright\@title}
  {}{\PackageError{gp49}{Title font patch failed}{}}
\patchcmd{\maketitle}{\@@author\@@date}{\@@date}
  {}{\PackageError{gp49}{Author block patch failed}{}}
\makeatother
\usepackage{booktabs,array,enumitem,needspace}
\usepackage{tikz}
\usetikzlibrary{calc,arrows.meta}
\definecolor{ink}{HTML}{174D56}
\definecolor{accent}{HTML}{9B3815}
\definecolor{matchone}{RGB}{30,86,151}
\definecolor{matchtwo}{RGB}{177,83,18}
\definecolor{matchthree}{RGB}{21,119,85}
\usepackage[numbers,square]{natbib}
\usepackage{xurl,hyperref,cleveref}
\setkeys[tufte]{common}{caption=raggedright}
\AtBeginDocument{\fontsize{12}{15}\selectfont}
\declaretheorem[name=Theorem,numberwithin=section]{theorem}
\declaretheorem[name=Proposition,sibling=theorem]{proposition}
\declaretheorem[name=Lemma,sibling=theorem]{lemma}
\declaretheorem[name=Corollary,sibling=theorem]{corollary}
\declaretheorem[name=Conjecture,sibling=theorem]{conjecture}
\declaretheorem[name=Definition,sibling=theorem,style=definition]{definition}
\AtBeginDocument{%
}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,itemsep=2pt,topsep=4pt}
\crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{conjecture}{Conjecture}{Conjectures}
\crefname{definition}{Definition}{Definitions}
\crefname{section}{Section}{Sections}
\crefname{figure}{Figure}{Figures}
\crefname{table}{Table}{Tables}
\crefname{appendix}{Appendix}{Appendices}
\setcitestyle{numbers,square}
\makeatletter
\newcommand{\bothcite}[2][0cm]{%
  \citep{#2}\sidenote[][#1]{\raggedright\csname paper@#2\endcsname}%
  \@gp@cite@space}
\def\@gp@cite@space{\@ifnextchar.{\@gp@cite@halfspace}{\@gp@cite@comma}}
\def\@gp@cite@comma{\@ifnextchar,{\@gp@cite@halfspace}{\@gp@cite@semicolon}}
\def\@gp@cite@semicolon{\@ifnextchar;{\@gp@cite@halfspace}{\@gp@cite@colon}}
\def\@gp@cite@colon{\@ifnextchar:{\@gp@cite@halfspace}{\@gp@cite@exclamation}}
\def\@gp@cite@exclamation{\@ifnextchar!{\@gp@cite@halfspace}{\@gp@cite@question}}
\def\@gp@cite@question{\@ifnextchar?{\@gp@cite@halfspace}{\@gp@cite@openparen}}
\def\@gp@cite@openparen{\@ifnextchar({\@gp@cite@halfspace}{\@gp@cite@closeparen}}
\def\@gp@cite@closeparen{\@ifnextchar){\@gp@cite@halfspace}{\@gp@cite@bracket}}
\def\@gp@cite@bracket{\@ifnextchar]{\@gp@cite@halfspace}{\@gp@cite@normalspace}}
\def\@gp@cite@halfspace{\nobreak\hskip.5\fontdimen2\font\relax}
\def\@gp@cite@normalspace{\nobreak\space}

\newbox\@gp@marginoverlay
\newdimen\@gp@obht
\newdimen\@gp@obdp
\def\@addmarginpar{\@next\@marbox\@currlist{\@cons\@freelist\@marbox
    \@cons\@freelist\@currbox}\@latexbug\@tempcnta\@ne
    \if@twocolumn
        \if@firstcolumn \@tempcnta\m@ne \fi
    \else
      \if@mparswitch
         \ifodd\c@page \else\@tempcnta\m@ne \fi
      \fi
      \if@reversemargin \@tempcnta -\@tempcnta \fi
    \fi
    \ifnum\@tempcnta <\z@  \global\setbox\@marbox\box\@currbox \fi
    \@tempdima\@mparbottom
    \advance\@tempdima -\@pageht
    \advance\@tempdima\ht\@marbox
    \ifdim\@tempdima >\z@
      \@latex@warning@no@line {Marginpar on page \thepage\space moved}%
    \else
      \@tempdima\z@
    \fi
    \global\@mparbottom\@pageht
    \global\advance\@mparbottom\@tempdima
    \global\advance\@mparbottom\dp\@marbox
    \global\advance\@mparbottom\marginparpush
    \advance\@tempdima -\ht\@marbox
    \global\setbox \@marbox
                   \vbox {\vskip \@tempdima
                          \box \@marbox}%
    \global \ht\@marbox \z@
    \global \dp\@marbox \z@
    \global\setbox\@gp@marginoverlay=\vbox{%
      \offinterlineskip
      \ifvoid\@gp@marginoverlay\else\unvbox\@gp@marginoverlay\fi
      \vbox to\z@{%
        \vskip\@pageht
        \hb@xt@\columnwidth{%
          \ifnum\@tempcnta >\z@
            \hskip\columnwidth \hskip\marginparsep
          \else
            \hskip-\marginparsep \hskip-\marginparwidth
          \fi
          \box\@marbox \hss}%
        \vss}%
    }%
    \kern -\@pagedp
    \nointerlineskip
    \hbox{\vrule \@height\z@ \@width\z@ \@depth\@pagedp}}

\newdimen\@gp@topht
\pretocmd{\@cflt}{\@gp@obht=\ht\@outputbox \advance\@gp@obht\dp\@outputbox}{}%
  {\PackageError{gp49}{Top-float height pre-patch failed}{}}
\apptocmd{\@cflt}{\@gp@topht=\ht\@outputbox \advance\@gp@topht\dp\@outputbox
  \advance\@gp@topht-\@gp@obht}{}%
  {\PackageError{gp49}{Top-float height post-patch failed}{}}
\pretocmd{\@makecol}{\@gp@topht=\z@}{}%
  {\PackageError{gp49}{Margin overlay reset failed}{}}
\apptocmd{\@makecol}{%
  \ifvoid\@gp@marginoverlay\else
    \@gp@obht=\ht\@outputbox
    \@gp@obdp=\dp\@outputbox
    \setbox\@outputbox=\vbox to\@gp@obht{%
      \box\@outputbox
      \nointerlineskip
      \kern-\@gp@obht
      \kern-\@gp@obdp
      \ifPDFTeX\pdfliteral{q Q}\fi
      \vskip\@gp@topht
      \box\@gp@marginoverlay
      \vss
    }%
  \fi
}{}{\PackageError{gp49}{Margin overlay patch failed}{}}
\makeatother

\makeatletter
\newcount\@gp@parno
\newcount\@gp@maxpar
\newcount\@gp@oldnpar
\newcount\@gp@gen
\newcount\@gp@minwide \@gp@minwide=3000
\newcount\@gp@ratio
\newcount\@gp@i \newcount\@gp@j \newcount\@gp@s
\newcount\@gp@sum
\newcount\@gp@level
\newdimen\@gp@overhang
\newbox\@gp@ibox
\newif\if@gp@adaptive
\newif\if@gp@mainpar
\newif\if@gp@widebase
\newif\if@gp@wantwide
\newif\if@gp@openpar
\newcommand{\gpheadshift}{\ifdim\@mparbottom>\z@\hskip\@gp@overhang\fi}
\newcommand{\narrowmeasure}{\par\global\@gp@adaptivefalse}
\newcommand{\adaptivemeasure}{\par\global\@gp@adaptivetrue}
\newcommand{\@gp@setgen}[1]{\global\@gp@gen=#1\relax}
\newcommand{\@gp@npar}[1]{\global\@gp@oldnpar=#1\relax}
\newcommand{\@gp@flag}[1]{\global\@namedef{@gp@np@#1}{}}
\newcommand{\@gp@pn}[1]{\global\@namedef{@gp@pn@#1}{}}
\newcommand{\@gp@pb}[2]{\global\@namedef{@gp@pb@#1}{#2}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@pe}[2]{\global\@namedef{@gp@pe@#1}{#2}}
\newcommand{\@gp@rec}[4]{%
  \global\@namedef{@gp@rw@#1}{#2}\global\@namedef{@gp@rb@#1}{#3}%
  \global\@namedef{@gp@rl@#1}{#4}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@notehere}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@gp@parno}}\fi}
\newcommand{\@gp@notepage}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\AtBeginDocument{%
  \let\@gp@addmarginpar\@addmarginpar
  \def\@addmarginpar{\@gp@notepage\@gp@addmarginpar}}
\newcommand{\@gp@floatpage}{%
  \if@filesw\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\apptocmd{\@floatboxreset}{\@gp@floatpage}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: float patch failed}{}}
\newcommand{\@gp@noteup}[1]{%
  \begingroup
  \@tempdima=#1\relax
  \ifdim\@tempdima<\z@
    \@tempcnta=\@gp@parno
    \@whiledim\@tempdima<\z@\do{%
      \advance\@tempcnta\m@ne
      \ifnum\@tempcnta<\@ne \@tempdima=\z@
      \else
        \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@tempcnta}}\fi
        \@tempcntb=\@ne
        \ifcsname @gp@rl@\the\@tempcnta\endcsname
          \@tempcntb=\csname @gp@rl@\the\@tempcnta\endcsname\relax
        \fi
        \ifnum\@tempcntb<\@ne \@tempcntb=\@ne \fi
        \advance\@tempdima\@tempcntb\baselineskip
      \fi}%
  \fi
  \endgroup}
\pretocmd{\@savemarbox}{\@gp@notehere}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: margin note patch failed}{}}
\expandafter\pretocmd\csname\string\@footnotetext\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: sidenote patch failed}{}}
\expandafter\pretocmd\csname\string\marginnote\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: marginnote patch failed}{}}
\def\@textbottom{%
  \ifdim\@mparbottom>\z@ \vskip\z@\@plus.0001fil\@minus1fil
  \else \vskip\z@\@plus.0001fil \fi}
\newcommand{\@gp@scanpages}{%
  \@gp@i=\@ne
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@ifundefined{@gp@pb@\the\@gp@i}{}{%
      \@tempcnta=\@nameuse{@gp@pb@\the\@gp@i}\relax
      \@tempcntb=\@tempcnta
      \@ifundefined{@gp@pe@\the\@gp@i}{%
        \@ifundefined{@gp@pb@\the\numexpr\@gp@i+1\relax}{}{%
          \@tempcntb=\@nameuse{@gp@pb@\the\numexpr\@gp@i+1\relax}\relax}%
      }{\@tempcntb=\@nameuse{@gp@pe@\the\@gp@i}\relax}%
      \ifnum\@tempcntb>\numexpr\@tempcnta+3\relax
        \@tempcntb=\numexpr\@tempcnta+3\relax
      \fi
      \@whilenum\@tempcnta<\numexpr\@tempcntb+1\relax\do{%
        \@ifundefined{@gp@pn@\the\@tempcnta}{}{%
          \global\@namedef{@gp@pt@\the\@gp@i}{}}%
        \advance\@tempcnta\@ne}}%
    \advance\@gp@i\@ne}}
\newcommand{\@gp@closerun}{%
  \ifnum\@gp@s>\z@
    \ifnum\@gp@sum<\numexpr\@gp@minwide-\ifnum\@gp@gen>\@ne 300\else 0\fi\relax
      \@gp@j=\@gp@s
      \@whilenum\@gp@j<\@gp@i\do{%
        \global\@namedef{@gp@sn@\the\@gp@j}{}\advance\@gp@j\@ne}%
    \fi
  \fi
  \@gp@s=\z@ \@gp@sum=\z@}
\newcommand{\@gp@scanruns}{%
  \@gp@i=\@ne \@gp@s=\z@ \@gp@sum=\z@
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@tempswafalse
    \@ifundefined{@gp@np@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@pt@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@rb@\the\@gp@i}{}{%
      \ifnum\@nameuse{@gp@rb@\the\@gp@i}=\@ne \@tempswatrue\fi}%
    \ifnum\@gp@gen>\@ne
      \@ifundefined{@gp@rw@\the\@gp@i}{\@tempswatrue}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\z@ \@tempswatrue\fi}%
    \fi
    \if@tempswa
      \@gp@closerun
    \else
      \ifnum\@gp@s=\z@ \@gp@s=\@gp@i \fi
      \@ifundefined{@gp@rl@\the\@gp@i}{}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\@ne
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*\@gp@ratio\relax
        \else
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*100\relax
        \fi}%
    \fi
    \advance\@gp@i\@ne}%
  \@gp@closerun}
\AtBeginDocument{%
  \@gp@overhang=\dimexpr\marginparwidth+\marginparsep\relax
  \@gp@ratio=\numexpr\dimexpr\textwidth+\@gp@overhang\relax*100/\textwidth\relax
  \@gp@scanpages \@gp@scanruns
  \if@filesw
    \immediate\write\@auxout{\string\@gp@setgen{\ifnum\@gp@gen<\@ne 1\else 2\fi}}%
  \fi}
\AtEndDocument{%
  \if@filesw
    \immediate\write\@auxout{\string\@gp@npar{\the\@gp@parno}}%
    \ifnum\@gp@parno=\@gp@oldnpar\else
      \immediate\write\@auxout{\string\@gp@setgen{1}}%
    \fi
  \fi}
\AddToHook{cmd/section/before}{\global\@gp@adaptivetrue}
\AddToHook{para/before}{%
  \ifinner\@gp@mainparfalse\else
    \@gp@mainpartrue\global\advance\@gp@parno\@ne
  \fi}
\AddToHook{para/begin}{%
  \if@gp@mainpar
    \@gp@mainparfalse
    \@gp@wantwidefalse
    \gdef\@gp@bound{1}%
    \if@gp@adaptive
      \@gp@wantwidetrue
      \gdef\@gp@bound{0}%
      \ifnum\@gp@gen=\z@ \@gp@wantwidefalse \fi
      \@ifundefined{@gp@np@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@pt@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@sn@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \ifnum\@gp@gen>\@ne
        \@ifundefined{@gp@rw@\the\@gp@parno}{\@gp@wantwidefalse}{%
          \ifnum\@nameuse{@gp@rw@\the\@gp@parno}=\z@ \@gp@wantwidefalse\fi}%
      \fi
      \ifdim\dimexpr\pagetotal+3pt\relax<\@mparbottom
        \@gp@wantwidefalse \gdef\@gp@bound{1}%
      \fi
    \fi
    \xdef\@gp@cur{{\the\@gp@parno}{\if@gp@wantwide1\else0\fi}{\@gp@bound}}%
    \global\@gp@openpartrue
    \global\@gp@level=\currentgrouplevel
    \if@filesw
      \setbox\@gp@ibox\lastbox
      \edef\@gp@tmp{\write\@auxout{\string\@gp@pb{\the\@gp@parno}{\noexpand\the\c@page}}}%
      \@gp@tmp
      \ifvoid\@gp@ibox\else\box\@gp@ibox\fi
    \fi
    \if@gp@wantwide
      \if@gp@widebase\else
        \advance\hsize\@gp@overhang \advance\linewidth\@gp@overhang
        \@gp@widebasetrue
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \else
      \if@gp@widebase
        \advance\hsize-\@gp@overhang \advance\linewidth-\@gp@overhang
        \@gp@widebasefalse
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \fi
  \fi}
\AddToHook{para/end}{%
  \if@gp@openpar
    \ifnum\currentgrouplevel=\@gp@level
      \ifnum\lastnodetype>\m@ne
        \if@filesw
          \unskip
          \edef\@gp@tmp{\write\@auxout{\string\@gp@pe{\the\@gp@parno}{\noexpand\the\c@page}}}%
          \@gp@tmp
        \fi
      \fi
    \fi
  \fi}
\AddToHook{para/after}{%
  \ifinner\else
    \if@gp@openpar
      \global\@gp@openparfalse
      \if@filesw
        \edef\@gp@lines{\the\prevgraf}
        \immediate\write\@auxout{\string\@gp@rec\@gp@cur{\@gp@lines}}%
      \fi
    \fi
  \fi}
\makeatother
\expandafter\def\csname paper@AGLM19\endcsname{%
  Mari\'en Abreu, Jan Goedgebeur, Domenico Labbate and Giuseppe Mazzuoccolo.
  \href{https://doi.org/10.1002/jgt.22462}{\emph{Colourings of cubic graphs inducing isomorphic monochromatic subgraphs}}.
  J.~Graph Theory \textbf{92}(4) (2019), 415--444.}
\expandafter\def\csname paper@BB24\endcsname{%
  J\'anos Bar\'at and Zolt\'an L. Bl\'azsik.
  \href{https://ajc.maths.uq.edu.au/pdf/88/ajc_v88_p052.pdf}{\emph{Quest for graphs of Frank number~$3$}}.
  Australas. J.~Combin. \textbf{88}(1) (2024), 52--76.}
\expandafter\def\csname paper@BL16\endcsname{%
  Amir Ban and Nati Linial.
  \href{https://doi.org/10.1002/jgt.21909}{\emph{Internal partitions of regular graphs}}.
  J.~Graph Theory \textbf{83}(1) (2016), 5--18.}
\expandafter\def\csname paper@CH67\endcsname{%
  Gary Chartrand and Frank Harary.
  \href{https://www.numdam.org/item/AIHPB_1967__3_4_433_0/}{\emph{Planar permutation graphs}}.
  Ann. Inst. H. Poincar\'e Sect.~B \textbf{3}(4) (1967), 433--438.}
\expandafter\def\csname paper@F02\endcsname{%
  Herbert Fleischner.
  \href{https://doi.org/10.1016/S0012-365X(01)00076-0}{\emph{Bipartizing matchings and Sabidussi's compatibility conjecture}}.
  Discrete Math. \textbf{244}(1--3) (2002), 77--82.}
\expandafter\def\csname paper@GMR25\endcsname{%
  Jan Goedgebeur, Edita M\'a\v{c}ajov\'a and Jarne Renders.
  \href{https://doi.org/10.1016/j.ejc.2025.104127}{\emph{The Frank number and nowhere-zero flows on graphs}}.
  European J.~Combin. \textbf{126} (2025), 104127.
  Numbering follows \href{https://arxiv.org/abs/2305.02133v4}{arXiv:2305.02133v4}.}
\expandafter\def\csname paper@GRV26\endcsname{%
  Jan Goedgebeur, Jarne Renders and Steven Van Overberghe.
  \href{https://doi.org/10.1090/mcom/4247}{\emph{Generation of cycle permutation graphs and permutation snarks}}.
  Math. Comp., published online (2026).}
\expandafter\def\csname paper@HS21\endcsname{%
  Florian H\"orsch and Zolt\'an Szigeti.
  \href{https://doi.org/10.1016/j.ejc.2020.103292}{\emph{Connectivity of orientations of $3$-edge-connected graphs}}.
  European J.~Combin. \textbf{94} (2021), 103292.}
\expandafter\def\csname paper@LRSS22\endcsname{%
  Carlos V. G. C. Lima, Dieter Rautenbach, U\'everton S. Souza and Jayme L. Szwarcfiter.
  \href{https://doi.org/10.1007/s10479-021-03966-9}{\emph{On the computational complexity of the bipartizing matching problem}}.
  Ann. Oper. Res. \textbf{316}(2) (2022), 1235--1256.}
\expandafter\def\csname paper@T20\endcsname{%
  Michael Tarsi.
  \href{https://doi.org/10.1002/jgt.22543}{\emph{Bounded-excess flows in cubic graphs}}.
  J.~Graph Theory \textbf{95}(1) (2020), 138--159.}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\set}[1]{\{#1\}}
\newcommand{\subhd}[1]{\par\Needspace{4\baselineskip}\smallskip\noindent\textit{#1.}\enspace}
\crefname{equation}{}{}
\allowdisplaybreaks[2]
\newcommand{\fn}{\operatorname{fn}}
\newcommand{\divg}{\operatorname{div}}
\newcommand{\cut}[1]{\delta(#1)}
\newcommand{\goA}{\xrightarrow{A}}
\newcommand{\goAi}{\xrightarrow{A^{-1}}}
\newcommand{\goB}{\xrightarrow{B}}
\newcommand{\goBi}{\xrightarrow{B^{-1}}}
\newcommand{\goS}{\xrightarrow{\,*\,}}
\newcommand{\bmR}{\mathcal R}
\newcommand{\bmS}{\mathcal S}
\newcommand{\bmA}{\mathcal A}
\newcommand{\bmB}{\mathcal B}
\newcommand{\bmpar}{\varepsilon}
\newcommand{\bmw}{\mathsf w}
\newcommand{\bme}{\mathsf e}
\newcommand{\bmone}[1]{[\,#1\,]}

\title[Graph Puzzles IV.9-preview: Frank number and bipartizing matchings]{Graph Puzzles IV.9-preview: Frank number and bipartizing matchings of cycle permutation graphs}
\author{Nikolay Ulyanov + AI-Slop}
\date{29 December 2026}
\hypersetup{
  pdftitle={Graph Puzzles IV.9-preview: Frank number and bipartizing matchings of cycle permutation graphs},
  pdfauthor={Nikolay Ulyanov + AI-Slop},
  colorlinks=true,
  linkcolor=blue!50!black,
  citecolor=blue!50!black,
  urlcolor=blue!50!black
}
\begin{document}
\selectlanguage{english}
\maketitle
Nikolay Ulyanov\textsuperscript{*} + AI-Slop%
\marginnote{\textsuperscript{*}{\scriptsize\href{mailto:ulyanick@gmail.com}{ulyanick@gmail.com}}}\par

\begin{abstract}
\noindent\newthought{Abstract. }
A cycle permutation graph is a simple cubic graph whose vertices are covered by two
disjoint induced circuits. We prove three results on these graphs. First,
every cycle permutation graph other than the Petersen graph has Frank number
two: it has two strong orientations such that every edge can be deleted from
at least one of them without loss of strong connectivity. Given the two circuits, we find such a pair in linear time. This confirms a conjecture of
Goedgebeur, M\'a\v{c}ajov\'a and Renders for cycle permutation graphs and
answers a question of Bar\'at and Bl\'azsik on permutation snarks. Second,
every cycle permutation graph $G$ on $2n$ vertices other than the Petersen
graph has a matching $M$ of size $n-1$ such that $G-M$ is bipartite and has a
perfect matching. For a permutation snark the number of vertices missed by
$M$ equals the oddness, which is the least possible number. The proof draws
the two cyclic orders of the spokes on the integer grid and finds $M$ along
two staircases. Third, in a permutation snark other than the Petersen graph
the two matchings can be chosen so that two signed edge assignments built
from them have weight at least two in each direction across every edge cut.
The orientations given by these assignments have the property required in
the first result, and one of them has outdegree one on one class and
outdegree two on the other class of a $2$-bisection.
\end{abstract}
\noindent\rule{\linewidth}{0.4pt}

\Needspace{7\baselineskip}
\section{Introduction}

\narrowmeasure
Graphs are finite and simple. A \emph{circuit} is a connected $2$-regular
subgraph. An orientation of a graph is \emph{strong} if every vertex can be
reached from every other vertex along a directed path. An edge is
\emph{deletable} in a strong orientation if the orientation remains strong
after the deletion of its arc. H\"orsch and Szigeti~\bothcite{HS21} defined
the \emph{Frank number} $\fn(G)$ of a $3$-edge-connected graph $G$ as the
least number $k$ for which $G$ has $k$ strong orientations such that every
edge is deletable in at least one of them. They proved that $\fn(G)\le7$ for
every $3$-edge-connected graph $G$ and that the Petersen graph has Frank
number~$3$ \citep[Theorems~2 and~6]{HS21}. Every $3$-edge-connected cubic
graph has Frank number at least~$2$, because in a strong orientation each
vertex of degree three has a single entering arc or a single leaving arc,
and this arc is not deletable.

Goedgebeur, M\'a\v{c}ajov\'a and Renders~\bothcite{GMR25} lowered the general
bound to $\fn(G)\le4$ and proved that $\fn(G)=2$ for every $3$-edge-connected
$3$-edge-colourable cubic graph $G$ \citep[Theorems~1 and~2]{GMR25}. A graph
is \emph{cyclically $k$-edge-connected} if every edge cut whose two sides
both contain circuits has at least $k$ edges. By a computer search, the
Petersen graph is the only cyclically $4$-edge-connected cubic graph with no
$3$-edge-colouring and at most $36$ vertices whose Frank number differs
from~$2$ \citep[Proposition~2]{GMR25}.
This led them to the following conjecture.

\begin{conjecture}[Goedgebeur, M\'a\v{c}ajov\'a and Renders
{\citep[Conjecture~1]{GMR25}}]\label{conj:gmr}
The Petersen graph is the only cyclically $4$-edge-connected graph with Frank
number greater than~$2$.
\end{conjecture}

A \emph{cycle permutation graph} is a cubic graph $G$ whose vertex set is the
union of two disjoint sets that induce circuits, the \emph{rims} $A$ and $B$.
The remaining edges form a perfect matching between the rims and are called
\emph{spokes}. The rims have the same length $n$, so $G$ has $2n$ vertices.
The two ends of a spoke receive the same \emph{label}, and $A_u$ and $B_u$
denote the vertices with label $u$ on $A$ and on $B$. Each rim induces a
cyclic order of the $n$ labels, and these two cyclic orders determine $G$.
The construction goes back to Chartrand and Harary~\bothcite{CH67}. A cycle
permutation graph with no $3$-edge-colouring is a \emph{permutation snark}.
The Petersen graph is the smallest one, and Goedgebeur, Renders and
Van Overberghe~\bothcite{GRV26} generated all permutation snarks with at most
$46$ vertices. Bar\'at and Bl\'azsik~\bothcite{BB24} proved that the
generalised Petersen graphs $GP(2s+1,s)$ with $s\ge3$, which are cycle
permutation graphs, have Frank number~$2$, and they asked whether every
permutation snark has Frank number~$2$ \citep[Theorem~7.2 and
Question~8.5]{BB24}.
Our first theorem settles this question for all cycle permutation graphs.

\begin{theorem}\label{thm:frank}
Every cycle permutation graph $G$ other than the Petersen graph has Frank
number~$2$. Given the two rims of $G$, two strong orientations in which
every edge is deletable in at least one of them can be found in
$O(\abs{V(G)})$ time.
\end{theorem}

Thus \Cref{conj:gmr} holds for cycle permutation graphs, and the Petersen
graph is the only permutation snark whose Frank number differs from~$2$. For
$3$-edge-colourable graphs the first assertion of \Cref{thm:frank} is a case
of the theorem of Goedgebeur, M\'a\v{c}ajov\'a and Renders quoted above. Our
construction treats $3$-edge-colourable graphs and permutation snarks alike,
and the algorithm never tests whether a $3$-edge-colouring exists.

We call two strong orientations a \emph{Frank pair} if every edge is
deletable in at least one of them. The proof of \Cref{thm:frank} follows the
flow method of~\citep{GMR25}. A \emph{signed edge assignment} on a graph $G$
assigns an integer $f(u,v)$ to each ordered pair of adjacent vertices, with
$f(v,u)=-f(u,v)$. The \emph{weight} of the edge $uv$ is $\abs{f(u,v)}$, and
the edge is directed from $u$ to $v$ if $f(u,v)>0$. The \emph{support} of
$f$ consists of the edges of non-zero weight. Let $F$ and $U$ be signed edge
assignments with values in $\set{-1,0,1}$ whose supports cover all edges,
and put
\[
  f=F+2U,\qquad g=2F-U .
\]
Every edge has weight one in exactly one of $f$ and $g$. If the orientations
defined by $f$ and by $g$ are strong and every edge of weight one is
deletable, they form a Frank pair. In a cycle permutation graph with rims of
odd length we choose a spoke, the root spoke. Let $J$ be the perfect matching
that consists of the root spoke and of every second edge of each rim,
starting at distance one from the root spoke, and let $F$ be a cyclic
direction of the complementary $2$-factor $K$. If the two ends of the root
spoke lie on different circuits of $K$, these are the only odd circuits of
$K$. For $U$ we take $J$ together with a matching $T$ of $K$ that covers all
but two vertices. Then $U$ is the union of a path joining these two vertices
and of circuits, and \Cref{fr:marks} gives a condition on the directions next
to the two ends of the path under which a Frank pair arises. The simplest
choice of $T$ consists of all spokes other than the root spoke, and it
succeeds unless the root is blocked in the sense of \Cref{fr:sec-marks}. In
general we compare, for labels consecutive on one rim, their distances on the
other rim. We find either a root that is not blocked or a root for which a
matching $T$ containing one, two or three spokes succeeds
(\Cref{fr:sec-disp,fr:sec-max}).

Our second result concerns matchings. Deleting a set of edges from a graph
leaves all vertices in place. A matching $M$ of a graph $G$ is
\emph{bipartizing} if $G-M$ is bipartite. This is the notion studied by
Lima, Rautenbach, Souza and Szwarcfiter~\bothcite{LRSS22}. Fleischner's
bipartizing matchings~\bothcite{F02} are defined relative to a dominating
circuit of a cubic graph and form a different notion. The \emph{oddness}
$\omega(G)$ of a bridgeless cubic graph $G$ is the least number of odd
circuits in a $2$-factor of $G$. Let $M$ be a bipartizing matching of $G$
such that $G-M$ has a perfect matching $L$. Then $G-L$ is a $2$-factor that
contains $M$, and each of its odd circuits contains a vertex missed by $M$.
So $M$ misses at least $\omega(G)$ vertices. A \emph{snark} is a cyclically
$4$-edge-connected cubic graph of girth at least five with no
$3$-edge-colouring. We propose the following conjecture, in which this bound
is attained.

\begin{conjecture}\label{conj:matching}
Every snark $G$ other than the Petersen graph has a matching $M$ that misses
exactly $\omega(G)$ vertices such that $G-M$ is bipartite and has a perfect
matching.
\end{conjecture}

Our second theorem gives a bipartizing matching that misses two vertices in
every cycle permutation graph other than the Petersen graph.

\begin{theorem}\label{thm:matching}
Let $G$ be a cycle permutation graph on $2n$ vertices other than the Petersen
graph. Then $G$ has a matching $M$ of size $n-1$ such that $G-M$ is bipartite
and has a perfect matching. Given the two rims of $G$, the matching $M$ and a
perfect matching of $G-M$ can be found in $O(n)$ time. The Petersen graph has
no matching $M$ of size four for which $G-M$ is bipartite.
\end{theorem}

For permutation snarks \Cref{thm:matching} has the following consequence.

\begin{corollary}\label{cor:oddness}
Let $G$ be a permutation snark other than the Petersen graph, and let $M$ be
a matching as in \Cref{thm:matching}. Then $\omega(G)=2$, and $M$ misses
exactly $\omega(G)$ vertices. For every perfect matching $L$ of $G-M$ the
$2$-factor $G-L$ has exactly two odd circuits, and each of them contains one
of the two vertices missed by $M$.
\end{corollary}

Every permutation snark is cyclically $4$-edge-connected and has girth at
least five~\citep{GRV26}, so \Cref{conj:matching} holds for permutation
snarks. In a
$3$-edge-colourable cubic graph two of the colour classes serve as $M$ and
$L$.

A \emph{$2$-bisection} of a cubic graph is a partition of its vertices into
two classes of equal size such that every component of the subgraph induced
by a class has at most two vertices. Let $M$ be as in \Cref{thm:matching}.
The two classes of a bipartition of $G-M$ have equal size, because $G-M$ has
a perfect matching, and every edge inside a class belongs to $M$. So the two
classes form a $2$-bisection. Abreu, Goedgebeur, Labbate and
Mazzuoccolo~\bothcite{AGLM19} proved that every cycle permutation graph other
than the Petersen graph has a $2$-bisection \citep[Theorem~2.12]{AGLM19}, and
the Petersen graph has none, as Ban and Linial~\bothcite{BL16} observed.

The proof of \Cref{thm:matching} looks for a sequence of distinct labels in
which consecutive labels are adjacent alternately on the two rims. The rim
edges joining consecutive labels of the sequence and the spokes at all other
labels form a matching of size $n-1$. When $n$ is odd and no two labels are
adjacent on both rims, the sequences of three labels satisfying
\eqref{bm:eq:test} are the good configurations
of~\citep[Definition~2.7]{AGLM19}. If no sequence of three labels gives a
bipartizing matching, the two cyclic orders satisfy parity relations that
allow us to draw them on the integer grid: the labels are written at certain
points of $\mathbb Z^2$, periodically, so that horizontal neighbours are
consecutive on one rim and vertical neighbours on the other
(\Cref{bm:sec:grid}). A pair of staircases in this grid then gives the
sequence (\Cref{bm:sec:staircases,bm:sec:path,bm:sec:signs}). One family of
grids, in which every point of $\mathbb Z^2$ carries a label, is treated
separately, and its smallest member is the Petersen graph
(\Cref{bm:sec:end}).

Our third result gives both structures at once. For a signed edge assignment
$f$ and a set $X$ of vertices, the weight of $f$ \emph{leaving} $X$ is the
total weight of the edges directed from $X$ to its complement, and the weight
\emph{entering} $X$ is the weight leaving the complement of $X$. We say that
$f$ has \emph{weight at least two in each direction across every cut} if the
weight leaving $X$ is at least two for every non-empty proper subset $X$ of
$V(G)$. We propose the following conjecture.

\Needspace{4\baselineskip}
\begin{conjecture}\label{conj:joint}
Let $G$ be a cyclically $4$-edge-connected cubic graph on $N$ vertices other
than the Petersen graph. Then $G$ has signed edge assignments $F$ and $U$
with values in $\set{-1,0,1}$, with at most $N$ edges in the support of $F$
and at most $N+\omega(G)/2$ edges in the support of $U$, such that each of
$F+2U$ and $2F-U$ has weight at least two in each direction across every cut.
\end{conjecture}

For permutation snarks the following theorem gives such a pair, built from a
matching $M$ as in \Cref{thm:matching} and a perfect matching $L$ of $G-M$.

\begin{theorem}\label{thm:joint}
Let $G$ be a permutation snark on $2n$ vertices other than the Petersen
graph. Then $G$ has a matching $M$ of size $n-1$ and a perfect matching $L$
of $G-M$ such that $G-M$ is bipartite, and there are a bipartition of $G-M$
into black and white vertices and a cyclic direction of each circuit of the
$2$-factor $G-L$ with the following property. Let $F$ have value $1$ along
each arc of $G-L$ and value $0$ on $L$. Let $U$ have value $1$ along each
edge of $L$ directed from its black end to its white end, value $1$ along
each other edge of $G-M$ directed from its white end to its black end, and
value $0$ on $M$. Then each of $F+2U$ and $2F-U$ has weight at least two in
each direction across every cut.
\end{theorem}

The supports of $F$ and $U$ have $2n$ and $2n+1$ edges, and $\omega(G)=2$,
so \Cref{conj:joint} holds for permutation snarks. For a $3$-edge-connected
$3$-edge-colourable cubic graph the assignments $F$ and $U$ used
in~\citep{GMR25} have the required properties (\Cref{pre:colour}).
For permutation snarks the pair of \Cref{thm:joint} gives a Frank pair and a
$2$-bisection at the same time.

\begin{corollary}\label{jt:cor}
Let $G$ be a permutation snark other than the Petersen graph, and let $F$ and
$U$ be as in \Cref{thm:joint}. Then the orientations defined by $F+2U$ and by
$2F-U$ form a Frank pair. In the second of them every black vertex has
outdegree one and every white vertex has outdegree two, and the black and
the white vertices form a $2$-bisection of $G$.
\end{corollary}

Tarsi~\bothcite{T20} calls a $2$-bisection \emph{orientable} if some
orientation of the graph has outdegree one at every vertex of one class and
outdegree two at every vertex of the other. In his terminology this is an orientable
$4$-weak bisection, and he conjectured that every connected cubic graph with a perfect
matching other than the Petersen graph has one \citep[Conjecture~44]{T20}.
By \Cref{jt:cor} this holds for permutation snarks, with an orientation that
belongs to a Frank pair. \Cref{jt:cor} also gives a second proof that these
graphs have Frank number~$2$. The proof in
\Cref{fr:sec-marks,fr:sec-disp,fr:sec-max,fr:sec-alg} uses no matching of
this kind and yields the linear-time algorithm.

For assignments $F$ and $U$ obtained from matchings $M$ and $L$ as in
\Cref{thm:joint}, the condition on cuts can fail only on a cyclic edge cut
with four edges that separates the two vertices missed by $M$
(\Cref{jt:lem:cuts}). For cyclically $5$-edge-connected permutation snarks
\Cref{thm:joint} therefore follows from \Cref{thm:matching}. In general we
argue by induction. A cyclic edge cut with four edges corresponds to a set of
labels that are consecutive on both rims. Removing a smallest such set of
even size gives a smaller permutation snark $H$. Matchings and directions for
$H$ extend to $G$ if $H$ is not the Petersen graph, and in the remaining case
we give the matchings explicitly (\Cref{sec:joint}).

\Cref{sec:pre} collects the facts on cuts and signed edge assignments used
throughout. \Cref{fr:sec-marks,fr:sec-disp,fr:sec-max,fr:sec-alg} prove
\Cref{thm:frank}, and
\Cref{sec:matching,bm:sec:grid,bm:sec:staircases,bm:sec:path,bm:sec:signs,bm:sec:end}
prove \Cref{thm:matching} and \Cref{cor:oddness}. \Cref{sec:joint} proves
\Cref{thm:joint} and \Cref{jt:cor}.

\adaptivemeasure

\section{Cuts and signed edge assignments}\label{sec:pre}

This section collects facts on orientations and edge cuts that are used
in all later constructions. Throughout, $\cut X$ is the set of edges with
exactly one end in a vertex set $X$. When we speak of the cut $\cut X$, the
set $X$ is non-empty and proper, and $X$ and its complement are the
\emph{shores} of the cut. A cut is \emph{cyclic} if both shores induce
subgraphs containing circuits. Thus a graph is cyclically $k$-edge-connected
exactly when each of its cyclic cuts has at least $k$ edges.

\subhd{Strong orientations}
An \emph{exit} of $X$ in an orientation is an arc from $X$ to its
complement, and an \emph{entrance} is an arc in the other direction. An
orientation is strong exactly when every non-empty proper vertex set has an
exit. By definition, an edge is deletable in a strong orientation if the
orientation remains strong after the deletion of its arc.
The next lemma characterises the deletable arcs.

\begin{lemma}\label{pre:deletable}
Let $u\to v$ be an arc of a strong orientation. The following are
equivalent:
\begin{enumerate}
\item the arc is deletable;
\item there is no vertex set $X$ of which the arc is the only exit;
\item there is a directed path from $u$ to $v$ that avoids the arc.
\end{enumerate}
\end{lemma}

\begin{proof}
After the deletion of $u\to v$ the orientation is strong if and only if
every non-empty proper set still has an exit, which gives the equivalence
of (i) and (ii). If the arc is deletable, then a path as in (iii) exists.
Conversely, such a path can replace the arc in every directed walk.
\end{proof}

We say that an arc $u\to v$ \emph{passes the local test} if another arc
leaves $u$ and another arc enters $v$.
For an arc that passes this test, only cyclic cuts have to be examined.

\begin{lemma}\label{pre:local}
Suppose that an arc of a strong orientation of a finite simple graph
passes the local test and is the only exit of a set $X$. Then $\cut X$ is a
cyclic cut.
\end{lemma}

\begin{proof}
Let $u\to v$ be the arc. Every vertex of $X$ has a directed path to $u$,
and the part of this path up to its first visit to $u$ stays in $X$, since
$X$ can be left only from $u$. Let $u\to u'$ be another arc leaving $u$.
Then $u'\in X$, and $u'$ has a directed path to $u$ inside $X$. Together
with $u\to u'$ it forms a directed circuit in $X$. Reversing all arcs and
exchanging the two shores gives a directed circuit in the complement
of~$X$.
\end{proof}

The next lemma gives the lower bound $\fn(G)\ge2$ for $3$-edge-connected cubic
graphs.

\begin{lemma}\label{pre:lower}
In every strong orientation of a cubic graph some edge is not deletable.
Consequently every $3$-edge-connected cubic graph has Frank number at least
two.
\end{lemma}

\begin{proof}
In a strong orientation every vertex has an entrance and an exit, so a
vertex of degree three has a unique entrance or a unique exit. That arc is
the only exit of a single vertex or of the complement of a single vertex,
so it is not deletable by \Cref{pre:deletable}.
\end{proof}

\subhd{Small cuts} We count the edges that leave a set of vertices inducing a forest.

\begin{lemma}\label{pre:forest}
Let $X$ be a set of $k$ vertices of a cubic graph that induces a forest with
$c$ components. Then $\abs{\cut X}=k+2c$.
\end{lemma}

\begin{proof}
The forest has $k-c$ edges, so $\abs{\cut X}=3k-2(k-c)$.
\end{proof}

A set of labels is an \emph{interval} of a cyclic order if it is non-empty,
proper, and consists of consecutive labels in that order.
The next lemma describes the small cuts of a cycle permutation graph.

\begin{lemma}\label{pre:cuts}
Let $G$ be a cycle permutation graph with rims $A,B$ of length $n$.
\begin{enumerate}
\item A cyclic cut of $G$ contains at least two edges of each rim, or it
consists of all $n$ spokes.
\item The graph $G$ is $3$-edge-connected.
\item If $n\ge5$, then every cyclic cut has at least four edges. A cyclic
cut with exactly four edges contains two edges of each rim and no spoke.
\item Let $n\ge5$, and let $X$ be a shore of a cyclic cut with four edges.
Then $X=\set{A_u,B_u:u\in I}$ for a set $I$ of labels that is an interval of
both cyclic orders.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\cut X$ be a cyclic cut. A circuit meets every cut in an even number
of edges. If $X$ splits both rims, the cut therefore contains at least two
edges of each rim. If $X$ splits neither rim, then its shores are the two
rims and $\cut X$ is the set of spokes. If $X$ splits exactly one rim, then
one shore is a proper subset of that rim. It induces a disjoint union of
paths, which contradicts the assumption that the cut is cyclic. This
proves (i).

A cut that is not cyclic has a shore inducing a forest, and it has at least
three edges by \Cref{pre:forest}. A cyclic cut has at least
$\min\set{4,n}\ge3$ edges by (i). This proves (ii), and (iii) also follows
from (i). In (iv) no spoke crosses the cut, so $X$ contains both or none of
$A_u,B_u$ for each label $u$. Exactly two edges of each rim cross the cut,
so the labels in $X$ are consecutive on each rim.
\end{proof}

\Cref{pre:local,pre:cuts} will be used together: if $n\ge5$ and an arc that
passes the local test is the only exit of $X$, then $\abs{\cut X}\ge4$, and
$\abs{\cut X}\ge5$ if a spoke crosses the cut.

\subhd{Signed edge assignments}
Signed edge assignments and their weights were defined in the Introduction.
An edge of weight one in a signed edge assignment $f$ is a \emph{unit} edge
of $f$. If $f$ has no zero values, it defines an orientation of $G$, in which
$u\to v$ when $f(u,v)>0$. We call this the orientation \emph{of} $f$. For a
vertex set $X$ let
\[
  \divg_f(X)=\sum_{\substack{uv\in\cut X\\u\in X}}f(u,v)
\]
be the weight leaving $X$ minus the weight entering $X$, and write
$\divg_f(v)$ for $\divg_f(\set v)$. Then
$\divg_f(X)=\sum_{v\in X}\divg_f(v)$. The assignment is \emph{conservative}
if all its divergences vanish. A subgraph with directed edges is regarded as
the signed edge assignment that has value $1$ along each of its arcs and $0$
on all other edges.
The next lemma relates divergences to strong orientations and deletable arcs.

\begin{lemma}\label{pre:flow}
Let $f$ be a signed edge assignment without zero values on a
$3$-edge-connected graph.
\begin{enumerate}
\item If $\abs{\divg_f(X)}\le2$ for every vertex set $X$, then the
orientation of $f$ is strong.
\item If an arc of weight $w$ is the only exit of $X$, then the other edges
of $\cut X$ have total weight $w-\divg_f(X)$.
\item If $f$ is conservative, then the orientation of $f$ is strong and all
its unit edges are deletable.
\end{enumerate}
\end{lemma}

\begin{proof}
If $X$ has no exit, then all edges of $\cut X$ enter $X$. There are at
least three of them, so $\divg_f(X)\le-3$. This proves (i), and (ii) is the
definition of the divergence. In (iii) a unit arc that is the only exit of
$X$ would give a cut whose other edges have total weight one, hence a cut
with two edges.
\end{proof}

Our constructions use the following combination, with a modification at
the root spoke and one arc reversal in \Cref{fr:twostep}.

\begin{lemma}\label{pre:weights}
Let $F$ and $U$ be signed edge assignments with values in $\set{-1,0,1}$
such that no edge has value zero in both, and put
\begin{equation}\label{pre:fg}
  f=F+2U,\qquad g=2F-U .
\end{equation}
Then $f$ and $g$ have no zero values, and their weights are as follows.
\begin{center}
\begin{tabular}{lcc}
\toprule
Edge & $\abs f$ & $\abs g$\\
\midrule
$F\ne0$, $U=0$ & $1$ & $2$\\
$F=0$, $U\ne0$ & $2$ & $1$\\
$F=U\ne0$ & $3$ & $1$\\
$F=-U\ne0$ & $1$ & $3$\\
\bottomrule
\end{tabular}
\end{center}
In particular every edge has weight one in exactly one of $f$ and $g$. An
edge with $U\ne0$ has the direction of $U$ in $f$, and an edge with $F\ne0$
has the direction of $F$ in $g$. An edge with $F=0$ has the direction
opposite to $U$ in $g$, and an edge with $U=0$ has the direction of $F$
in~$f$.
\end{lemma}

\begin{proof}
In the four rows of the table $(f,g)$ equals $(F,2F)$, $(2U,-U)$, $(3F,F)$
and $(U,3F)$, respectively.
\end{proof}

\subhd{Three-edge-colourable graphs}
Every $3$-edge-connected $3$-edge-colourable cubic graph has a Frank pair
\citep[Theorem~2]{GMR25}. We shall need the way in which the pair arises.

\begin{lemma}\label{pre:colour}
Let $G$ be a $3$-edge-connected cubic graph with a $3$-edge-colouring, and
let $C_1,C_2,C_3$ be its colour classes. Direct the circuits of
$C_1\cup C_2$ cyclically to obtain $F$, and those of $C_2\cup C_3$ to
obtain $U$. Then the orientations of $F+2U$ and $2F-U$ form a Frank pair,
and each of $F+2U$ and $2F-U$ has weight at least two in each direction
across every cut.
\end{lemma}

\begin{proof}
Both assignments are conservative. By \Cref{pre:weights} every edge is a
unit edge of one of them, and \Cref{pre:flow}(iii) applies. Let $X$ be a
non-empty proper vertex set. For a conservative assignment the weight
leaving $X$ equals the weight leaving the complement of $X$. The sum of these
two integers is at least three, because $\cut X$ has at least three edges
and every edge has positive weight. So each of them is at least two.
\end{proof}

The last lemma of this section collects three properties of the cycle
permutation graphs with no $3$-edge-colouring.

\begin{lemma}\label{pre:snark}
Let $G$ be a cycle permutation graph with rims of length $n$ that has no
$3$-edge-colouring. Then the following hold.
\begin{enumerate}
\item The number $n$ is odd.
\item No two labels are adjacent on both rims.
\item Either $n\ge7$, or $n=5$ and $G$ is the Petersen graph.
\end{enumerate}
\end{lemma}

\begin{proof}
If $n$ is even, we colour the edges of each rim alternately with two
colours and all spokes with the third colour. This proves (i). Suppose that
$u,v$ are adjacent on both rims. Replacing the rim edges $A_uA_v$ and
$B_uB_v$ by the spokes $A_uB_u$ and $A_vB_v$ turns the two rims into a
Hamilton circuit of even length $2n$. Alternating two colours on it and
giving the third colour to the remaining edges yields a $3$-edge-colouring.
This proves (ii).

If $n=3$, any two labels are adjacent on both rims, contrary to (ii). If
$n=5$, then by (ii) the cyclic order of the labels on $B$ is the complement
of the $5$-circuit given by $A$. This determines $G$ up to isomorphism, and
$G$ is the Petersen graph.
\end{proof}

\section{An alternating path with two marked ends}\label{fr:sec-marks}

In this section $G$ is a cycle permutation graph whose rims have odd length
$n\ge5$. We direct each rim cyclically and write $A$ and $B$ also for the
corresponding successor permutations of the labels, which are composed from
right to left. Thus $A_{Au}$ follows $A_u$ on the rim $A$, and $ABu$ is the
$A$-successor of the label $Bu$. For labels $u,v$ the \emph{$A$-distance}
from $u$ to $v$ is the integer $i$ with $0\le i\le n-1$ and $v=A^iu$, and
the $B$-distance is defined similarly.

Fix a label $r$, called the \emph{root}. The \emph{$A$-rank} of a label, or
of a vertex of the rim $A$, is its $A$-distance from $r$, and the $B$-rank
is its $B$-distance from $r$. We use the following edge sets.
\begin{align*}
 P&=\text{the rim edges joining ranks }1,2;\ 3,4;\ \ldots;\ n-2,n-1
    \text{ on both rims},\\
 Q&=\text{all other rim edges},\\
 S&=\text{all spokes except the \emph{root spoke} }A_rB_r,\\
 J&=P\cup\set{A_rB_r},\qquad K=Q\cup S .
\end{align*}
Thus $Q$ consists of the rim edges from rank $i$ to rank $i+1$ with $i$
even, where rank $n$ is read as rank~$0$. Reversing the direction of a rim
replaces each rank $i\ne0$ by $n-i$ and leaves these edge sets unchanged.
The set $J$ is a perfect matching, and $K$ is the complementary $2$-factor.
In $K$ each of $A_r,B_r$ is incident with two edges of $Q$, and every other
vertex is incident with one edge of $Q$ and one edge of $S$.
We first determine the odd circuits of $K$.

\begin{lemma}\label{fr:odd}
Either $A_r$ and $B_r$ lie on different circuits of $K$, and these are the
only odd circuits of $K$, or all circuits of $K$ are even. In the second
case $G$ is $3$-edge-colourable and has a Frank pair.
\end{lemma}

\begin{proof}
The set $S$ matches all vertices except $A_r,B_r$ in pairs, and the two
vertices of a pair lie on the same circuit of $K$. The length of a circuit
of $K$ therefore has the parity of the number of the vertices $A_r,B_r$ on
it. If all circuits are even, we colour them alternately with two colours
and give the third colour to $J$. Then $G$ has a Frank pair by
\Cref{pre:cuts}(ii) and \Cref{pre:colour}.
\end{proof}

The next lemma turns a suitable matching of $K$ into a Frank pair. The case
in which the two uncovered vertices are the ends of an edge joining two odd
circuits is the setting of \citep[Theorem~3]{GMR25}.

\begin{lemma}[Two marks]\label{fr:marks}
Suppose that $A_r$ and $B_r$ lie on different circuits of $K$. Let $T$ be a
matching of $K$ that covers all vertices except two vertices $a,b$. Then
$J\cup T$ is the disjoint union of a path from $a$ to $b$ and circuits.
Suppose that the path is directed from $a$ to $b$ and each circuit is
directed cyclically so that, for some $K$-neighbour $y$ of $a$ and some
$K$-neighbour $z$ of $b$,
\begin{equation}\label{fr:contacts}
 \text{the edge of $T$ at $y$ leaves $y$, and the edge of $T$ at $z$
 enters $z$.}
\end{equation}
Then $G$ has a Frank pair.
\end{lemma}

\begin{proof}
A matching of an odd circuit leaves at least one of its vertices uncovered.
By \Cref{fr:odd} there are two odd circuits in $K$, so one of them contains
$a$ and the other contains $b$. Consequently $y\ne b$ and $z\ne a$, and $y$
and $z$ are covered by $T$. In $J\cup T$ the vertices $a,b$ have degree one
and all other vertices have degree two, which gives the asserted structure.
We call $a$ the first mark and $b$ the last mark.

\subhd{Moving the marks}
We first arrange that $ya$ and $bz$ belong to $Q$. Suppose that $ya\in S$,
and let $y\to w$ be the edge of $T$ at $y$. Since $y$ is incident with only
one edge of $S$, we have $yw\in Q$. Replace $yw$ by $ya$ in $T$, direct the
new edge from $y$ to $a$, and take $w$ as the first mark. All vertices other
than $w$ and $b$ are covered by the new matching. At $a$ the new arc enters
and the edge of $J$ leaves. At $y$ one arc still enters and one leaves. At
$w$ only the edge of $J$ remains, and it leaves $w$. Every other vertex
keeps its arcs. Hence $J\cup T$ is again a path directed from its first mark
to its last mark together with directed circuits. The vertex $y$ is a
$K$-neighbour of $w$ with $yw\in Q$, and its edge of $T$ leaves it.

Similarly, if $bz\in S$ and $w'\to z$ is the edge of $T$ at $z$, we replace
$w'\to z$ by $b\to z$ and take $w'$ as the last mark. The two changes take
place on different circuits of $K$, so they do not interfere. We keep the
notation $a,b,T$ for the result. Thus \eqref{fr:contacts} holds and
$ya,bz\in Q$.

\subhd{The two orientations}
Direct each circuit of $K$ cyclically, with $y\to a$ and $b\to z$. This is
possible because $a$ and $b$ are on different circuits. Let $F$ be the
directed $2$-factor $K$, let $U$ be the directed graph $J\cup T$, and define
$f$ and $g$ by \eqref{pre:fg}. By \Cref{pre:weights} the weights are
\begin{center}
\begin{tabular}{lcc}
\toprule
Edges & $\abs f$ & $\abs g$\\
\midrule
$J$ & $2$ & $1$\\
$T$, equal directions in $F$ and $U$ & $3$ & $1$\\
$T$, opposite directions in $F$ and $U$ & $1$ & $3$\\
$K\setminus T$ & $1$ & $2$\\
\bottomrule
\end{tabular}
\end{center}
Since $F$ is conservative and $U$ has divergence $1$ at $a$, $-1$ at $b$ and
$0$ elsewhere, we have
\[
 \divg_f(a)=2,\quad \divg_f(b)=-2,\qquad
 \divg_g(a)=-1,\quad \divg_g(b)=1,
\]
and all other vertices have divergence zero in $f$ and in $g$. Both
orientations are strong by \Cref{pre:flow}(i).

\subhd{The local test}
Let $v$ be a vertex other than $a,b$. A unit arc leaving $v$ cannot be the
only arc leaving $v$, since the other two arcs would have total weight at
least two. The same holds for a unit arc entering $v$. A unit arc can
therefore fail the local test only at a mark.

The unit edges of $g$ at $a$ and $b$ are the edges of $J$, because no edge
of $T$ meets a mark. The edge of $J$ at $a$ leaves $a$ in $U$ and enters $a$
in $g$. The other two edges at $a$ follow $F$ in $g$, so one of them enters
$a$. The edge of $J$ at $b$ enters $b$ in $U$ and leaves $b$ in $g$, and
another edge leaves $b$ in $g$. All unit arcs of $g$ thus pass the local
test.

The unit edges of $f$ at the marks are the edges of $K$, directed as in $F$.
At $a$ the edge of $J$ leaves in $f$, so the arc leaving $a$ in $F$ passes
at $a$, and $y\to a$ is the only arc entering $a$. At $b$ the edge of $J$
enters in $f$, so the arc entering $b$ in $F$ passes at $b$, and $b\to z$ is
the only arc leaving $b$. Hence $y\to a$ and $b\to z$ are the only unit arcs
of $f$ that fail the local test.

These two arcs have weight two in $g$ and pass the local test there. By
\eqref{fr:contacts} the edge of $J$ at $y$ enters $y$ in $U$, so it leaves
$y$ in $g$. The edge of $J$ at $a$ enters $a$ in $g$. The edge of $J$ at $b$
leaves $b$ in $g$. Finally, the edge of $J$ at $z$ leaves $z$ in $U$ and
enters $z$ in $g$.

\subhd{Deletable edges of $g$}
We show that all unit arcs of $g$, and also $y\to a$ and $b\to z$, are
deletable in $g$. Suppose that one of these arcs is the only exit of a set
$X$. It passes the local test, so $\abs{\cut X}\ge4$ by \Cref{pre:local} and
\Cref{pre:cuts}(iii). If the arc has weight one, then the other edges of
$\cut X$ have total weight $1-\divg_g(X)\le2$. If the arc is $y\to a$, then
$a\notin X$, and if it is $b\to z$, then $b\in X$. In both cases
$\divg_g(X)\ge0$, and the other edges have total weight
$2-\divg_g(X)\le2$. In every case $\abs{\cut X}\le3$, a contradiction.

\subhd{Deletable edges of $f$}
It remains to show that every unit arc of $f$ other than $y\to a$ and
$b\to z$ is deletable in $f$. Suppose that such an arc is the only exit of
$X$. Again $\cut X$ is cyclic and has at least four edges, while the other
edges have total weight $1-\divg_f(X)\le3$. Hence $\cut X$ consists of four
unit edges and $\divg_f(X)=-2$, so the cut separates $a$ from $b$. By
\Cref{pre:cuts}(iii) no spoke crosses the cut. No edge of $J$ crosses it
either, because these edges have weight two in $f$. Thus the four edges
belong to $Q$, and every edge of $T$ among them has opposite directions in
$F$ and $U$.

By \Cref{pre:cuts}(iv) one of the shores contains neither $A_r$ nor $B_r$.
Let $Y$ be this shore. It contains exactly one of the marks, and each of its
vertices is incident with one edge of $Q$ and one edge of $S$, where the
edge of $S$ stays in $Y$. The directed circuits of $K$ that cross the cut
meet $Y$ in directed paths. Consider one of these paths together with the
edge of $K$ by which it is entered and the edge by which it is left, and
number the edges consecutively along $F$. Both boundary edges are in $Q$ and
the edges alternate between $Q$ and $S$, so the numbers are
$0,1,\ldots,2m$ with $m\ge1$, and the edges with even numbers are those in
$Q$. We call this sequence a \emph{passage}. Let $c_i=1$ if edge $i$ is in
$T$, and $c_i=0$ otherwise. If the common vertex of edges $i$ and $i+1$ is
not a mark, then $c_i+c_{i+1}=1$. If it is a mark, then $c_i=c_{i+1}=0$.

On a passage without a mark we have $c_0=c_{2m}$. The mark in $Y$ lies on a
passage, since a circuit of $K$ inside $Y$ contains neither $A_r$ nor $B_r$
and is even, whereas the marks lie on the odd circuits. Suppose first that
the mark is $a$. The edge $y\to a$ entering it is in $Q$ and has an even
number $i$. From $c_i=c_{i+1}=0$ we obtain $c_0=0$ and $c_{i+2}=1$, hence
$c_{2m}=1$. Suppose now that the mark is $b$. The edge $b\to z$ leaving it
is in $Q$ and has an even number $i+1$. From $c_i=c_{i+1}=0$ we obtain
$c_{i-1}=1$, hence $c_0=1$, and $c_{2m}=0$.

We compute $\divg_U(Y)$. No edge of $J$ crosses the cut, and each crossing
edge of $T$ has in $U$ the direction opposite to $F$. Edge $0$ of a passage
enters $Y$ in $F$ and edge $2m$ leaves $Y$ in $F$, so the passage
contributes $c_0-c_{2m}$. The sum over all passages is $-1$ if $a\in Y$ and
$1$ if $b\in Y$. On the other hand, the divergences of $U$ at the vertices
give $\divg_U(Y)=1$ if $a\in Y$ and $\divg_U(Y)=-1$ if $b\in Y$. This
contradiction completes the proof.
\end{proof}

\subhd{First application}
We take $T=S$. Then $a=A_r$ and $b=B_r$, the path in $J\cup T$ is the root
spoke, and the circuits are those of $P\cup S$. We say that the root $r$ is
\emph{blocked} if the four rim neighbours of $A_r$ and $B_r$ lie on a single
circuit of $P\cup S$ and, when this circuit is directed cyclically, the
edges of $P$ at these four vertices all leave them or all enter them.
This gives the first application of \Cref{fr:marks}.

\begin{lemma}\label{fr:block}
If some root is not blocked, then $G$ has a Frank pair.
\end{lemma}

\begin{proof}
Let $r$ be a root that is not blocked. By \Cref{fr:odd} we may assume that
$A_r$ and $B_r$ lie on different circuits of $K$. The $K$-neighbours of
$A_r$ and of $B_r$ are their rim neighbours. If a rim neighbour $y$ of $A_r$
and a rim neighbour $z$ of $B_r$ lie on different circuits of $P\cup S$, we
direct these two circuits independently so that the edge of $S$ at $y$
leaves $y$ and the edge of $S$ at $z$ enters $z$. Then \Cref{fr:marks}
applies.

Otherwise both neighbours of $A_r$ lie on the same circuit as each neighbour
of $B_r$, so all four lie on one circuit. Direct it cyclically. At each of
the four vertices one of the edges of $P$ and $S$ enters and the other
leaves. Since $r$ is not blocked, the edges of $S$ do not all leave the four
vertices, and they do not all enter them. If the edges of $S$ behave
differently at the two neighbours of $A_r$, then one of these neighbours
differs from a given neighbour of $B_r$. If they behave equally, then some
neighbour of $B_r$ differs from both. We therefore find a neighbour $y$ of
$A_r$ and a neighbour $z$ of $B_r$ such that the edge of $S$ leaves exactly
one of $y,z$. After reversing the circuit if necessary, it leaves $y$ and
enters $z$, and \Cref{fr:marks} applies.
\end{proof}

\subhd{Second application}
In the other applications $J\cup T$ is a Hamilton path.
For this case we record the following form of \Cref{fr:marks}.

\begin{lemma}\label{fr:parity}
Let $T$ be a matching of $K$ that covers all vertices except $a$ and $b$,
and suppose that $J\cup T$ is a Hamilton path from $a$ to $b$. If some
$K$-neighbour of $a$ is at odd distance from $a$ on this path and some
$K$-neighbour of $b$ is at even distance from $a$ on it, then $G$ has a
Frank pair.
\end{lemma}

\begin{proof}
By \Cref{fr:odd} we may assume that $A_r$ and $B_r$ lie on different
circuits of $K$. As in the proof of \Cref{fr:marks}, the vertices $a$ and
$b$ then lie on different circuits of $K$, so the two $K$-neighbours are
internal vertices of the path. The path starts at $a$ with an edge of $J$,
and its edges alternate between $J$ and $T$. When it is directed from $a$ to
$b$, the edge of $T$ at an internal vertex leaves the vertex if its distance
from $a$ is odd, and enters it if the distance is even. Hence
\eqref{fr:contacts} holds, and \Cref{fr:marks} applies.
\end{proof}

We shall obtain $T$ from $Q$ by removing some edges and adding one, two or
three spokes of $S$. Every vertex other than $A_r,B_r$ is incident with one
edge of $Q$, and $A_r,B_r$ are incident with two. In each case exactly one
removed edge is incident with $A_r$ and exactly one with $B_r$, and the other
ends of the removed edges are distinct. After the removal these other ends
are precisely the uncovered vertices, and it remains to see which of them
are covered by the added spokes.

In the displays of paths, $\goA$ and $\goB$ mean that the path follows the
rim forward to the indicated vertex, $\goAi$ and $\goBi$ mean that it
follows the rim backward, and $\goS$ is a step along a spoke.

\section{Displacements in the two orders}\label{fr:sec-disp}

From now on $n\ge7$ is odd and no two labels are adjacent on both rims. By
\Cref{pre:snark} this holds for every permutation snark other than the
Petersen graph. For distinct labels $u,v$ the $A$-distances from $u$ to $v$
and from $v$ to $u$ have sum $n$, so they have opposite parities. For the
same reason the $A$-distance and the $A^{-1}$-distance from $u$ to $v$ have
opposite parities.
The next lemma gives a Frank pair from two parity conditions on distances.

\Needspace{4\baselineskip}
\begin{lemma}[One added spoke]\label{fr:one}
Let $r$ be a label and let $d=Br$. Suppose that the rim $A$ is directed so
that the $A$-distance $E$ from $r$ to $d$ is even, and let $x=Ad$. If the
$B$-distance from $d$ to $x$ is even, then $G$ has a Frank pair.
\end{lemma}

\begin{proof}
Take $r$ as the root. The labels $r,d$ are adjacent on $B$, so they are not
adjacent on $A$, and $2\le E\le n-3$. Put $s=Ar$. The $A$-ranks of $r,s,d,x$
are $0,1,E,E+1$, so these labels are distinct. Let $\ell$ be the $B$-rank of
$x$. Since $d$ has $B$-rank $1$, the $B$-distance from $d$ to $x$ is
$\ell-1$, and $\ell$ is odd by assumption.

Remove from $Q$ the edges
\[
  A_rA_s,\qquad A_dA_x,\qquad B_rB_d,
\]
whose first ends have the even ranks $0,E,0$, and add the spoke $A_dB_d$.
The removal uncovers $A_s,A_d,A_x,B_d$, so the resulting matching $T$ leaves
exactly $a=A_x$ and $b=A_s$ uncovered. The path is
\[
  A_x\goA A_r\goS B_r\goBi B_d\goS A_d\goAi A_s .
\]
Its segments on the rims are as follows.
\begin{center}
\begin{tabular}{lll}
\toprule
Segment & Ranks & Length\\
\midrule
$A_x$ to $A_r$ & $E+1,\ldots,n-1,0$ & $n-E-1$\\
$B_r$ to $B_d$ & $0,n-1,\ldots,1$ & $n-1$\\
$A_d$ to $A_s$ & $E,\ldots,1$ & $E-1$\\
\bottomrule
\end{tabular}
\end{center}
These segments partition both rims and avoid the removed edges, so
$J\cup T$ is this Hamilton path.

The vertex $A_r$ is a $K$-neighbour of $b=A_s$, and its distance $n-E-1$
from the start is even. The vertex $B_x$ is a $K$-neighbour of $a=A_x$. Its
distance from the start is
\[
  (n-E-1)+1+(n-\ell)\equiv \ell\pmod2,
\]
which is odd. \Cref{fr:parity} gives a Frank pair.
\end{proof}

For given directions of the rims define the \emph{displacements} $e(u)$ and
$h(u)$ of a label $u$ by
\begin{equation}\label{fr:eh}
  Bu=A^{e(u)}u,\qquad Au=B^{-h(u)}u,\qquad 0<e(u),h(u)<n .
\end{equation}
We call $(A,B)$ an \emph{even pair of orders} if $e(u)$ and $h(u)$ are even
for every label $u$.
The next lemma shows that in a graph without a Frank pair the rims can be
directed in this way.

\begin{lemma}\label{fr:even}
If $G$ has no Frank pair, then the rims can be directed so that $(A,B)$ is an
even pair of orders. More precisely, this holds if \Cref{fr:one} yields no
Frank pair for any label $r$ and any direction of the rim $B$.
\end{lemma}

\begin{proof}
Fix directions $A,B$ of the rims. For a label $u$ and $\alpha,\beta\in
\set{1,-1}$ let
\begin{align*}
 \sigma_u(\beta)&=
  \begin{cases}
   \hphantom{-}1&\text{if the $A$-distance from $u$ to $B^\beta u$ is odd},\\
   -1&\text{if it is even},
  \end{cases}\\
 \tau_u(\alpha)&=
  \begin{cases}
   \hphantom{-}1&\text{if the $B$-distance from $u$ to $A^\alpha u$ is odd},\\
   -1&\text{if it is even}.
  \end{cases}
\end{align*}
We claim that
\begin{equation}\label{fr:signs}
  \tau_u(\sigma_u(-\beta))=\beta\qquad(\beta=\pm1).
\end{equation}
Apply \Cref{fr:one} with the rim $B$ directed by $B^\beta$, with $d=u$ and
with $r=B^{-\beta}u$. The $A$-distance from $r$ to $u$ is even if and only if
the $A$-distance from $u$ to $r=B^{-\beta}u$ is odd, that is, if and only if
$\sigma_u(-\beta)=1$. The direction of the rim $A$ required in
\Cref{fr:one} is therefore $A^\alpha$ with $\alpha=\sigma_u(-\beta)$, and
$x=A^\alpha u$. As the lemma yields no Frank pair, the $B^\beta$-distance
from $u$ to $A^\alpha u$ is odd. For $\beta=1$ this means
$\tau_u(\alpha)=1$. For $\beta=-1$ the $B$-distance from $u$ to $A^\alpha u$
is then even, and $\tau_u(\alpha)=-1$. This proves \eqref{fr:signs}.

By \eqref{fr:signs} the map $\sigma_u$ is injective, hence
$\sigma_u(-1)=-\sigma_u(1)$, and $\tau_u$ is surjective, hence
$\tau_u(-1)=-\tau_u(1)$. The $A$-distances from $u$ to $Bu$ and from $Bu$ to
$u$ have opposite parities, so $\sigma_{Bu}(-1)=-\sigma_u(1)$. It follows
that $\sigma_{Bu}(1)=\sigma_u(1)$, and $\sigma_u(1)$ has the same value for
all labels $u$. If $\sigma_u(1)=1$, reverse the direction of the rim $A$.
This changes the parity of every $A$-distance between distinct labels and
gives $\sigma_u(1)=-1$ for all $u$. Relation \eqref{fr:signs} holds for
arbitrary directions, so it holds for the new ones. For $\beta=-1$ it gives
$\tau_u(-1)=-1$, and hence $\tau_u(1)=1$.

Now the $A$-distance $e(u)$ from $u$ to $Bu$ is even. The $B$-distance
$n-h(u)$ from $u$ to $Au$ is odd, so $h(u)$ is even.
\end{proof}

Let $(A,B)$ be an even pair of orders. No two labels are adjacent on both
rims, so the even numbers $e(u)$ and $h(u)$ are different from $n-1$, and
\begin{equation}\label{fr:range}
  2\le e(u),h(u)\le n-3\qquad\text{for every label }u.
\end{equation}
We shall apply our statements also to other directed orders on the same
rims, with the roles of the two rims exchanged in some cases. If $(A,B)$ is
replaced by a pair $(A',B')$ in the first column of the following table, then
the functions $e',h'$ defined by \eqref{fr:eh} for $(A',B')$ are those in the
other columns.
\begin{equation}\label{fr:turns}
\begin{array}{c|cc}
 (A',B') & e'(u)&h'(u)\\ \hline
 (B,A^{-1}) & h(A^{-1}u)&e(u)\\
 (B^{-1},A) & h(u)&e(B^{-1}u)\\
 (A^{-1},B^{-1}) & e(B^{-1}u)&h(A^{-1}u)
\end{array}
\end{equation}
To see this, substitute $A^{-1}u$ or $B^{-1}u$ for $u$ in \eqref{fr:eh}. This
gives $A^{-1}u=B^{h(A^{-1}u)}u$ and $B^{-1}u=A^{-e(B^{-1}u)}u$, and the six
entries follow from these two equations and \eqref{fr:eh}. In particular all
three pairs in the table are even pairs of orders.
The next lemma bounds the sum of the displacements at two consecutive blocked
roots.

\Needspace{4\baselineskip}
\begin{lemma}[Two successive steps]\label{fr:twostep}
Let $(A,B)$ be an even pair of orders, and let $r$ be a label with
\[
  e(r)+e(Br)>n-1 .
\]
If $r$ and $Br$ are both blocked roots, then $G$ has a Frank pair.
\end{lemma}

\begin{proof}
Put $d=Br$, $k=Bd$ and $v=A^{-1}r$, and take $r$ as the root. The $A$-rank
of $d$ is $e(r)$. Since $e(r)+e(d)$ is even and greater than $n-1$, it is at
least $n+1$, and by \eqref{fr:range} the $A$-rank of $k$ is
\[
  e(r)+e(d)-n,\qquad 1\le e(r)+e(d)-n\le e(r)-3 .
\]
This rank is odd. The $B$-ranks of $d$ and $k$ are $1$ and $2$. Write
\[
  a=A_r,\quad b=B_r,\quad y=A_v,\quad z=B_d,\quad w=B_k .
\]

\subhd{The assignments}
Let $F$ consist of the two rims with their directions $A,B$. Let $U$ be
$P\cup S$ with its circuits directed cyclically. As $r$ is blocked, we can
direct $U$ so that the edge of $P$ at each of the four rim neighbours of
$a$ and $b$ leaves that neighbour. We call an edge
of $P$ \emph{aligned} if it has the same direction in $F$ and in $U$,
and \emph{unaligned} otherwise.

The edge $zw$ is in $P$, and it leaves the neighbour $z$ of $b$ in $U$.
Hence $z\to w$ in $U$ and in $F$, and $zw$ is aligned. At $z$ the edge of $S$
enters, so $A_d\to z$ in $U$, and the edge of $P$ at $A_d$ enters $A_d$ in
$U$. At $w$ the edge of $S$ leaves, so $w\to A_k$ in $U$, and the edge of
$P$ at $A_k$ leaves $A_k$ in $U$. The $A$-rank of $d$ is even and that of $k$
is odd. The edge of $P$ at $A_d$ therefore comes from the preceding rank and
enters $A_d$ in $F$, and the edge of $P$ at $A_k$ goes to the next rank and
leaves $A_k$ in $F$. Both edges are aligned.

Let $(a\to b)$ denote the assignment with value $1$ from $a$ to $b$ and $0$
on all other edges, and put
\[
  f=F+2U+(a\to b),\qquad g=2F-U-(a\to b).
\]
Applying \Cref{pre:weights} off the root spoke and computing the root entry
directly gives the following weights.
\begin{center}
\begin{tabular}{lcc}
\toprule
Edges & $\abs f$ & $\abs g$\\
\midrule
$Q$ & $1$ & $2$\\
$P$, aligned & $3$ & $1$\\
$P$, unaligned & $1$ & $3$\\
$S$ & $2$ & $1$\\
root spoke & $1$ & $1$\\
\bottomrule
\end{tabular}
\end{center}
In $g$ all rim edges have the direction of $F$, and the edges of $S$ have the
direction opposite to $U$. In $f$ the edges of $Q$ have the direction of $F$,
and the edges of $P\cup S$ have the direction of $U$. The root spoke is
directed $a\to b$ in $f$ and $b\to a$ in $g$. The only non-zero divergences
are
\[
  \divg_f(a)=1,\quad\divg_f(b)=-1,\qquad
  \divg_g(a)=-1,\quad\divg_g(b)=1,
\]
so both orientations are strong by \Cref{pre:flow}(i).

\subhd{Unit arcs}
A unit arc of $f$ or $g$ that passes the local test is deletable in that
orientation. Otherwise it is the only exit of a set $X$, the cut $\cut X$ is
cyclic, and its other edges have total weight at most $1+1=2$, contrary to
\Cref{pre:cuts}(iii).

As in the proof of \Cref{fr:marks}, a unit arc passes the local test at every
vertex of divergence zero, and we have to examine $a$ and $b$. In $f$ the
arcs at $a$ are $y\to a$, $a\to A_{Ar}$ and $a\to b$, and the arcs at $b$ are
$B_{B^{-1}r}\to b$, $a\to b$ and $b\to z$. Among the unit arcs of $f$ only
$y\to a$ and $b\to z$ fail the test. In $g$ the only unit arc at $a$ or $b$
is $b\to a$, and it passes, since $b\to z$ also leaves $b$ and $y\to a$ also
enters $a$. We conclude:
\begin{itemize}
\item the edges of $Q$ other than $ya,bz$, the unaligned
edges of $P$, and the root spoke are deletable in $f$;
\item the aligned edges of $P$ and all spokes are deletable in $g$.
\end{itemize}
Only $ya$ and $bz$ remain.

\subhd{One reversal}
Let $g'$ be obtained from $g$ by reversing the unit arc $z\to w$, with weight
one for the new arc $w\to z$. Since $zw$ is deletable in $g$, the orientation
of $g$ without this arc is strong. Hence the orientation of $g'$ is strong
and $zw$ is deletable in it. We show that the orientations of $f$ and $g'$
form a Frank pair.

The spokes $A_dB_d$ and $A_kB_k$ are deletable in $f$. To see this, recall
that they are directed $A_d\to z$ and $w\to A_k$ and have weight two. At each
of $A_d,z,w,A_k$ the edge of $P$ is aligned and has weight three, and the
divergence is zero. The spoke and the edge of $Q$, which have weights two and
one, therefore both leave or both enter the vertex. Hence both spokes pass
the local test. If one of them were the only exit of a set $X$, then
$\cut X$ would be a cyclic cut containing a spoke whose other edges have
total weight at most $2+1=3$. Such a cut has at most four edges, contrary to
\Cref{pre:cuts}(iii).

The edge $bz$ is deletable in $g'$, by \Cref{pre:deletable} and the
directed path
\[
  b\to a\goA A_k\to w\to z ,
\]
which uses the root spoke, the rim $A$ forward, the spoke at $k$ and the
reversed arc.
For $ya$ we use the spoke at $v$, which is directed $A_v\to B_v$ in $g$
because the edge of $P$ leaves $y=A_v$ in $U$ and the edge of $S$ enters it.
We follow the rim $B$ forward from $B_v$ to $b$ and then take $b\to a$. This
is a path in the orientation of $g'$ if the segment of $B$ avoids the edge
$zw$. The segment contains this edge only if the $B$-rank of $v$ is at most
$1$, that is, if $v\in\set{r,d}$. We have $v\ne r$, and $v\ne d$ because
$r,d$ are adjacent on $B$ and hence not on $A$. Thus $ya$ is deletable
in~$g'$.

\subhd{The other edges}
It remains to consider the aligned edges of $P$ other than $zw$ and the edges
of $S$ other than $A_dB_d$ and $A_kB_k$. Suppose that such an edge is not
deletable in $g'$, and let its arc be the only exit of $X$ in $g'$. The arc
passes the local test in $g$. None of its ends is $z$ or $w$, since $zw$ is
the only edge of $P$ and $A_dB_d,A_kB_k$ are the only edges of $S$ at these
vertices. The arcs at its ends are therefore the same in $g'$ as in $g$, and
the arc passes the local test in $g'$. By \Cref{pre:local} the cut $\cut X$
is cyclic.

The arc is deletable in $g$, so $X$ has another exit in $g$. This exit must
be $z\to w$, and hence $z\in X$ and $w\notin X$. Consequently
\[
 \divg_{g'}(X)=\divg_g(X)-2,
\]
and the entrances of $X$ in $g'$ have total weight
\begin{equation}\label{fr:entering}
 1-\divg_{g'}(X)=3-\divg_g(X)=3+[a\in X]-[b\in X]\le4,
\end{equation}
where $[\,\cdot\,]$ is $1$ if the condition holds and $0$ otherwise.

Suppose that the root spoke crosses the cut. By \Cref{pre:cuts}(iii) the cut
has at least five edges, hence $X$ has at least four entrances. Then
\eqref{fr:entering} shows that there are four entrances of weight one and
that $a\in X$ and $b\notin X$. Now $b\to z$ is an entrance of weight two, a
contradiction.

Hence $a$ and $b$ are on the same side of the cut, and the total weight in
\eqref{fr:entering} is three. The cut has at most four edges. By
\Cref{pre:cuts}(iii) it has exactly four edges, no spoke crosses it, and all
its edges have weight one in $g'$. The rim edges of weight one are the
aligned edges of $P$, so all four edges of the cut are in $P$. In particular
$bz$ does not cross the cut, and $a,b\in X$.

Let $I$ be the set of labels whose vertices are outside $X$. We say that a
vertex is over $I$ if its label is in $I$. By \Cref{pre:cuts}(iv) it is an
interval of both orders. It contains $k$ and contains neither $r$ nor $d$.
On $B$ the label $k$ has rank $2$ and $d$ has rank $1$, so $I$ consists of
the ranks $2,\ldots,j$ for some $j$. The edge from rank $j$ to the next rank
is in $P$, so $j$ is odd and $\abs I=j-1$ is even. On $A$ the rank of $k$
lies between the ranks $0$ of $r$ and $e(r)$ of $d$, so all $A$-ranks in $I$
lie strictly between $0$ and $e(r)$. Let $i$ be the smallest of them. The
edge from rank $i-1$ to rank $i$ is in $P$, so $i$ is even.

We now use that the root $d$ is blocked. Let $P^d$ and $S^d$ be the sets $P$
and $S$ for the root $d$. The first label of $I$ on $B$ is $k=Bd$, which has
$B$-distance $1$ from $d$. The first label of $I$ on $A$ has $A$-distance
$i-e(r)+n$ from $d$, which is odd. As $d\notin I$ and $\abs I$ is even, the
labels of $I$ occupy on each rim consecutive ranks from $d$ that begin with
an odd rank and end with an even rank. Hence no edge of $P^d$ joins a vertex
over $I$ to a vertex over the complement of $I$. No spoke does so either. The
neighbour $B_k$ of $B_d$ is over $I$ and its neighbour $B_r$ is not, so these
two vertices lie on different circuits of $P^d\cup S^d$. This contradicts the
assumption that $d$ is blocked.
\end{proof}

\section{A maximum displacement}\label{fr:sec-max}

We continue to assume that $n\ge7$ is odd and that no two labels are adjacent
on both rims. In this section $(A,B)$ is an even pair of orders. For a label
$r$ we write
\[
  d=Br,\qquad x=Ad,\qquad t=Bx,\qquad E=e(r),\qquad H=h(d).
\]
With $r$ as the root, $d$ has $A$-rank $E$ and $B$-rank $1$, and $x$ has
$A$-rank $E+1$. As $x=B^{-H}d$, the $B$-rank of $x$ is $n+1-H$.
The first sufficient condition for a Frank pair is the following.

\begin{lemma}[Two added spokes]\label{fr:pivot}
If $h(Br)>h(r)$ and $e(r)+e(ABr)\le n-1$, then $G$ has a Frank pair.
\end{lemma}

\begin{proof}
Take $r$ as the root and put $s=Ar$. The assumptions are $H>h(r)$ and
$E+e(x)\le n-1$. Since $h(r)\ge2$ and both numbers are even, $H\ge4$. The
ranks are
\[
\begin{array}{c|ccccc}
   & r & s & d & x & t\\ \hline
 A & 0 & 1 & E & E+1 & E+1+e(x)\\
 B & 0 & n-h(r) & 1 & n+1-H & n+2-H .
\end{array}
\]
The $B$-rank of $t$ is at most $n-2$, so $t\ne r$. Therefore the number
$E+1+e(x)\le n$ is different from $n$, so it is the $A$-rank of $t$.
It is at least $E+3$, so the five labels are distinct. In particular
$t\ne s$ gives $n+2-H\ne n-h(r)$. The positive even number $H-h(r)$ is
therefore at least $4$.

Remove from $Q$ the edges
\[
  A_rA_s,\qquad A_dA_x,\qquad B_rB_d,\qquad B_xB_t,
\]
whose first ends have the even ranks $0,E,0,n+1-H$, and add the spokes at $d$
and $x$. The removal uncovers $A_s,A_d,A_x,B_d,B_x,B_t$, so the resulting
matching $T$ leaves exactly $a=B_t$ and $b=A_s$ uncovered. The path is
\begin{equation}\label{fr:path2}
  B_t\goB B_r\goS A_r\goAi A_x\goS B_x\goBi B_d\goS A_d\goAi A_s ,
\end{equation}
with the following segments on the rims.
\begin{center}
\begin{tabular}{lll}
\toprule
Segment & Ranks & Length\\
\midrule
$B_t$ to $B_r$ & $n+2-H,\ldots,n-1,0$ & $H-2$\\
$A_r$ to $A_x$ & $0,n-1,\ldots,E+1$ & $n-E-1$\\
$B_x$ to $B_d$ & $n+1-H,\ldots,1$ & $n-H$\\
$A_d$ to $A_s$ & $E,\ldots,1$ & $E-1$\\
\bottomrule
\end{tabular}
\end{center}
The segments partition both rims and avoid the removed edges, so $J\cup T$ is
this Hamilton path.

The vertex $A_t$ is a $K$-neighbour of $a=B_t$. It lies on the second
segment, and its distance from the start is
\[
  (H-2)+1+\bigl(n-(E+1+e(x))\bigr),
\]
which is odd, since $H$, $E$ and $e(x)$ are even and $n$ is odd. The vertex
$B_s$ is a $K$-neighbour of $b=A_s$. Its rank satisfies
$n-h(r)\ge n+2-H$, so it lies on the first segment, at the even distance
$H-h(r)-2$ from the start. \Cref{fr:parity} gives a Frank pair.
\end{proof}

For a label at which the displacement $e$ is maximum, three added spokes give
a second sufficient condition.

\begin{lemma}[Three added spokes]\label{fr:shift}
Let $r$ be a label for which $e(r)$ is maximum, and let $v=A^{-1}r$. If
$h(Br)\ge4$ and $h(v)+h(Br)\le n-1$, then $G$ has a Frank pair.
\end{lemma}

\begin{proof}
Take $r$ as the root, and put $q=Bv$ and $\ell=h(v)$. From $Av=r$ we get
$v=B^{\ell}r$, so $v$ has $B$-rank $\ell$. The ranks are
\[
\begin{array}{c|cccccc}
   & r & d & v & q & x & t\\ \hline
 A & 0 & E & n-1 & e(v)-1 & E+1 & \\
 B & 0 & 1 & \ell & \ell+1 & n+1-H & n+2-H .
\end{array}
\]
We have $\ell\ge2$. The assumption $\ell+H\le n-1$ gives
$\ell+1<n+1-H$, and $H\ge4$ gives $n+2-H\le n-2$. The $B$-ranks in the table
are thus strictly increasing, and the six labels are distinct. The $A$-rank of
$t$ is determined at the end of the proof.

Remove from $Q$ the edges
\[
  A_vA_r,\qquad A_dA_x,\qquad B_rB_d,\qquad B_vB_q,\qquad B_xB_t,
\]
whose first ends have the even ranks $n-1,E,0,\ell,n+1-H$, and add the spokes
at $v$, $d$ and $x$. The removal uncovers
$A_v,A_d,A_x,B_d,B_v,B_q,B_x,B_t$, so the resulting matching $T$ leaves
exactly $a=B_t$ and $b=B_q$ uncovered. The path is
\begin{equation}\label{fr:path3}
 B_t\goB B_r\goS A_r\goA A_d\goS B_d\goB B_v\goS
 A_v\goAi A_x\goS B_x\goBi B_q ,
\end{equation}
with the following segments on the rims.
\begin{center}
\begin{tabular}{lll}
\toprule
Segment & Ranks & Length\\
\midrule
$B_t$ to $B_r$ & $n+2-H,\ldots,n-1,0$ & $H-2$\\
$A_r$ to $A_d$ & $0,\ldots,E$ & $E$\\
$B_d$ to $B_v$ & $1,\ldots,\ell$ & $\ell-1$\\
$A_v$ to $A_x$ & $n-1,\ldots,E+1$ & $n-E-2$\\
$B_x$ to $B_q$ & $n+1-H,\ldots,\ell+1$ & $n-H-\ell$\\
\bottomrule
\end{tabular}
\end{center}
The segments partition both rims and avoid the removed edges, so $J\cup T$ is
this Hamilton path.

The distance from the start to $A_r$ is $H-1$, which is odd. The distance to
$A_v$ is
\[
  (H-1)+E+1+(\ell-1)+1=H+E+\ell ,
\]
which is even, and the $A$-rank $n-1$ of $v$ is even. Hence the vertex of the
rim $A$ with rank $i$ is at a distance from the start congruent to
\begin{equation}\label{fr:distances}
 \begin{cases}
   i+1\pmod2,&\text{if }0\le i\le E,\\
   i\pmod2,&\text{if }E+1\le i\le n-1 .
 \end{cases}
\end{equation}

The vertex $A_q$ is a $K$-neighbour of $b=B_q$. Since $q=A^{e(v)}v$, its
$A$-rank is $e(v)-1$, which is odd and less than $E$ by the choice of $r$. By
\eqref{fr:distances} it is at even distance from the start.

The vertex $A_t$ is a $K$-neighbour of $a=B_t$. Its $A$-rank is the residue
of $E+1+e(x)$ modulo $n$. This number is odd and at least $E+3$, and it is
different from $n$ because $t\ne r$. If it is less than $n$, then it is the
rank of $A_t$, and the second line of \eqref{fr:distances} gives an odd
distance. If it is greater than $n$, then the rank of $A_t$ is
$E+1+e(x)-n$, which is even. By \eqref{fr:range} it is at most $E-2$, and the
first line of \eqref{fr:distances} gives an odd distance. \Cref{fr:parity}
now yields a Frank pair.
\end{proof}

The last lemma of this section treats the case that
\Cref{fr:pivot,fr:shift} leave open.

\begin{lemma}\label{fr:last}
Let $r$ be a label for which $e(r)$ is maximum. If
$h(Br)=h(A^{-1}r)=2$, then the root $A^{-1}Br$ is not blocked.
\end{lemma}

\begin{proof}
Put $v=A^{-1}r$. From $h(d)=2$ we get $x=Ad=B^{-2}d$, and $r=B^{-1}d$. From
$h(v)=2$ we get $r=Av=B^{-2}v$, so $v=B^2r=Bd$. Hence
\begin{equation}\label{fr:four}
  x,\ r,\ d,\ v\quad\text{are consecutive in the order }B.
\end{equation}
The $A$-ranks of $d$ and $v=Bd$ from $r$ are $E$ and $n-1$, so
$e(d)=n-1-E$. By the choice of $r$ we have $n-1-E\le E$, and thus
$E\ge(n-1)/2\ge3$. Since $E$ is even, $E\ge4$.

Now take $s=A^{-1}d$ as the root. The $A$-distance from $r$ to $s$ is $E-1$.
From $d=As=B^{-h(s)}s$ we see that $d$ has $B$-rank $n-h(s)$. With
\eqref{fr:four} the ranks from $s$ are
\[
\begin{array}{c|cccc}
   & d & x & v & r\\ \hline
 A & 1 & 2 & n-E & n-E+1\\
 B & n-h(s) & n-h(s)-2 & n-h(s)+1 & n-h(s)-1 .
\end{array}
\]
By \eqref{fr:range} we have $3\le n-h(s)\le n-2$ and $n-E\ge3$, so all these
ranks lie between $1$ and $n-1$. On $A$ the pairs $d,x$ and $v,r$ occupy
consecutive ranks beginning with the odd ranks $1$ and $n-E$. On $B$ the
pairs $x,r$ and $d,v$ occupy consecutive ranks beginning with the odd ranks
$n-h(s)-2$ and $n-h(s)$. The four corresponding rim edges are therefore in
the set $P$ for the root $s$, and with the spokes at $d,x,r,v$ they form the
circuit
\[
  A_d\,A_x\,B_x\,B_r\,A_r\,A_v\,B_v\,B_d
\]
of $P\cup S$. It contains the rim neighbour $A_d$ of $A_s$. The other rim
neighbour of $A_s$ has $A$-rank $n-1$, while the vertices of $A$ on the
circuit have ranks at most $n-E+1\le n-3$. The four rim neighbours of
$A_s,B_s$ therefore do not lie on a single circuit of $P\cup S$, and $s$ is
not blocked.
\end{proof}

The lemmas of this section now give the main result on permutation snarks.

\begin{proposition}\label{fr:two}
Every permutation snark other than the Petersen graph has a Frank pair.
\end{proposition}

\begin{proof}
Let $G$ be such a graph. By \Cref{pre:snark}, $n\ge7$ is odd and no two
labels are adjacent on both rims. Suppose that $G$ has no Frank pair. All
roots are blocked by \Cref{fr:block}. By \Cref{fr:even} we can direct the
rims so that $(A,B)$ is an even pair of orders. We apply \Cref{fr:twostep} to
$(A,B)$ and to the even pair $(B^{-1},A)$, for which $e'=h$ by
\eqref{fr:turns}. This gives
\begin{equation}\label{fr:sums}
  e(u)+e(Bu)\le n-1,\qquad h(u)+h(Au)\le n-1\qquad\text{for every label }u.
\end{equation}

Let $r$ be a label for which $e(r)$ is maximum. We first show that
\begin{equation}\label{fr:Hsmall}
  h(Br)\le h(r).
\end{equation}
Suppose that $h(Br)>h(r)$. If $e(Ar)=e(r)$, then
\[
  BAr=A^{e(r)}Ar=A\,A^{e(r)}r=ABr ,
\]
and hence $A(Br)=B(Ar)=B\,B^{-h(r)}r=B^{-h(r)}(Br)$, which gives
$h(Br)=h(r)$, a contradiction. By the choice of $r$ we obtain $e(Ar)<e(r)$.
Consider the even pair $(A',B')=(B,A^{-1})$ and the label $r'=Ar$. Then
$B'r'=r$ and $A'B'r'=Br$, and by \eqref{fr:turns}
\begin{gather*}
 h'(B'r')=e(r)>e(Ar)=h'(r'),\\
 e'(r')+e'(A'B'r')=h(r)+h(A^{-1}Br)<h(Br)+h(A^{-1}Br)\le n-1 ,
\end{gather*}
where the last inequality is \eqref{fr:sums} for $u=A^{-1}Br$. Now
\Cref{fr:pivot} gives a Frank pair, a contradiction. This proves
\eqref{fr:Hsmall}.

Let $v=A^{-1}r$. By \eqref{fr:Hsmall} and \eqref{fr:sums},
\[
  h(v)+h(Br)\le h(v)+h(Av)\le n-1 .
\]
\Cref{fr:shift} shows that $h(Br)<4$, so $h(Br)=2$.

We have shown that $h(Br)=2$ for every even pair of orders and every label
$r$ at which $e$ is maximum. Apply this to the pair
$(A',B')=(A^{-1},B^{-1})$. Here $e'(u)=e(B^{-1}u)$, so $e'$ is maximum at
$r'=Br$, and
\[
  2=h'(B'r')=h'(r)=h(A^{-1}r).
\]
By \Cref{fr:last} the root $A^{-1}Br$ is not blocked. This contradiction
proves the proposition.
\end{proof}

\section{Finding the orientations}\label{fr:sec-alg}

We now describe how a Frank pair is found in linear time. The input consists
of the two rims, given as cyclic lists of the labels. Number the labels along
$A$ and store, for each label, its position on each rim. Then $Au$, $A^{-1}u$,
$Bu$, $B^{-1}u$, and all $A$-distances and $B$-distances are available in
constant time, for both directions of the rims.
We now show that the proofs of the preceding sections give a linear-time
algorithm.

\begin{proposition}\label{fr:alg}
Let $G$ be a cycle permutation graph with rims of length $n$ other than the
Petersen graph. Given the two rims, a Frank pair of $G$ can be found in
$O(n)$ time.
\end{proposition}

\begin{proof}
If $n$ is even or two labels are adjacent on both rims, then the proof of
\Cref{pre:snark} gives a $3$-edge-colouring in linear time, and
\Cref{pre:colour} gives a Frank pair. For $n=3$ any two labels are adjacent
on both rims. For $n=5$ without a common adjacency $G$ is the Petersen graph.
We may therefore assume that $n\ge7$ is odd and that no two labels are
adjacent on both rims. The graph $G$ may still be $3$-edge-colourable, and
this need not be tested in advance.

\subhd{Work at one root}
For a given root, the sets $P,Q,S,J,K$ and the circuits of $K$ and of
$P\cup S$ are found in linear time, and so is the answer to the question
whether the root is blocked. The proofs of
\Cref{fr:odd,fr:marks,fr:block,fr:parity} are constructive. If all circuits
of $K$ are even, we obtain a $3$-edge-colouring and use \Cref{pre:colour}.
Otherwise we direct the components of $J\cup T$, move each mark at most once,
direct $K$, and read off the orientations of $F+2U$ and $2F-U$. The pair in
\Cref{fr:twostep} is obtained from a direction of $P\cup S$ by one additional
reversal. Each of these constructions takes $O(n)$ time at the root to which
it is applied.

\subhd{Choice of the root}
\Cref{fr:one,fr:twostep,fr:pivot,fr:shift,fr:last} were proved without the
assumption that $G$ is not $3$-edge-colourable. Their hypotheses, apart from
blocked roots, are comparisons of distances. We proceed as follows and stop
as soon as a Frank pair has been found.
\begin{enumerate}
\item For both directions of the rim $B$ and every label $r$, direct the rim
$A$ so that the $A$-distance from $r$ to $d=Br$ is even, and compute the
$B$-distance from $d$ to $Ad$. If it is even for some choice, apply
\Cref{fr:one} to this choice. Otherwise direct the rims as in \Cref{fr:even}
to obtain an even pair $(A,B)$, and compute $e$ and $h$.
\item Search for a label $u$ that violates \eqref{fr:sums}. If
$e(u)+e(Bu)>n-1$, put $(A',B')=(A,B)$. If $h(u)+h(Au)>n-1$, put
$(A',B')=(B^{-1},A)$. Test whether the roots $u$ and $B'u$ are blocked. If
one of them is not blocked, apply \Cref{fr:block} to it. If both are blocked,
apply \Cref{fr:twostep} to $(A',B')$ and $u$.
\item Now \eqref{fr:sums} holds. Find a label $r$ for which $e(r)$ is
maximum. If $h(Br)>h(r)$, then the proof of \Cref{fr:two} shows that
\Cref{fr:pivot} applies to the pair $(B,A^{-1})$ and the label $Ar$. If
$4\le h(Br)\le h(r)$, then it shows that \Cref{fr:shift} applies to $r$.
\item In the remaining case $h(Br)=2$. By \eqref{fr:turns} the inequalities
\eqref{fr:sums} also hold for the even pair $(A^{-1},B^{-1})$, and its
function $e'$ is maximum at $Br$. Repeat (iii) for this pair and this label.
If no Frank pair is obtained, then $h(A^{-1}r)=2$. By \Cref{fr:last} the root
$A^{-1}Br$ is not blocked, and we apply \Cref{fr:block} to it.
\end{enumerate}
The searches in (i)--(iii) use a constant number of comparisons for each
label, and constructions are carried out at a bounded number of roots. The
total time is $O(n)$.
\end{proof}

\begin{proof}[Proof of \Cref{thm:frank}]
Let $G$ be a cycle permutation graph other than the Petersen graph. It is
$3$-edge-connected by \Cref{pre:cuts}(ii). If $G$ is $3$-edge-colourable, it
has a Frank pair by \Cref{pre:colour}. Otherwise it has a Frank pair by
\Cref{fr:two}. Thus $\fn(G)\le2$, and equality holds by \Cref{pre:lower}.
\Cref{fr:alg} gives the two orientations in time $O(n)=O(\abs{V(G)})$.
\end{proof}

\section{Matchings with a bipartite complement}\label{sec:matching}

This section and the following five prove \Cref{thm:matching} and
\Cref{cor:oddness}. We first settle the Petersen graph, the graphs with even
rims and the graphs in which two labels are adjacent on both rims. For the
other graphs we look for a path that uses edges of the two rims alternately,
and we take for $M$ its edges together with the spokes that it avoids. If no
path with three labels works, the two rim orders can be drawn on the integer
grid, and a longer path is found there.

\subsection{The second matching}

The perfect matching of $G-M$ in \Cref{thm:matching} exists whenever $M$ has
size $n-1$ and $G-M$ is bipartite, by the following lemma.

\begin{lemma}\label{bm:lem:second}
Let $G$ be a cubic graph on $2n$ vertices and let $M$ be a matching of size
$n-1$ such that $G-M$ is bipartite. Then the two classes of every bipartition
of $G-M$ have $n$ vertices each, the two vertices missed by $M$ lie in
different classes, and $G-M$ has a perfect matching.
\end{lemma}

\begin{proof}
In $G-M$ the two vertices missed by $M$ have degree three and all others
have degree two. Let $C,D$ be the classes of a bipartition of $G-M$, and let
$c$ and $d$ be the numbers of vertices of degree three in $C$ and in $D$.
Counting the edges of $G-M$ from both sides gives $2\abs C+c=2\abs D+d$, so
\[
  2(\abs C-\abs D)=d-c .
\]
Since $\abs C+\abs D=2n$, the difference $\abs C-\abs D$ is even, and the
left side is divisible by four. As $\abs{d-c}\le2$, we get
$\abs C=\abs D=n$ and $c=d=1$.

Let $v\in C$ and $w\in D$ be the two vertices of degree three. The number of
vertices of odd degree in a component is even, so $v$ and $w$ lie in the same
component. All other components are circuits, of even length because $G-M$ is
bipartite. In the component of $v$ and $w$, follow each of the three edges at
$v$ through vertices of degree two until $v$ or $w$ is reached. A trace
returning to $v$ uses two of the three edges at $v$, so either three or
exactly one of the traces end at $w$, and the same number holds at $w$. Hence
the component consists of three internally disjoint paths between $v$ and
$w$, or of a circuit through $v$, a circuit through $w$ and a path joining
$v$ to $w$. All paths between $v$ and $w$ have odd length, since $v$ and $w$
lie in different classes, and the circuits have even length.

In the first case take a perfect matching of one of the three paths and
perfect matchings of the interiors of the other two. In the second case take
perfect matchings of the two circuits and of the interior of the joining
path. Together with perfect matchings of the other components they form a
perfect matching of $G-M$.
\end{proof}

By \Cref{bm:lem:second} it remains to find a matching $M$ of size $n-1$ with
$G-M$ bipartite.

\subsection{The Petersen graph}

A matching as in \Cref{thm:matching} gives a $2$-bisection, as explained in
the Introduction, and the Petersen graph has no $2$-bisection. For the
matchings considered here the exception follows directly from the two rims.

\begin{lemma}\label{bm:lem:petersen}
The Petersen graph has no matching $M$ of size $4$ such that $G-M$ is
bipartite.
\end{lemma}

\begin{proof}
Let $A$ and $B$ be the rims, two pentagons. If two labels were adjacent on
both rims, the graph would contain a $4$-circuit. The Petersen graph has
girth five, so two labels are adjacent on $B$ exactly if they are
non-adjacent on $A$.

Suppose that $M$ exists. Give the two classes of a bipartition of $G-M$ the
signs $+$ and $-$. By \Cref{bm:lem:second} there are five vertices of each
sign. Call an edge of $G$ monochromatic if its ends have the same sign. The
monochromatic edges belong to $M$, so they form a matching. A circuit of odd
length has an odd number of monochromatic edges, and a matching in a pentagon
has at most two edges. Hence each rim has exactly one monochromatic edge. The
sign of that edge occurs three times on the rim and the other sign twice. As
there are five vertices of each sign in total, the majority signs of the two
rims are opposite. Let the majority on $A$ be $+$.

Let $x,y,z$ be the labels of the positive vertices of $A$, where $A_xA_y$ is
the monochromatic edge, and let $s,t$ be the labels of the negative ones. The
edge $A_xA_y$ belongs to $M$, so the spokes at $x$ and $y$ do not, and $B_x$
and $B_y$ are negative. The labels $x$ and $y$ are adjacent on $A$, hence
non-adjacent on $B$. The monochromatic edge of $B$ joins two of the three
negative vertices of $B$, so one of its ends is the third negative vertex
$B_w$, $w\ne x,y$. This edge belongs to $M$, so the spoke at $w$ does not,
and $A_w$ is positive. Therefore $w=z$, and the positive vertices of $B$ are
$B_s$ and $B_t$. The labels $s$ and $t$ are non-adjacent on $A$, because
their vertices have the minority sign. So they are adjacent on $B$, and
$B_sB_t$ is a second monochromatic edge of $B$, a contradiction.
\end{proof}

\subsection{Even rims and common adjacencies}

In two cases a bipartizing matching of size $n-1$ is found directly.

\begin{lemma}\label{bm:lem:elementary}
Let $G$ be a cycle permutation graph on $2n$ vertices. If $n$ is even, or if
two labels are adjacent on both rims, then $G$ has a matching $M$ of size
$n-1$ such that $G-M$ is bipartite.
\end{lemma}

\begin{proof}
If $n$ is even, let $M$ consist of all spokes except one. Then $G-M$ consists
of two even circuits joined by one edge, and it is bipartite.

Let $n$ be odd and let the labels $x$ and $y$ be adjacent on both rims.
Deleting $A_xA_y$ and $B_xB_y$ from the rims and adding the spokes at $x$ and
$y$ gives a Hamilton circuit $C$ of $G$. The edges outside $C$ form a perfect
matching $M'$. Colour the vertices of $C$ alternately with two colours. Each
colour occurs $n$ times, and $n$ is odd, so the vertices of one colour cannot
be matched among themselves. Hence some edge $e\in M'$ joins vertices of
different colours. Put $M=M'\setminus\set e$. Then $G-M=C+e$ is bipartite.
\end{proof}

From now on $n$ is odd and no two labels are adjacent on both rims. In
particular $n\ge5$, because all labels are adjacent on both rims if $n=3$.
By \Cref{pre:snark} both conditions hold for every permutation snark.
The rest of the proof uses only these two conditions, and it applies to
$3$-edge-colourable graphs and to permutation snarks alike.

\subsection{The path rule}

An \emph{alternating sequence} is a sequence $x_1,\dots,x_c$ of $c\ge2$
distinct labels in which consecutive labels are adjacent on one of the rims,
the rims being used alternately. The $c-1$ rim edges joining consecutive
labels are the \emph{selected} edges. Let $M$ consist of the selected edges
and of the spokes at the $n-c$ labels outside the sequence. This is a
matching of size $n-1$, since the two selected edges at a label
$x_2,\dots,x_{c-1}$ lie on different rims.

The labels $x_1,\dots,x_c$ divide each rim into $c$ arcs. An arc is
\emph{deleted} if it is a selected edge, and \emph{retained} otherwise.
Bipartiteness of $G-M$ is tested by the following rule on signs.

\begin{lemma}\label{bm:lem:rule}
Let signs be given to the vertices $A_x$ with $x$ in the alternating
sequence, and let $B_x$ have the sign opposite to that of $A_x$. If the ends
of every retained arc of length $l$ have different signs for odd $l$ and
equal signs for even $l$, then $G-M$ is bipartite.
\end{lemma}

\begin{proof}
The inner vertices of a retained arc are incident with spokes in $M$, so
in $G-M$ they lie on no edge outside the arc. The signs extend alternately
along each retained arc. The spokes of $G-M$ are those at
$x_1,\dots,x_c$, and their ends have opposite signs.
\end{proof}

\subsection{Sequences of three labels}

Fix a direction of each rim. As in \Cref{fr:sec-marks} we write $A$ and $B$
also for the permutations of the labels that map each label to its successor
on the rim $A$ and on the rim $B$. For
labels $x\ne y$ put $\bmpar_A(x,y)=1$ if the distance from $x$ to $y$ in the
direction of $A$ is odd, and $\bmpar_A(x,y)=-1$ if it is even. Define
$\bmpar_B$ in the same way. Since $n$ is odd, both functions are
antisymmetric.
The next lemma gives a condition under which an alternating sequence of three
labels suffices.

\begin{lemma}\label{bm:lem:three}
Let $x$ be a label and let $\kappa,\lambda\in\set{1,-1}$. If
\begin{equation}\label{bm:eq:test}
  \kappa=\bmpar_A(x,B^{\lambda}x)
  \quad\text{and}\quad
  \lambda=\bmpar_B(x,A^{\kappa}x),
\end{equation}
then the matching $M$ given by the alternating sequence
$A^{\kappa}x,\,x,\,B^{\lambda}x$ has the property that $G-M$ is
bipartite.
\end{lemma}

\begin{proof}
The three labels are distinct, since $A^{\kappa}x$ and
$B^{\lambda}x$ are different by the absence of a common adjacency. The
only selected edge of $A$ joins $x$ to $A^{\kappa}x$. Deleting it leaves
a path on all vertices of $A$ that starts at $A_x$ and runs against the
direction of $A$ if $\kappa=1$, and in the direction of $A$ if $\kappa=-1$.
Let the signs alternate along this path, with $+$ at $A_x$. If $d$ is the
distance from $x$ to $y$ in the direction of $A$, then $A_y$ has the sign
$(-1)^{n-d}$ for $\kappa=1$ and $(-1)^d$ for $\kappa=-1$. In both cases this
is $\kappa\,\bmpar_A(x,y)$. For $y=A^{\kappa}x$ the value is $+1$.

In the same way let the signs alternate on $B$ after deletion of the selected
edge, with $-$ at $B_x$. Then $B_y$ has the sign $-\lambda\,\bmpar_B(x,y)$ for
$y\ne x$, and this is $-1$ for $y=B^{\lambda}x$. All rim edges of $G-M$
join different signs. The spokes of $G-M$ are those at the three labels. The
spoke at $x$ joins different signs. The spoke at $B^\lambda x$ does so by
the first equation in \eqref{bm:eq:test}, and the spoke at $A^\kappa x$
by the second.
\end{proof}

The sequences in \Cref{bm:lem:three} correspond to the good configurations
used for $2$-bisections \citep[Definition~2.7]{AGLM19}. The next
lemma describes the graphs in which they are never available.

\begin{lemma}\label{bm:lem:normal}
Suppose that \eqref{bm:eq:test} fails for all $x$, $\kappa$ and $\lambda$.
Then, after reversing the direction of $B$ if necessary,
\begin{equation}\label{bm:eq:normal}
  \bmpar_B(x,A x)=1
  \quad\text{and}\quad
  \bmpar_A(x,B x)=-1
  \qquad\text{for every label $x$.}
\end{equation}
\end{lemma}

\begin{proof}
For a label $x$ consider the two maps
\[
  \lambda\mapsto\bmpar_A(x,B^{\lambda}x),\qquad
  \kappa\mapsto\bmpar_B(x,A^{\kappa}x)
\]
of $\set{1,-1}$ to itself. A fixed point $\kappa$ of their composition (the
second map followed by the first) would give a solution of
\eqref{bm:eq:test}. If one of the maps were constant, the composition would
be constant and would have a fixed point. So both maps are bijections of
$\set{1,-1}$, that is, multiplications by
\[
  a(x)=\bmpar_A(x,B x)\quad\text{and}\quad b(x)=\bmpar_B(x,A x),
\]
and $a(x)b(x)=-1$, since the composition has no fixed point. Bijectivity and
antisymmetry give
\[
  a(x)=-\bmpar_A(x,B^{-1}x)=\bmpar_A(B^{-1}x,x)=a(B^{-1}x).
\]
Hence $a$ is constant, and so is $b=-a$. If $b=1$ and $a=-1$, this is
\eqref{bm:eq:normal}. Otherwise $b=-1$ and $a=1$. Reversing the rim $B$ changes
the sign of $\bmpar_B$, so that now $\bmpar_B(x,A x)=1$. The successor of
$x$ on $B$ becomes the former $B^{-1}x$, and
$\bmpar_A(x,B^{-1}x)=-a(x)=-1$.
\end{proof}

\section{The grid}\label{bm:sec:grid}

\subsection{Definition and symmetries}

For integers $p,q\ge1$ put
\begin{equation}\label{bm:eq:param}
  D=2p+1,\qquad H=2q+1,\qquad
  m=\frac{DH+1}2=Hp+q+1=Dq+p+1 .
\end{equation}
For $(x,y)\in\mathbb Z^2$ define the two projections
\begin{equation}\label{bm:eq:uv}
  u=x-Hy,\qquad v=Dx+y .
\end{equation}
We now define the grids used in the rest of the section.

\begin{definition}\label{bm:def:grid}
Let $(\alpha,\beta)$ be one of the four pairs of permutations
\[
  (A,B),\qquad (B,A^{-1}),\qquad (A^{-1},B^{-1}),\qquad (B^{-1},A).
\]
A \emph{grid} for $(\alpha,\beta)$ with parameters $(p,q)$ consists of a set
of points of $\mathbb Z^2$, the \emph{marks}, each with a label and a sign
$+1$ or $-1$, and of two sets $\bmR,\bmS\subset\mathbb Z$, each unbounded
above and below, with the following properties.
\begin{enumerate}
\item A point is a mark if and only if $u\in\bmR$, and also if and only if
  $v\in\bmS$. The label and the sign of a mark are determined by $u$, and
  also by $v$. So the elements of $\bmR$ and of $\bmS$ carry labels and
  signs.
\item The permutation $\alpha$ maps the label of each element of $\bmR$ to
  the label of the next larger element, and these two elements have opposite
  signs. The difference of consecutive elements is at most $q$, and the
  difference of an element and the $n$th element after it is $m$.
\item The permutation $\beta$ maps the label of each element of $\bmS$ to
  the label of the next larger element, and these two elements have opposite
  signs. The difference of consecutive elements is at most $p$, and the
  difference of an element and the $n$th element after it is $m$.
\end{enumerate}
The rim with successor permutation $\alpha$ or $\alpha^{-1}$ is the
\emph{first rim} of the grid, and the other rim is the \emph{second rim}.
\end{definition}

Every element $u$ of $\bmR$ is the first projection of the mark $(u,0)$, and
every $v\in\bmS$ is the second projection of $(0,v)$. We collect consequences
of the definition.

\subhd{Repeated labels} Two marks have the same label if and only if their
first projections differ by a multiple of $m$, and if and only if their
second projections do. If the difference of the first (or of the second)
projections is $em$, then the signs differ by the factor $(-1)^e$, because
$n$ is odd.

\subhd{Steps} Call two marks \emph{horizontally consecutive} if they have the
same ordinate and no mark lies between them. The first projections are then
consecutive elements of $\bmR$. A step east to the next mark applies $\alpha$
to the label, has length at most $q$ and reverses the sign. In the same way a
step north to the next mark applies $\beta$ to the label, has length at most
$p$ and reverses the sign. The length of a horizontal step depends only on
the labels of its two ends, which are consecutive on the first rim, and we
call it the length of this edge of the first rim. The lengths of the $n$
edges of the first rim have sum $m$. The same holds for vertical steps and
the second rim.

\subhd{Translations} Translating a mark $(x_0,y_0)$ to the origin, and
multiplying all signs by the sign of this mark, gives again a grid for
$(\alpha,\beta)$ with the same parameters. Its sets are $\bmR-u_0$ and
$\bmS-v_0$, where $u_0,v_0$ are the projections of $(x_0,y_0)$. If two marks
have the same label, the translation taking one to the other maps marks to
marks and preserves labels.

\subhd{Quarter-turns} The map $(x,y)\mapsto(y,-x)$ takes a grid for
$(\alpha,\beta)$ with parameters $(p,q)$ to a grid for
$(\beta,\alpha^{-1})$ with parameters $(q,p)$. In fact, with $D$ and $H$
interchanged, the new projections are
\[
  y-D(-x)=v\qquad\text{and}\qquad Hy-x=-u,
\]
so the new sets are $\bmS$ and $-\bmR$, and the order in $-\bmR$ is reversed.
The four grids obtained by repeated quarter-turns are the four \emph{frames}.
A quarter-turn exchanges the first rim and the second rim. The half-turn
gives a grid for
$(\alpha^{-1},\beta^{-1})$ with parameters $(p,q)$.

\subsection{Existence}

We now construct a grid from the condition~\eqref{bm:eq:normal}.

\begin{lemma}\label{bm:lem:grid}
Let $n$ be odd, let no two labels be adjacent on both rims, and suppose that
\eqref{bm:eq:normal} holds. Then there is a grid for $(A,B)$.
\end{lemma}

\begin{proof}
By \eqref{bm:eq:normal} the distance from $x$ to $A x$ in the direction
of $B$ is odd. The distance from $x$ to $B x$ in the direction of $A$ is
even, so the distance from $x$ to $B x$ against the direction of $A$ is
odd. As there is no common adjacency, all these odd distances lie between $3$
and $n-2$.

Fix a label $o$. For $i,j\in\mathbb Z$ put $a_i=A^io$ and
$b_j=B^jo$. Define $\varphi\colon\mathbb Z\to\mathbb Z$ by $\varphi(0)=0$
and by letting $\varphi(i+1)-\varphi(i)$ be the distance from $a_i$ to
$a_{i+1}$ in the direction of $B$. Define $\psi$ by $\psi(0)=0$ and by
letting $\psi(j)-\psi(j+1)$ be the distance from $b_j$ to $b_{j+1}$ against
the direction of $A$. Then
\[
  b_{\varphi(i)}=a_i,\qquad a_{\psi(j)}=b_j .
\]
The function $\varphi$ is strictly increasing, $\psi$ is strictly decreasing,
and both preserve parity, as all increments are odd. The sum of $n$
consecutive increments of $\varphi$ is a multiple of $n$, because the label
returns, and it is odd. So there are odd integers $D,H$ with
\begin{equation}\label{bm:eq:periods}
  \varphi(i+n)=\varphi(i)+Dn,\qquad \psi(j+n)=\psi(j)-Hn ,
\end{equation}
and $D,H\ge3$ because each increment has absolute value at least $3$. Write
$D=2p+1$ and $H=2q+1$ with $p,q\ge1$, and define $m$ by
\eqref{bm:eq:param}.

Put
\[
  R_i=\frac{i-\psi(\varphi(i))}{2n},\qquad
  S_j=\frac{j-\varphi(\psi(j))}{2n}.
\]
These are integers. For the first, $a_{\psi(\varphi(i))}=b_{\varphi(i)}=a_i$
shows that the numerator is divisible by $n$. It is even since $\varphi$ and
$\psi$ preserve parity, and $n$ is odd. The same argument applies to $S_j$.
Both sequences are strictly increasing, because $\psi\circ\varphi$ and
$\varphi\circ\psi$ are strictly decreasing. From \eqref{bm:eq:periods} we
obtain
\begin{equation}\label{bm:eq:lift}
  R_{i+n}=R_i+m,\qquad S_{j+n}=S_j+m,\qquad
  S_{\varphi(i)}=DR_i,\qquad R_{\psi(j)}=-HS_j .
\end{equation}
The first equation holds since $\psi(\varphi(i+n))=\psi(\varphi(i))-DHn$, and
the second is analogous. For the third,
\[
  \varphi(\psi(\varphi(i)))=\varphi(i-2nR_i)=\varphi(i)-2DnR_i ,
\]
and for the fourth,
$\psi(\varphi(\psi(j)))=\psi(j-2nS_j)=\psi(j)+2nHS_j$.

Since $0<\varphi(i+1)-\varphi(i)<n$, equations \eqref{bm:eq:lift} give
\[
  D(R_{i+1}-R_i)=S_{\varphi(i+1)}-S_{\varphi(i)}<m=Dq+p+1 .
\]
As $p+1<D$, it follows that $R_{i+1}-R_i\le q$. In the same way
$H(S_{j+1}-S_j)<m=Hp+q+1$ and $S_{j+1}-S_j\le p$.

Let $\bmR=\set{R_i:i\in\mathbb Z}$ and $\bmS=\set{S_j:j\in\mathbb Z}$. Give
$R_i$ the label $a_i$ and the sign $(-1)^i$, and give $S_j$ the label $b_j$
and the sign $(-1)^j$. Let the marks be the points with $u\in\bmR$, with the
label and the sign of $u$. The second and third properties of
\Cref{bm:def:grid} have been shown. For the first, \eqref{bm:eq:param} and
\eqref{bm:eq:uv} give
\[
  v=Du+2my,\qquad u=-Hv+2mx .
\]
If $u=R_i$, then by \eqref{bm:eq:lift}
\[
  v=DR_i+2my=S_{\varphi(i)}+2my=S_j
  \qquad\text{with } j=\varphi(i)+2ny .
\]
Here $b_j=b_{\varphi(i)}=a_i$ and $(-1)^j=(-1)^i$, so $u$ and $v$ carry the
same label and the same sign. Conversely, if $v=S_j$, then
$u=-HS_j+2mx=R_{\psi(j)+2nx}\in\bmR$.
\end{proof}

\subsection{Corrections}

We restate \Cref{bm:lem:rule} in terms of a grid. Let $x_1,\dots,x_c$ with
$c\ge3$ be an alternating sequence, and choose for each $x_i$ a mark with
label $x_i$ and a sign $\delta(x_i)\in\set{1,-1}$, its \emph{correction}.
Give the vertex with label $x_i$ on the first rim the sign of its mark
multiplied by $\delta(x_i)$, and give the vertex on the second rim the
opposite sign.

Choose a half-open interval of length $m$. For each $x_i$ exactly one integer
in this interval has the form $u+em$, where $u$ is the first projection of
the chosen mark and $e\in\mathbb Z$. Call it the \emph{representative} of
$x_i$, and call $(-1)^e\delta(x_i)$ the \emph{effective correction}. The
\emph{first list} $\bmA$ consists of the labels $x_1,\dots,x_c$ in increasing
order of their representatives. The \emph{second list} $\bmB$ is defined in
the same way from the second projections, with an interval of its own.
The two lists give a criterion for $G-M$ to be bipartite.

\Needspace{4\baselineskip}
\begin{lemma}\label{bm:lem:lists}
Suppose that in each of the two lists
\begin{enumerate}
\item any two consecutive labels that are not joined by a selected edge of
  the corresponding rim have equal effective corrections, and
\item the last and the first label have opposite effective corrections.
\end{enumerate}
Then $G-M$ is bipartite, where $M$ is the matching given by the alternating
sequence.
\end{lemma}

\begin{proof}
Consider the first list. The representatives are elements of $\bmR$ in an
interval of length $m$, which contains exactly $n$ consecutive elements of
$\bmR$. So the first list gives the labels in their cyclic order on the first
rim. The sign of the representative $u+em$ is $(-1)^e$ times the sign of the
mark. Hence the sign given to the vertex $x_i$ of the first rim is the sign
of its representative multiplied by the effective correction.

Let an arc of length $l$ lead from a label to the next one in the list. The
signs of the two representatives differ by the factor $(-1)^l$. So the
condition of \Cref{bm:lem:rule} for this arc says that the effective
corrections are equal. The arc from the last label to the first one leads
from the last representative to the first representative increased by $m$. The
increase reverses the sign, so here the condition says that the effective
corrections are opposite. The second list is treated in the same way, all
signs being reversed.
\end{proof}

\section{Two staircases}\label{bm:sec:staircases}

\subsection{Usable steps}

Consider a grid and one of its four frames. Its parameters are again denoted
by $(p,q)$. Take a horizontal step between consecutive marks, and translate
its west end to the origin, so that it joins $(0,0)$ to $(r,0)$ with
$1\le r\le q$. All steps below lead to the next mark in the given direction.
The \emph{width} and the \emph{rise} of a staircase are the total lengths of
its horizontal and of its vertical steps.

\begin{itemize}
\item The \emph{left staircase} starts at $(r,0)$, goes west to $(0,0)$ and
then alternately north and west. It stops as soon as its width is greater
than $q$. Let $\ell$ be its rise. The left staircase is \emph{short} if its
width is at most $q+r$ and $\ell<p$.
\item The \emph{right staircase} starts at $(0,0)$, goes east to $(r,0)$ and
then alternately north and east. It stops as soon as its width is greater
than $q$ or its rise is greater than $p$. Let $Y$ be its rise before its last
horizontal step.
\end{itemize}

The right staircase \emph{stops horizontally} if its last step is horizontal,
and \emph{stops vertically} otherwise. In the second case the last horizontal
step is the one before the last vertical step. The step from $(0,0)$ to
$(r,0)$ is \emph{usable} in the given frame if the left staircase is short
and at least one of the following conditions holds.
\begin{enumerate}
\item $Y>\ell$.
\item $Y\le\ell$, and the right staircase stops horizontally with width at
  most $q+r$.
\item $Y\le\ell$, and the right staircase stops vertically.
\end{enumerate}

\Needspace{8\baselineskip}
We call a grid \emph{uniform} if $p=q$ and all edges of both rims have
length one.
Grids that are not uniform are handled by the following proposition.

\begin{proposition}\label{bm:prop:global}
A grid that is not uniform has a usable step in at least one of its four
frames.
\end{proposition}

The proof occupies the rest of this section. We assume that no frame has a
usable step and show that the grid is uniform.

\subsection{Windows}

Fix a frame with parameters $(p,q)$. Divide every edge of the first rim into
unit intervals, called \emph{slots}, as many as its length. There are $m$
slots. A \emph{sided slot} is a slot together with one of two sides, upper
and lower. With an upper slot we use the given frame, and with a lower slot
the frame obtained by the half-turn. Both frames have parameters $(p,q)$.
Staircases are considered up to translations that preserve labels.

Let $s$ be a sided slot. In its frame traverse $s$ from east to west and
continue along the staircase that goes alternately west and north, until $q$
further slots have been traversed. If the edge containing $s$ is not
exhausted, the walk first continues to its west end. The part traversed is
the \emph{west window} of $s$. It consists of $q+1$ slots and of the vertical
steps between them. Let $b_{\bmw}(s)$ be the total length of these vertical
steps, and let $s^{\bmw}$ be the last slot taken with the side opposite to
that of $s$. The \emph{east window} of $s$, the number $b_{\bme}(s)$ and the
sided slot $s^{\bme}$ are defined in the same way with the staircase that
goes alternately east and north.

The frame of $s^{\bmw}$ is obtained from that of $s$ by a half-turn, which
interchanges west and east and also north and south. So the west window of
$s^{\bmw}$ is the west window of $s$ traversed backwards. Hence
$s\mapsto s^{\bmw}$ is an involution without fixed points, and
$b_{\bmw}(s^{\bmw})=b_{\bmw}(s)$. The same holds for $s\mapsto s^{\bme}$ and
$b_{\bme}$. We call $\set{s,s^{\bmw}}$ a \emph{west pair} and
$\set{s,s^{\bme}}$ an \emph{east pair}. Each pair contains exactly one upper
slot, so there are $m$ west pairs and $m$ east pairs.

With $t_+=\max(t,0)$, the \emph{weight} of a west pair is
$(p-b_{\bmw}(s))_+$ and the weight of an east pair is $(p-b_{\bme}(s))_+$. Let
$\Delta_{\bmw}$ and $\Delta_{\bme}$ be the sums of the weights of all west
pairs and of all east pairs.
The two sums are compared in the next lemma.

\begin{lemma}\label{bm:lem:injection}
If no frame has a usable step, then $\Delta_{\bmw}\le\Delta_{\bme}$, and the
inequality is strict if $\Delta_{\bmw}>0$.
\end{lemma}

\begin{proof}
Call a sided slot $s$ \emph{good} if $b_{\bmw}(s)<p$ and, in the frame of
$s$, the edge containing $s$ has a short left staircase. In the left staircase
of this edge number the slots from east to west by $0,1,2,\dots$, continuing
the west--north walk past the end of the staircase if necessary. If the edge
has length $r$, then $s$ has a number $i$ with $0\le i\le r-1$, and the west
window of $s$ consists of the slots $i,\dots,i+q$. The left staircase ends
with the step that contains the slot $q$. There is no vertical step between
the slots $0$ and $i$. Hence the vertical steps before the slot $q$ all lie
in the west window of $s$, and
\begin{equation}\label{bm:eq:leftrise}
  \ell\le b_{\bmw}(s).
\end{equation}

\emph{Every west pair of positive weight contains a good slot.} Let $s$ be
the element of the pair on the longer edge, chosen arbitrarily if the two
lengths are equal. Let $r$ be the length of its edge and $r'\le r$ the length
of the edge containing $s^{\bmw}$. With the numbering above, $s^{\bmw}$ has
the number $q+i$. If the step containing the slot $q$ also contains the slot
$q+i$, it has length $r'$. It starts at width at most $q$, so the left
staircase has width at most $q+r'\le q+r$. Otherwise this step ends before
the slot $q+i$, and the width is at most $q+i<q+r$. By
\eqref{bm:eq:leftrise}, $\ell\le b_{\bmw}(s)<p$. So the left staircase is
short, and $s$ is good.

\emph{Let $s$ be any good slot.} Let $r$ be the length of its edge. The left
staircase is short and the edge is not usable in the frame of $s$. Hence the
right staircase stops horizontally with width greater than $q+r$, and
$Y\le\ell$. Number the slots of the right staircase from west to east by
$0,1,2,\dots$. Its last step starts at width at most $q$ and ends at width at
least $q+r+1$. So it contains the slots $q,\dots,q+r$, and its length is
greater than $r$. If $s$ has the number $i$ from the east, it has the number
$r-1-i$ from the west. The last slot of its east window has the number
$q+r-1-i$, which lies between $q$ and $q+r-1$. Therefore $s^{\bme}$ lies on
the last step, which is a strictly longer edge than that of $s$. The vertical
steps in the east window of $s$ are all vertical steps of the right
staircase, so
\[
  b_{\bme}(s)=Y\le\ell\le b_{\bmw}(s)<p .
\]

Assign to every good slot $s$ the east pair $\set{s,s^{\bme}}$. By the last
display its weight is at least the weight of the west pair of $s$. The
assignment is injective, since $s$ is the element of $\set{s,s^{\bme}}$ on
the strictly shorter edge. Every west pair of positive weight contains one or
two good slots. Hence $\Delta_{\bme}$ is at least the sum of the weights of
the west pairs, each multiplied by its number of good slots. This gives
$\Delta_{\bmw}\le\Delta_{\bme}$. For strict inequality it suffices to find a
west pair of positive weight in which both slots are good.

Suppose that $\Delta_{\bmw}>0$, and take the west window of a slot in a west
pair of positive weight. Extend it at both ends to complete horizontal steps.
This staircase has width greater than $q$ and rise less than $p$. As long as
possible, remove the first or the last horizontal step, together with the
adjacent vertical step, so that the width remains greater than $q$. Let $Z$
be the resulting staircase. It has at least two horizontal steps, because
each has length at most $q$. Removing its first or its last horizontal step
makes the width at most $q$, and the rise of $Z$ is less than $p$. Let $s$ be
the first slot of $Z$. The slot of $Z$ with number $q$ lies on the last step,
since the steps before it have total length at most $q$. So the west window
of $s$ begins on the first step of $Z$ and ends on the last step, and
$b_{\bmw}(s)$ is the rise of $Z$, which is less than $p$.

The left staircase of the first step of $Z$ is $Z$ itself. Its width is at
most $q$ plus the length of the first step, so it is short, and $s$ is good.
In the frame of $s^{\bmw}$ the left staircase of the edge containing
$s^{\bmw}$ is $Z$ traversed backwards. It stops only at the end of $Z$, since
the width without the first step of $Z$ is at most $q$. Its width is at most
$q$ plus the length of the last step of $Z$. So it is short, and $s^{\bmw}$
is good.
\end{proof}

\subsection{Counting nested windows}

Apply a quarter-turn to the fixed frame. The parameters become $(q,p)$. Let
$\Delta'_{\bmw}$ and $\Delta'_{\bme}$ be the sums of the weights of the west
pairs and of the east pairs in the new frame. If no frame has a usable step,
\Cref{bm:lem:injection} also gives $\Delta'_{\bmw}\le\Delta'_{\bme}$, with
strict inequality if $\Delta'_{\bmw}>0$.
\Needspace{8\baselineskip}
The four sums are related by the following identity.

\begin{lemma}\label{bm:lem:balance}
In every grid,
\begin{equation}\label{bm:eq:balance}
  \Delta_{\bmw}-\Delta'_{\bme}=(p-q)m=\Delta_{\bme}-\Delta'_{\bmw} .
\end{equation}
\end{lemma}

\begin{proof}
In the original frame, east in the new frame is north, and north in the new
frame is west, since $(x,y)$ is mapped to $(y,-x)$. So an east window in the
new frame runs alternately north and west in the original frame. It contains
$p+1$ vertical slots, the unit intervals of the vertical steps, and the
horizontal steps between them. If $w$ is the total length of these horizontal
steps, the weight of the pair is $(q-w)_+$.

Divide the vertical steps into slots as well. Follow the staircases that go
alternately west and north. On the labels, a west step followed by a north
step acts as the permutation $\beta\alpha^{-1}$. Every label lies in exactly
one cycle of this permutation, so each edge of the first rim and each edge of
the second rim occurs exactly once in the closed walks obtained from its
cycles. Write each closed walk as a cyclic word in horizontal and vertical
slots and unroll it to a periodic two-way infinite word. We count positions
in these words modulo the periods. There are $m$ horizontal and $m$ vertical
slots modulo the periods.

A \emph{horizontal window} in such a word starts and ends with a horizontal
slot and contains exactly $q+1$ horizontal slots. A \emph{vertical window}
starts and ends with a vertical slot and contains exactly $p+1$ vertical
slots. The horizontal windows are the west windows of the $m$ upper slots of
the original frame, and the vertical windows are the east windows of the $m$
upper slots of the new frame. Hence
\begin{equation}\label{bm:eq:twosums}
  \Delta_{\bmw}=\sum(p-z)_+,\qquad \Delta'_{\bme}=\sum(q-w)_+ .
\end{equation}
The first sum is over the horizontal windows, and $z$ is the number of
vertical slots in the window. The second sum is over the vertical windows,
and $w$ is the number of horizontal slots in the window.

Count the pairs consisting of a horizontal window and a vertical window
contained in it. A horizontal window with $z$ vertical slots contains
$(z-p)_+$ vertical windows. A horizontal window containing a given vertical
window with $w$ horizontal slots has $q+1-w$ further horizontal slots, at
least one on each side, and it is determined by the number of them on the
left. So there are $(q-w)_+$ such horizontal windows. Therefore
\begin{equation}\label{bm:eq:nested}
  \sum(z-p)_+=\sum(q-w)_+=\Delta'_{\bme}.
\end{equation}
A vertical slot lies in exactly $q$ horizontal windows, one for each number
$1,\dots,q$ of horizontal slots of the window on its left. So
\begin{equation}\label{bm:eq:average}
  \sum z=qm .
\end{equation}
By \eqref{bm:eq:twosums}, \eqref{bm:eq:nested} and \eqref{bm:eq:average},
\[
  \Delta_{\bmw}-\Delta'_{\bme}
  =\sum\bigl((p-z)_+-(z-p)_+\bigr)=\sum(p-z)=(p-q)m .
\]

For the second equation follow the staircases that go alternately east and
north. They correspond to the cycles of $\beta\alpha$, and again every edge
of each rim occurs exactly once. The east windows of the original frame are
the horizontal windows of these words. A west window of the new frame runs
alternately south and west in the original frame. Traversed backwards, it
runs east and north and is a vertical window of these words. Reversal does
not change the number of horizontal slots. The same count gives
$\Delta_{\bme}-\Delta'_{\bmw}=(p-q)m$.
\end{proof}

\subsection{The case of equality}

\begin{proof}[Proof of \Cref{bm:prop:global}]
Suppose that no frame has a usable step. By \eqref{bm:eq:balance},
\[
  \Delta_{\bmw}+\Delta'_{\bmw}=\Delta_{\bme}+\Delta'_{\bme} .
\]
Since $\Delta_{\bmw}\le\Delta_{\bme}$ and $\Delta'_{\bmw}\le\Delta'_{\bme}$,
both inequalities are equalities. By the strictness in
\Cref{bm:lem:injection}, $\Delta_{\bmw}=\Delta'_{\bmw}=0$. So every west
window has rise at least $p$. By \eqref{bm:eq:average} the average rise of
the $m$ west windows is $q$, and hence $q\ge p$. The same argument in the new
frame gives $p\ge q$. Therefore $p=q$, and every west window has rise exactly
$p$.

Take the west window of any upper slot $s$ and extend it to complete
horizontal steps. The resulting staircase $Z$ has width greater than $q$ and
rise $p$. Suppose that the width remains greater than $q$ after removal of
the first or the last horizontal step together with the adjacent vertical
step. The remaining staircase has rise less than $p$, and it contains the west
window of its first slot. This contradicts the fact that all west windows
have rise $p$. So removal of the first or of the last horizontal step makes
the width at most $q$.

Translate $Z$ so that its first step goes from $(r,0)$ to $(0,0)$, and let
$(-d,p)$ be its last mark. Then $r+d>q$, and $d\le q$ by the last paragraph.
The first projection of the last mark is $-d-Hp$. Since $m=Hp+q+1$, the set
$\bmR$ also contains
\[
  -d-Hp+m=q+1-d,\qquad 1\le q+1-d\le r .
\]
No element of $\bmR$ lies strictly between $0$ and $r$, because $(0,0)$ and
$(r,0)$ are consecutive marks. So $q+1-d=r$, and the width of $Z$ is
$r+d=q+1$. This is the number of slots in the west window of $s$, so $s$ is
the first slot of its edge.

This holds for every upper slot $s$. Hence all edges of the first rim have
length one, and $m=n$. The $n$ edges of the second rim have positive integral
lengths with sum $m=n$, so they also have length one. The grid is uniform.
\end{proof}

\section{The path of a usable step}\label{bm:sec:path}

\subsection{The path and the main statement}

Fix a frame with a usable step from $(0,0)$ to $(r,0)$, and let the mark
$(0,0)$ have the sign $+1$. Starting at the origin, follow the left staircase
north and west and the right staircase east and north. Denote the marks by
\begin{equation}\label{bm:eq:marks}
\begin{aligned}
  U_0=W_0&=(0,0),\\
  P_j&=(-d_{j-1},Z_j), & U_j&=(-d_j,Z_j) &&(j\ge1),\\
  V_i&=(X_i,Y_{i-1}), & W_i&=(X_i,Y_i) &&(i\ge1),
\end{aligned}
\end{equation}
where $d_0=Z_0=Y_0=0$ and $X_1=r$. The sequences $d_j,Z_j,X_i,Y_i$ are
strictly increasing. Let $U_a$ be the end of the left staircase, and let
$V_k$ be the end of the last horizontal step of the right staircase. The left
staircase of \Cref{bm:sec:staircases} also contains the step from $V_1$ to
$W_0$, so its width is $d_a+r$.

Since $r\le q$, we have $a\ge1$. The first two steps of the right staircase
have lengths $r\le q$ and at most $p$, so $k\ge2$. From the definitions,
\begin{equation}\label{bm:eq:bounds}
  \begin{gathered}
  d_{a-1}\le q-r<d_a\le q,\qquad Z_a=\ell<p,\\
  X_{k-1}\le q,\qquad 1\le Y_{k-1}=Y\le p .
  \end{gathered}
\end{equation}
The \emph{initial path} is
\begin{equation}\label{bm:eq:path}
  U_a,P_a,U_{a-1},P_{a-1},\dots,U_1,P_1,W_0,V_1,W_1,\dots,V_{k-1},W_{k-1}.
\end{equation}
Consecutive marks are joined alternately by horizontal and by vertical steps.
We identify a mark of the path with its label once the labels are known to be
distinct. The \emph{left marks} are $U_0,\dots,U_a$ and $P_1,\dots,P_a$, so
$W_0=U_0$ is a left mark. The marks $V_i$ and $W_i$ with $i\ge1$ are the
\emph{right marks}.
The next proposition shows that a usable step always leads to a bipartizing
matching.

\begin{proposition}\label{bm:prop:local}
Suppose that the step from $(0,0)$ to $(r,0)$ is usable. The matching $M$
given by at least one of the following sequences of marks has the property
that $G-M$ is bipartite. In all of them the labels are distinct.
\begin{enumerate}
\item If $Y>\ell$: the initial path.
\item If $Y\le\ell$ and the right staircase stops horizontally with width at
  most $q+r$: the initial path followed by $V_k$.
\item If $Y\le\ell$ and the right staircase stops vertically: the initial path
  followed by $V_k$, or the initial path followed by $V_k$ and $W_k$.
\end{enumerate}
\end{proposition}

We refer to the three possibilities as cases (i), (ii) and (iii). In this
section we determine the two lists of \Cref{bm:lem:lists}. The corrections are
found in \Cref{bm:sec:signs}.

\subsection{The initial path}

We write $u(\cdot)$ and $v(\cdot)$ for the projections of a mark.

\subhd{Distinct labels} Every left mark has $-q\le x\le0$ and
$0\le y\le p-1$, so $u\ge-q-H(p-1)=q+1-Hp>r-Hp$ and $u\le0$. The right marks
of the initial path have $r\le x\le q$ and $0\le y\le p$, so $u\ge r-Hp$.
Moreover $u(V_1)=r$, and the other ones have $y\ge1$ and $u\le q-H<0$. Thus
all first projections lie in
\begin{equation}\label{bm:eq:interval}
  [\,r-Hp,\;r\,],
\end{equation}
an interval of length $Hp<m$. The abscissae of any two marks of the initial
path differ by at most $2q<H$. So two marks with the same first projection
have the same ordinate and the same abscissa. The points in
\eqref{bm:eq:path} are distinct. Hence so are their first projections, and
their labels are distinct.

\subhd{The first list} Take representatives in a half-open interval of length
$m$ containing \eqref{bm:eq:interval}, without any shift. For two marks of the
initial path at different heights, the higher one has the smaller first
projection, because the abscissae differ by less than $H$. At equal height
the order is that of the abscissae. Two horizontally consecutive marks have
consecutive first projections in $\bmR$, so no other label comes between
them. Therefore $\bmA$ consists of the \emph{horizontal pairs}
\begin{equation}\label{bm:eq:horiz}
  (U_j,P_j)\ \ (j=a,\dots,1)\qquad\text{and}\qquad
  (W_i,V_{i+1})\ \ (i=k-2,\dots,0)
\end{equation}
and of the single label $W_{k-1}$. The left pairs $(U_j,P_j)$ appear in the
order of decreasing $j$, the pairs $(W_i,V_{i+1})$ in the order of decreasing
$i$, and the two sequences are interleaved. The last pair is $(W_0,V_1)$,
which is the only one of height $0$. If $Y>\ell$, the first label is
$W_{k-1}$. If $Y\le\ell$, the first label is $U_a$.

\subhd{The second list} Take representatives in the interval
$(Z_1,Z_1+m]$. Shift the second projections of all left marks, including
$U_0=W_0$, by $m$ and leave those of the right marks unchanged. All heights
lie between $0$ and $p<D$, so among the left marks, and among the right marks,
the second projection increases with the abscissa, and at equal abscissa with
the height.

By \eqref{bm:eq:param},
\begin{equation}\label{bm:eq:vUa}
  v(U_a)+m=D(q-d_a)+p+1+\ell .
\end{equation}
This is greater than $Z_1$ as $Z_1\le\ell$. Since $q-d_a\le r-1$ and
$\ell\le p-1$, it is at most $D(r-1)+2p=Dr-1$. The other left marks satisfy
\[
  v+m\ge v(U_{a-1})+m\ge D(q-d_{a-1})+p+1\ge Dr+p+1 ,
\]
and the largest values are $v(U_0)+m=m$ and $v(P_1)+m=m+Z_1$. For the right
marks,
\[
  Dr=v(V_1)\le v\le Dq+p=m-1 ,
\]
and $v(W_1)\le Dr+p$. So all these numbers lie in $(Z_1,Z_1+m]$. The first
three labels of $\bmB$ are $U_a,V_1,W_1$, and the last two are $U_0,P_1$.
Vertically consecutive marks have consecutive second projections in $\bmS$
and, in the pairs below, equal shifts. Therefore $\bmB$ consists of the single
label $U_a$, in the first place, followed by the \emph{vertical pairs}
\begin{equation}\label{bm:eq:vert}
  (U_j,P_{j+1})\ \ (j=a-1,\dots,0)\qquad\text{and}\qquad
  (V_i,W_i)\ \ (i=1,\dots,k-1).
\end{equation}
The left pairs appear in the order of decreasing $j$, the right pairs in the
order of increasing $i$, and the two sequences are interleaved, with
$(V_1,W_1)$ first and $(U_0,P_1)$ last.

This describes both lists in case (i). In the rest of this section
$Y\le\ell$.

\subsection{A horizontal stop}

In case (ii) we have $q<X_k\le q+r$, and $V_k=(X_k,Y)$ is added to the initial
path.

\subhd{The first list} We have $u(V_k)=X_k-HY\le2q-H<0$. Also $X_k>r$ and
$Y\le\ell<p$ give $u(V_k)>r-Hp$. So $u(V_k)$ lies in \eqref{bm:eq:interval}
and needs no shift. Suppose that $V_k$ has the same label as a mark of the
initial path with coordinates $(x,y)$. Both first projections lie in an
interval of length less than $m$, so they are equal, and $X_k-x=H(Y-y)$. All
marks of the initial path except $U_a$ have $x\ge-d_{a-1}$ and $x<X_k$, and
then
\[
  0<X_k-x\le q+r+d_{a-1}\le2q<H
\]
by \eqref{bm:eq:bounds}, a contradiction. For $U_a$ we get
$0<X_k+d_a=H(Y-\ell)\le0$, a contradiction as well. So the labels are
distinct.

The mark $V_k$ follows $W_{k-1}$ horizontally, so in $\bmA$ the single label
$W_{k-1}$ is replaced by the pair $(W_{k-1},V_k)$. This is the first right
pair in \eqref{bm:eq:horiz}, now with $i$ running from $k-1$ to $0$. The list
consists of horizontal pairs only. Its first label is $U_a$, and its last
pair is $(W_0,V_1)$.

\subhd{The second list} We shift $v(V_k)$ by $-m$. By \eqref{bm:eq:param},
\[
  v(V_k)-m=D(X_k-q-1)+p+Y .
\]
Since $X_k\ge q+1$, this is greater than $p\ge Z_1$. Since $X_k-q-1\le r-1$
and $Y\le p-1$, it is at most $D(r-1)+2p-1<Dr$. So $\bmB$ begins with the two
single labels $U_a$ and $V_k$, in one of the two orders, and continues with
the vertical pairs \eqref{bm:eq:vert} as before. Both single labels are
shifted by an odd multiple of $m$.

\subsection{A vertical stop}\label{bm:sub:vertical}

In case (iii) we have $X_k\le q$ and $Y_k>p$. Write $Y_k=p+\eta$. The last
vertical step has length at most $p$, so $1\le\eta\le Y$.

\subhd{The label $V_k$} The mark $V_k=(X_k,Y)$ satisfies $r\le X_k\le q$ and
$1\le Y\le p$. The arguments for the initial path use only such bounds, so
they apply to the initial path followed by $V_k$. The labels are distinct, no
shift of $V_k$ is needed in either list, and in $\bmA$ the pair
$(W_{k-1},V_k)$ replaces the single label $W_{k-1}$. Since $Y\le\ell$, the
first label of $\bmA$ is $U_a$.

\subhd{The label $W_k$ in the second list} We claim that $X_k<q$. Suppose
that $X_k=q$. Then
\[
  v(V_k)=Dq+Y<m\le Dq+p+\eta=v(W_k) .
\]
The marks $V_k$ and $W_k$ are vertically consecutive, and $m\in\bmS$ since
$0\in\bmS$. So $v(W_k)=m$. Then $W_k$ has the label of the origin and, by the
rule for repeated labels, the opposite sign. But there are $2k$ steps from
$W_0$ to $W_k$, and each step reverses the sign, a contradiction. Hence
$X_k\le q-1$, and
\[
  v(W_k)=DX_k+p+\eta\le D(q-1)+2p<m .
\]
So $W_k$ needs no shift in $\bmB$. It completes the pair $(V_k,W_k)$, the last
right pair, which precedes $(U_0,P_1)$.

\subhd{The label $W_k$ in the first list} Here we shift by $m$. By
\eqref{bm:eq:param},
\begin{equation}\label{bm:eq:shift}
  u(W_k)+m=X_k-q-H(\eta-1).
\end{equation}
This number is negative, as $X_k<q$. It is greater than $u(V_k)=X_k-HY$, as
the difference is $H(Y-\eta+1)-q\ge H-q>0$. So it lies in
\eqref{bm:eq:interval}.

We show that the label of $W_k$ is different from all others, that is, that
\eqref{bm:eq:shift} is not the first projection of another mark of the path.
Let $(x,y)$ be a right mark or $W_0$. Then $0\le x\le X_k$, and
\[
  -q\le X_k-q-x<0 .
\]
So $X_k-q-x$ is not a multiple of $H$, and \eqref{bm:eq:shift} differs from
$x-Hy$. Suppose that \eqref{bm:eq:shift} equals $u(U_j)$ with $1\le j\le a$.
Then $W_k$ and $U_j$ have opposite signs, since the shift by $m$ reverses the
sign. However, there are $2j$ steps from the origin to $U_j$ and $2k$ steps to
$W_k$, so both have the sign $+1$. Suppose finally that \eqref{bm:eq:shift}
equals $u(P_j)$ with $1\le j\le a$. Then $W_k$ and $P_j$ have the same label.
The marks preceding them vertically are $V_k$ and $U_{j-1}$, and these also
have the same label, which was excluded before.

So all labels are distinct. No label comes between the two members of a
horizontal pair, and therefore $W_k$ stands between two pairs of $\bmA$. It
comes after the first right pair $(W_{k-1},V_k)$ and before the last pair
$(W_0,V_1)$. Its representative has an odd shift.

\subhd{Example} Let $p=q=4$, so that $D=H=9$ and $m=41$, and let $\bmR$
consist of all integers except those congruent to one of
$8,9,17,18,21,22,30,31$ modulo $41$. This gives a grid with $n=33$. For the
step from $(0,0)$ to $(1,0)$ the marks are
\begin{gather*}
  U_2=(-4,2),\ P_2=(-3,2),\ U_1=(-3,1),\ P_1=(0,1),\ W_0=(0,0),\\
  V_1=(1,0),\ W_1=(1,1),\ V_2=(2,1),\ W_2=(2,2),\ V_3=(3,2),\ W_3=(3,5).
\end{gather*}
Here $\ell=Y=2$, the right staircase stops vertically, and
\begin{align*}
  \bmA&:\ (U_2,P_2)\ (W_2,V_3)\ (U_1,P_1)\ (W_1,V_2)\ W_3\ (W_0,V_1),\\
  \bmB&:\ U_2\ (V_1,W_1)\ (U_1,P_2)\ (V_2,W_2)\ (V_3,W_3)\ (U_0,P_1).
\end{align*}

\section{Corrections on the two lists}\label{bm:sec:signs}

In this section we prove \Cref{bm:prop:local}. By \Cref{bm:lem:lists} we have
to find corrections $\delta$ such that in each list effective corrections are
equal on consecutive labels that do not form a pair, and opposite on the last
and the first label. In all cases we prescribe
\begin{equation}\label{bm:eq:prescribed}
  \delta(U_a)=1,\qquad \delta(V_1)=-1 .
\end{equation}

\subsection{A map between the pairs}

Put $N=k-1$ in case (i) and $N=k$ in case (iii), and let $T=W_N$ in both
cases. In case (i), $T$ is the first label of $\bmA$. In case (iii) let the
lists first contain $T$. In both cases the right horizontal pairs are
$(W_i,V_{i+1})$ with $0\le i\le N-1$, and the right vertical pairs are
$(V_i,W_i)$ with $1\le i\le N$.

For $1\le j\le a$ and $1\le i\le N$ define $\pi(j)$ and $\tau(i)$ by
\begin{equation}\label{bm:eq:pitau}
\begin{aligned}
  \set{i':(W_{i'},V_{i'+1})\text{ precedes }U_j\text{ in }\bmA}
    &=\set{\pi(j),\dots,N-1},\\
  \set{j':(U_{j'},P_{j'+1})\text{ precedes }V_i\text{ in }\bmB}
    &=\set{\tau(i),\dots,a-1},
\end{aligned}
\end{equation}
where $\pi(j)=N$ and $\tau(i)=a$ if the set is empty. The sets have this form
because the pairs appear in the order of decreasing indices $i'$ and $j'$. The
pairs $(W_0,V_1)$ and $(U_0,P_1)$ are the last ones of their lists, so
$\pi(j)\ge1$ and $\tau(i)\ge1$. Hence
\[
  \Phi(i)=\pi(\tau(i))\qquad(1\le i\le N)
\]
is a map from $\set{1,\dots,N}$ to itself.

\subsection{A vertical stop with \texorpdfstring{$\Phi(N)=N$}{Phi(N)=N}}

In case (iii) with $\Phi(N)=N$ we take the path that ends with $T=W_k$. Put
$j_0=\tau(N)$. Then $\pi(j_0)=N$, so no right pair precedes $U_{j_0}$ in
$\bmA$. As $U_a$ is the first label and $T$ comes after a right pair, $\bmA$
begins with the pairs $(U_a,P_a),\dots,(U_{j_0},P_{j_0})$.

Let $\delta=1$ on $U_a$, on $T$ and on both members of each left vertical
pair $(U_j,P_{j+1})$ with $j_0\le j\le a-1$. Let $\delta=-1$ on all other
labels. This agrees with \eqref{bm:eq:prescribed}. The labels with
$\delta=1$ are $T$, $U_a,\dots,U_{j_0}$ and $P_a,\dots,P_{j_0+1}$.

In $\bmA$ only $T$ is shifted, and its effective correction is $-1$. So the
effective corrections are $1$ from $U_a$ through $U_{j_0}$ and $-1$ from
$P_{j_0}$ to the end of the list.

In $\bmB$ exactly the left labels are shifted. The effective corrections are
$-1$ on $U_a$ and on the left pairs with $j\ge j_0$, and these are the left
labels that precede $V_N$, by the definition of $j_0=\tau(N)$. They are $1$ on
the other left labels, which come after $T$. They are $-1$ on all right labels
except $T$, and $(V_N,T)$ is the last right pair. So the effective
corrections are $-1$ from the beginning through $V_N$ and $1$ from $T$ to the
end.

In each list the effective correction changes exactly once, between the two
members of a pair, and the last and the first label have opposite effective
corrections. By \Cref{bm:lem:lists} this proves \Cref{bm:prop:local} in this
case.

\subsection{Links and requirements}

Now consider case (i), case (ii), and case (iii) with $\Phi(N)\ne N$. In the
last case we take the path that ends with $V_k=V_N$, and we call it the
\emph{trimmed} case. The label $T$ is then omitted from both lists, and
$V_N$ becomes a single label of $\bmB$. The numbers $\pi(j)$ and $\tau(i)$
stay the same.

In addition to \eqref{bm:eq:prescribed} we prescribe
\[
  \delta(T)=1\ \text{ in case (i)},\qquad
  \delta(V_k)=1\ \text{ in case (ii)}.
\]
The labels whose corrections are not prescribed are called \emph{ordinary}.
Every ordinary label belongs to a horizontal pair. Let $h=1$ on the first and
$h=-1$ on the second member of a horizontal pair. Let $t=1$ on the first and
$t=-1$ on the second member of a vertical pair, and in the trimmed case put
$t(V_N)=1$. Then for ordinary labels
\begin{equation}\label{bm:eq:ht}
  \begin{array}{c|cccc}
   & U_j\ (0\le j\le a-1) & P_j & V_i & W_i\ (i\ge1)\\ \hline
   h & 1 & -1 & -1 & 1\\
   t & 1 & -1 & 1 & -1
  \end{array}
\end{equation}
so $t=h$ on the left labels, including $U_0=W_0$, and $t=-h$ on the right
labels.

Write $\delta=h\xi$ on the ordinary labels, where the signs $\xi$ are to be
found. In $\bmA$ no ordinary label is shifted. In $\bmB$ the left ordinary
labels are shifted by $m$ and the right ones are not shifted. So the
effective correction of an ordinary label is
\begin{equation}\label{bm:eq:effective}
  h\xi\ \text{ in }\bmA,\qquad -t\xi\ \text{ in }\bmB .
\end{equation}

Call two ordinary labels \emph{linked} in a list if the first one is the
second member of a pair, the second one is the first member of a pair, and
they are consecutive in the list. By \eqref{bm:eq:effective} the effective
corrections of two linked labels $x$ and $x'$ are equal if and only if
\begin{equation}\label{bm:eq:link}
  \xi(x')=-\xi(x).
\end{equation}
The remaining conditions of \Cref{bm:lem:lists} involve a prescribed label,
the label $V_N$ in the trimmed case, or the last and the first label of a
list. We express them as \emph{requirements} on the signs $\xi$ of single
ordinary labels.

\subhd{All cases} The first list ends with $V_1$ and begins with $U_a$ or, in
case (i), with $T$. The effective corrections are $-1$ and $1$, as required.
The second list begins with the single label $U_a$, in case (ii) with $U_a$
and $V_k$, and the next label is $V_1$. All of these have effective
correction $-1$. The last label of $\bmB$ is $P_1$, and its effective
correction $\xi(P_1)$ has to be $1$. So we require
\begin{equation}\label{bm:eq:reqP}
  \xi(P_1)=1\quad\text{in }\bmB .
\end{equation}

\subhd{Case (ii)} Let $J$ be the label following $V_k$ in $\bmA$. It exists,
since $(W_0,V_1)$ is the last pair and $k\ge2$, and it is the first member of
a pair. It is different from $U_a$, the first label of the list. So it is
ordinary, and we require
\[
  \xi(J)=1\quad\text{in }\bmA .
\]

\subhd{Case (i)} In $\bmB$ the label $T$ is the second member of the last
right pair $(V_N,T)$. The label $E$ following it exists, since $(U_0,P_1)$ is
the last pair, and $E=U_j$ for some $j\le a-1$. Its effective correction is
$-\xi(E)$ and has to be $1$. So we require
\[
  \xi(E)=-1\quad\text{in }\bmB .
\]
In $\bmA$ the label $T$ is the first one. If $U_a$ follows immediately, both
effective corrections are $1$ and nothing more is required. Otherwise let $J$
be the label following $T$ and let $K$ be the label preceding $U_a$. Then $J$
is the first member of the first right pair between $T$ and $U_a$, and $K$
is the second member of the last such pair, since $(U_a,P_a)$ is the
first left pair. None of these right pairs is $(W_0,V_1)$, so $K\ne V_1$, and $J$ and $K$ are ordinary. The effective
corrections $\xi(J)$ and $-\xi(K)$ have to be $1$. We require
\[
  \xi(J)=1,\qquad \xi(K)=-1\quad\text{in }\bmA .
\]

\subhd{The trimmed case} All labels of $\bmA$ belong to pairs, and no label
of $\bmA$ except the first and the last is prescribed. So $\bmA$ gives no
requirement. In $\bmB$ let $Q$ be the label preceding $V_N$ and let $E$ be
the label following it. Since $N=k\ge2$, the pair $(V_1,W_1)$ precedes $V_N$,
and $Q$ is the second member of a pair. Before $T$ was omitted, $E$ followed
the last right pair $(V_N,T)$, so $E=U_j$ for some $j\le a-1$. The labels
$Q$, $V_N$ and $E$ are ordinary, and $Q\ne P_1$ since $P_1$ is the last label.
We ask that all three have effective correction $1$, that is,
\[
  \xi(Q)=1,\qquad \xi(V_N)=-1,\qquad \xi(E)=-1\quad\text{in }\bmB .
\]

If the signs $\xi$ satisfy \eqref{bm:eq:link} for all links and all
requirements, the conditions of \Cref{bm:lem:lists} hold. In each list a
member of a pair has one neighbour outside the pair, where the last and the
first label of the list are regarded as neighbours. So in each of the two
lists every ordinary label has either exactly one link or exactly one
requirement. For $V_N$ in the trimmed case, which has two neighbours outside
a pair in $\bmB$, both conditions are covered by its one requirement.

\subsection{Charges}

Form an auxiliary multigraph on the ordinary labels whose edges are the links of both lists.
Two labels linked in both lists are joined by two edges. The links of each
list form a matching, so the components are paths, possibly with a single
vertex, and circuits of even length. On a circuit the links can be satisfied.
A label lying on a path has two of the following four items in total: a link
or a requirement in $\bmA$, and a link or a requirement in $\bmB$. Hence each
path has exactly two requirements, one at each end, and both at the same
label if the path is a single vertex.

The \emph{charge} of a requirement $\xi(x)=\zeta$ is $\zeta$ if the
requirement is in $\bmA$, and $-\zeta$ if it is in $\bmB$.
Charges decide whether the requirements on a path are compatible.

\begin{lemma}\label{bm:lem:charge}
The links and the requirements on a path can be satisfied if and only if the
sum of its two charges is $0$.
\end{lemma}

\begin{proof}
By \eqref{bm:eq:link} the signs $\xi$ alternate along the path. The links
along the path belong alternately to $\bmA$ and $\bmB$. If both requirements
are in the same list, the first and the last link of the path are both in the
other list. The number of links is then odd, the two required signs have to be
opposite, and the charges are opposite exactly in this case. If the
requirements are in different lists, the number of links is even, possibly
$0$. The two required signs have to be equal, and this again means that the
charges are opposite.
\end{proof}

In case (ii) there are only two requirements, $\xi(J)=1$ in $\bmA$ and
$\xi(P_1)=1$ in $\bmB$. Their charges are $1$ and $-1$. They belong to the
only path of the graph, and \Cref{bm:lem:charge} proves
\Cref{bm:prop:local} in this case.

\subsection{Signed prefix sums}

It remains to show that in case (i) and in the trimmed case the charges on
every component have sum $0$. Fix a component, and for an ordinary label $x$
let $z(x)=1$ if $x$ belongs to it and $z(x)=0$ otherwise. Put
\[
  \mu=z(J)-z(K),\qquad \nu=z(V_N)-z(Q).
\]
Here $\mu=0$ if $J$ and $K$ are not defined, in particular in the trimmed
case, and $\nu=0$ in case (i). For $1\le i\le N$ and $1\le j\le a$ let
\[
  \Gamma_i=\sum_{i'=i}^{N-1}\bigl(z(V_{i'+1})-z(W_{i'})\bigr),\qquad
  \Lambda_j=\sum_{j'=j}^{a-1}\bigl(z(U_{j'})-z(P_{j'+1})\bigr).
\]
All labels in these sums are ordinary, and $\Gamma_N=\Lambda_a=0$.

\subhd{The total charge} Sum $hz$ over all ordinary labels. The labels
linked in $\bmA$ have opposite values of $h$ and equal values of $z$, so their
contributions cancel. The remaining ordinary labels are those with a
requirement in $\bmA$, and $h(J)=1$, $h(K)=-1$. In the same way sum $tz$ and
use the links of $\bmB$. The labels with a requirement in $\bmB$ are $E$ and
$P_1$, and in the trimmed case also $V_N$ and $Q$. Hence, by \eqref{bm:eq:ht},
\begin{equation}\label{bm:eq:sums}
  \sum hz=\mu,\qquad \sum tz=z(E)-z(P_1)+\nu .
\end{equation}
The difference $t-h$ is $0$ on left labels, $2$ on $V_i$ and $-2$ on $W_i$
for $i\ge1$. The ordinary right labels are $V_2,\dots,V_N$ and
$W_1,\dots,W_{N-1}$. So $\sum(t-h)z=2\Gamma_1$, and
\begin{equation}\label{bm:eq:EP}
  z(E)-z(P_1)+\nu=\mu+2\Gamma_1 .
\end{equation}
The charges of the requirements at $J,K,E,P_1,V_N,Q$ are
$1,-1,1,-1,1,-1$ in this order. By \eqref{bm:eq:EP} the total charge of the
component is
\begin{equation}\label{bm:eq:total}
  \mu+z(E)-z(P_1)+\nu=2(\Gamma_1+\mu).
\end{equation}

\subhd{Prefixes of the first list} Let $1\le j\le a$ and sum $hz$ over the
ordinary labels of $\bmA$ up to and including $U_j$. The next label is $P_j$,
the other member of the pair, so no link of $\bmA$ joins a label of this
prefix to a label outside it. If $J$ and $K$ are defined, both belong to the
prefix, because $J$ precedes $K$ and $K$ immediately precedes $U_a$. So the
sum is $\mu$. The left labels in the prefix are $U_a,P_a,\dots,P_{j+1},U_j$,
where $U_a$ is prescribed. They contribute $\Lambda_j$. The right pairs in
the prefix are $(W_{i'},V_{i'+1})$ with $\pi(j)\le i'\le N-1$. They contribute
$-\Gamma_{\pi(j)}$. In case (i) the prescribed label $T$ does not contribute.
Hence
\begin{equation}\label{bm:eq:prefix1}
  \Lambda_j-\Gamma_{\pi(j)}=\mu\qquad(1\le j\le a).
\end{equation}

\subhd{Prefixes of the second list} Let $1\le i\le N$ and sum $tz$ over the
ordinary labels of $\bmB$ up to and including $V_i$. No link of $\bmB$ leaves
this prefix, because the next label is $W_i$ or, in the trimmed case with
$i=N$, the label $E$, and $V_N$ has no link in $\bmB$. The labels $E$ and
$P_1$ come after $V_N$ and are outside the prefix. In the trimmed case $V_N$
and $Q$ belong to the prefix if and only if $i=N$, since for $i<N$ the label
$W_i$ is outside the prefix and $Q$ is equal to $W_{N-1}$ or comes after it.
So the sum is $\nu\bmone{i=N}$, where $\bmone{i=N}$ is $1$ if $i=N$ and $0$
otherwise. The left pairs in the prefix are $(U_{j'},P_{j'+1})$ with
$\tau(i)\le j'\le a-1$, and they contribute $\Lambda_{\tau(i)}$. The ordinary
right labels in the prefix are $W_1,V_2,\dots,W_{i-1},V_i$, and they contribute
$\Gamma_1-\Gamma_i$. Hence
\begin{equation}\label{bm:eq:prefix2}
  \Lambda_{\tau(i)}+\Gamma_1-\Gamma_i=\nu\bmone{i=N}\qquad(1\le i\le N).
\end{equation}

\subhd{Conclusion} Insert \eqref{bm:eq:prefix1} with $j=\tau(i)$ into
\eqref{bm:eq:prefix2}. This gives
\begin{equation}\label{bm:eq:cycle}
  \Gamma_i-\Gamma_{\Phi(i)}=\Gamma_1+\mu-\nu\bmone{i=N}
  \qquad(1\le i\le N).
\end{equation}
The map $\Phi$ of the finite set $\set{1,\dots,N}$ to itself has a periodic
orbit. Let $c$ be its length and add \eqref{bm:eq:cycle} over its elements.
The left side becomes $0$. If $\nu=0$ or if $N$ is not in the orbit, then
$c(\Gamma_1+\mu)=0$ and $\Gamma_1+\mu=0$. Otherwise we are in the trimmed
case, where $\Phi(N)\ne N$, so $c\ge2$ and
\[
  c(\Gamma_1+\mu)=\nu,\qquad \abs\nu\le1 .
\]
As $\Gamma_1+\mu$ is an integer, it is $0$ again. By \eqref{bm:eq:total} the
total charge of every component is $0$. By \Cref{bm:lem:charge} the signs
$\xi$ exist, and by \Cref{bm:lem:lists} the graph $G-M$ is bipartite. This
completes the proof of \Cref{bm:prop:local}.\qed

\section{The uniform grids and the algorithm}\label{bm:sec:end}

\subsection{Uniform grids}

Let $G$ have a uniform grid for $(\alpha,\beta)$. Then $p=q$, $D=H=2q+1$ and
$n=m=2q^2+2q+1$, and every point of $\mathbb Z^2$ is a mark. We may name the
labels by residues modulo $n$ so that a mark with first projection $u$ has
the label $u$ modulo $n$. A step east adds $1$ and a step north subtracts
$H$, so
\[
  \alpha x=x+1,\qquad \beta x=x-H .
\]
As $H^2+1=2n$, we have $-H\cdot H\equiv1$. So the position of $x$ on the
second rim, counted from the label $0$ in the direction of $\beta$, is $Hx$
modulo $n$.
We can now treat the uniform grids.

\begin{lemma}\label{bm:lem:uniform}
Let $G$ have a uniform grid with parameter $q$. If $q=1$, then $G$ is the
Petersen graph. If $q\ge2$, then $G$ has a matching $M$ of size $n-1$ such
that $G-M$ is bipartite.
\end{lemma}

\begin{proof}
If $q=1$, then $n=5$ and $H=3$, so labels are adjacent on the first rim if
they differ by $\pm1$ and on the second rim if they differ by $\pm2$ modulo
$5$. This is the Petersen graph.

Let $q\ge3$. Then $n-3H=2(q^2-2q-1)>0$. Take the labels
\[
  \begin{array}{c|ccccccccc}
   i & 0&1&2&3&4&5&6&7&8\\ \hline
   x_i & 0&1&1-H&-H&-2H&1-2H&1-3H&2-3H&2-2H\\
   \text{sign} & +&+&+&-&-&-&+&+&+
  \end{array}
\]
modulo $n$. As integers they are distinct and lie in $[1-3H,1]$, an interval
of length $3H<n$, so the labels are distinct. Consecutive differences are
\[
  1,\,-H,\,-1,\,-H,\,1,\,-H,\,1,\,H ,
\]
so the sequence is alternating. The table gives the signs of the vertices on
the first rim. The vertices on the second rim get the opposite signs.

For $q=2$ we have $n=13$ and $H=5$, and we take
\[
  \begin{array}{c|ccccccc}
   i & 0&1&2&3&4&5&6\\ \hline
   x_i & 0&1&6&7&2&3&11\\
   \text{sign} & +&+&-&+&-&+&+
  \end{array}
\]
with the consecutive differences $1,5,1,-5,1,-5$ modulo $13$.

It remains to check the condition of \Cref{bm:lem:rule}. On the first rim the
labels are ordered by their residues, and on the second rim by the residues
of $Hx_i$. For $q\ge3$ the residues of $x_0,\dots,x_8$ are
\[
  0,\;1,\;n+1-H,\;n-H,\;n-2H,\;n+1-2H,\;n+1-3H,\;n+2-3H,\;n+2-2H,
\]
and, since $H^2\equiv-1$, those of $Hx_0,\dots,Hx_8$ are
\[
  0,\;H,\;H+1,\;1,\;2,\;H+2,\;H+3,\;2H+3,\;2H+2 .
\]
For $q=2$ the residues of $5x_0,\dots,5x_6$ modulo $13$ are
$0,5,4,9,10,2,3$. The table lists the indices $i$ in the order of the labels
on each rim, starting with $i=0$, and the lengths of the retained arcs in
this order. The last length belongs to the arc that returns to $i=0$.
\begin{center}
\begin{tabular}{llll}
\toprule
 & rim & order of the indices & lengths of the retained arcs\\
\midrule
$q\ge3$ & first & $0,1,6,7,4,5,8,3,2$ & $n-3H,\ H-2,\ 1,\ H-2,\ H-1$\\
 & second & $0,3,4,1,2,5,6,8,7$ & $1,\ H-2,\ 1,\ H-1,\ n-2H-3$\\
$q=2$ & first & $0,1,4,5,2,3,6$ & $1,\ 3,\ 4,\ 2$\\
 & second & $0,5,6,2,1,3,4$ & $2,\ 1,\ 4,\ 3$\\
\bottomrule
\end{tabular}
\end{center}
The retained arcs join the following pairs of indices, in the same order:
\[
\begin{array}{lll}
  q\ge3, & \text{first rim:} & 1\,6,\ \ 7\,4,\ \ 5\,8,\ \ 8\,3,\ \ 2\,0,\\
         & \text{second rim:} & 0\,3,\ \ 4\,1,\ \ 2\,5,\ \ 6\,8,\ \ 7\,0,\\
  q=2,   & \text{first rim:} & 1\,4,\ \ 5\,2,\ \ 3\,6,\ \ 6\,0,\\
         & \text{second rim:} & 0\,5,\ \ 6\,2,\ \ 1\,3,\ \ 4\,0 .
\end{array}
\]
Since $n$ and $H$ are odd, $n-3H$, $H-1$ and $n-2H-3$ are even and $H-2$ is
odd. For $q\ge3$ the signs differ on the arcs $7\,4$, $5\,8$, $8\,3$, $0\,3$,
$4\,1$, $2\,5$, which are the arcs of odd length, and agree on $1\,6$,
$2\,0$, $6\,8$, $7\,0$, which are the arcs of even length. For $q=2$ they
differ on $1\,4$, $5\,2$, $6\,2$, $4\,0$, of lengths $1,3,1,3$, and agree on
$3\,6$, $6\,0$, $0\,5$, $1\,3$, of lengths $4,2,2,4$. By
\Cref{bm:lem:rule} the graph $G-M$ is bipartite.
\end{proof}

\subsection{Proof of \texorpdfstring{\Cref{thm:matching}}{the theorem}}

\begin{proof}[Proof of \Cref{thm:matching}: existence]
Let $G$ be a cycle permutation graph on $2n$ vertices other than the Petersen
graph. By \Cref{bm:lem:second} it suffices to find a matching $M$ of size
$n-1$ with $G-M$ bipartite. If $n$ is even or two labels are adjacent on both
rims, use \Cref{bm:lem:elementary}. Otherwise, if \eqref{bm:eq:test} holds
for some $x$, $\kappa$ and $\lambda$, use \Cref{bm:lem:three}. If it always
fails, \Cref{bm:lem:normal,bm:lem:grid} give a grid. If the grid is uniform,
then $q\ge2$, since $G$ is not the Petersen graph, and
\Cref{bm:lem:uniform} applies. If the grid is not uniform, it has a usable
step in one of its frames by \Cref{bm:prop:global}, and
\Cref{bm:prop:local} gives $M$. By \Cref{bm:lem:petersen} the Petersen graph
is an exception.
\end{proof}

\subsection{Linear time}

We use the word RAM with words of $O(\log n)$ bits. The labels are the
numbers $0,\dots,n-1$, and each rim is given as a cyclic list of labels.

\begin{proof}[Proof of \Cref{thm:matching}: running time]
Compute the inverse of each list. The cases of \Cref{bm:lem:elementary} are
recognised in linear time. For even $n$ take all spokes except one. For odd
$n$ with a common adjacency, $2$-colour the Hamilton circuit of
\Cref{bm:lem:elementary} and scan the complementary matching for an edge
joining different colours. Delete this edge from that matching to obtain $M$. The equations \eqref{bm:eq:test} are tested in constant
time for each of the $4n$ triples $(x,\kappa,\lambda)$. If one of the triples
satisfies them, \Cref{bm:lem:three} gives $M$. Otherwise choose the
directions as in \Cref{bm:lem:normal}.

\subhd{The lengths of the edges} Compute $n$ consecutive increments of the
functions $\varphi$ and $\psi$ from the proof of \Cref{bm:lem:grid} and their
partial sums. This gives $D$, $H$, $p$, $q$ and $m$. The lengths of the edges
of the two rims are
\begin{align*}
  R_{i+1}-R_i&=\frac{1+\psi(\varphi(i))-\psi(\varphi(i+1))}{2n},\\
  S_{j+1}-S_j&=\frac{1+\varphi(\psi(j))-\varphi(\psi(j+1))}{2n}.
\end{align*}
Each difference on the right is a sum of fewer than $n$ consecutive
increments, and by periodicity it is obtained from the partial sums in
constant time. All integers are $O(n^2)$. If the grid is uniform, use
\Cref{bm:lem:uniform}, which also recognises the Petersen graph by $q=1$.

\subhd{The staircases} In each of the four frames we compute the data of the
left and of the right staircase for all $n$ horizontal steps. Left staircases
follow the cycles of $\beta\alpha^{-1}$, and right staircases follow the
cycles of $\beta\alpha$, where $\alpha,\beta$ are the permutations of the
frame. Store each cycle as a cyclic sequence of pairs, each pair consisting of
the length of a horizontal step and the length of the vertical step after it.
For every starting pair we need the first step at which the width becomes
greater than $q$ or the rise greater than $p$. This is the end of the right
staircase. For the left staircase it is the end if the width is exceeded
first. If the rise is exceeded first, then the left staircase has rise
greater than $p$ and is not short.

The first excess occurs within one traversal of the cycle. Suppose that a
whole cycle has width $w\le q$ and rise $z\le p$. The walk returns to the same
label, so the change of the first projection is a multiple of $m$. This change
is $-w-Hz$ or $w-Hz$. It is at least $-q-Hp=1-m$ and at most $q-H<0$, a
contradiction.

Traverse the doubled sequence of a cycle with two pointers that bound the
longest block of complete pairs of width at most $q$ and rise at most $p$
from the current start. A single pair always satisfies the two bounds. When
the start advances, the end of the block never moves back. The width and the
rise of the block, together with the next pair, determine the step at which
the first excess occurs, the width there, and the rise before that pair,
which is $\ell$ or $Y$. The total time is linear.

\subhd{The matching} For each horizontal step compare the data of its left
staircase, which starts at the east end, with those of its right staircase,
which starts at the west end. By \Cref{bm:prop:global} a usable step is found
in one of the frames. Only for the first usable step construct the path of
\Cref{bm:prop:local}. It has at most $n$ labels. In case (iii) test both
possible paths. For each path form $M$ and test whether $G-M$ is bipartite by
a traversal of its components. By \Cref{bm:prop:local} one of the tests
succeeds. The perfect matching $L$ is found by one further traversal, as in
the proof of \Cref{bm:lem:second}. All of this takes linear time.
\end{proof}

\subsection{Oddness}

\begin{proof}[Proof of \Cref{cor:oddness}]
Let $G$ be a bridgeless cubic graph with a matching $M'$ such that $G-M'$ has
a perfect matching $L'$. Then $G-L'$ is a $2$-factor containing $M'$. The
edges of $M'$ in a circuit of $G-L'$ form a matching of that circuit, so every
odd circuit contains a vertex missed by $M'$. Hence $M'$ misses at least as
many vertices as the oddness of $G$.

Now let $G$ be a permutation snark on $2n$ vertices other than the Petersen
graph. A $2$-factor without odd circuits would give a $3$-edge-colouring: use
two colours alternately on its circuits and the third colour on the other
edges. So every $2$-factor of $G$ has an odd circuit. The number of odd
circuits is even, because $G$ has an even number of vertices, and the two
rims form a $2$-factor with two circuits. Hence $\omega(G)=2$. A matching
$M$ as in \Cref{thm:matching} misses $2n-2(n-1)=2$ vertices. Let $L$ be a
perfect matching of $G-M$. The $2$-factor $G-L$ has at least two odd
circuits, and by the first paragraph each of them contains a vertex missed by
$M$. So $G-L$ has exactly two odd circuits, and each contains one of the two
vertices missed by $M$.
\end{proof}

\section{A signed pair for permutation snarks}\label{sec:joint}

A bipartizing matching as in \Cref{thm:matching} determines two signed edge
assignments, and these give two orientations. We first show that the two
orientations form a Frank pair as soon as a cut condition holds, and that the
condition can fail only on cyclic $4$-edge cuts. The rest of the section
proves \Cref{thm:joint} by induction over such cuts.

\subsection{From a matching to two orientations}

Let $G$ be a cubic graph and let $M$ be a matching of $G$ missing exactly two
vertices, the \emph{holes}. Suppose that $G-M$ is bipartite and has a perfect
matching $L$. Fix a bipartition of $G-M$ into black and white vertices, and
put
\[
  R=E(G)\setminus(M\cup L).
\]
The graph $G-L$ is $2$-regular with edge set $M\cup R$. Direct each of its
circuits cyclically, in either of the two directions, and let $F$ be the
resulting signed edge assignment with support $M\cup R$. Let $U$ be the signed
edge assignment with support $L\cup R$ in which every edge of $L$ is directed
from its black end to its white end and every edge of $R$ from its white end
to its black end. We call $(F,U)$ a \emph{signed pair} of $G$ and put
\[
  f=F+2U,\qquad g=2F-U .
\]
An edge of $R$ is \emph{agreeing} if $F$ and $U$ direct it the same way, and
\emph{opposing} otherwise. By \Cref{pre:weights} the weights are as follows.
\begin{center}
\begin{tabular}{lcccc}
\toprule
 & $L$ & $M$ & $R$, agreeing & $R$, opposing\\
\midrule
$\abs{f}$ & $2$ & $1$ & $3$ & $1$\\
$\abs{g}$ & $1$ & $2$ & $1$ & $3$\\
\bottomrule
\end{tabular}
\end{center}
On $L$ the orientation of $f$ agrees with $U$ and that of $g$ is opposite to $U$. On
$R$ the orientation of $f$ agrees with $U$ and that of $g$ agrees with $F$. On
$M$ both agree with $F$.

We say that the signed pair $(F,U)$ is \emph{admissible} if each of $f$ and
$g$ has weight at least two in each direction across every cut.
The next lemma collects the local properties of a signed pair.

\begin{lemma}\label{jt:lem:local}
Let $(F,U)$ be a signed pair of a cubic graph $G$.
\begin{enumerate}
\item At every vertex, each of $f$ and $g$ has total incoming weight at least
  two and total outgoing weight at least two.
\item One hole is black and the other is white. The divergences of $f$ and
  $g$ vanish at every vertex that is not a hole. They are $-2$ and $1$ at the
  black hole, and $2$ and $-1$ at the white hole.
\item In the orientation of $g$ every black vertex has outdegree one and every
  white vertex has outdegree two. The two colour classes have equal size, and
  every edge joining two vertices of the same colour lies in $M$.
\item If $(F,U)$ is admissible, then the orientations of $f$ and $g$ form a
  Frank pair.
\end{enumerate}
\end{lemma}

\begin{proof}
Reversing all directions in both $F$ and $U$ and exchanging the two colours
gives a signed pair again, so it suffices to treat black vertices in (i) and
(iii) and in the computation of the divergences in (ii).

Let $v$ be a black vertex that is not a hole. It is incident with one edge
from each of $M$, $L$ and $R$. In $U$ the edge of $L$ leaves $v$ and the edge
of $R$ enters $v$. In $F$ one of the edges in $M$ and $R$ enters $v$ and the
other leaves. Hence $F$ and $U$ have divergence zero at $v$, and so do $f$ and
$g$. All three edges have non-zero weight, so two of them are directed the
same way at $v$ and have total weight at least two. The total weight in the
other direction is the same. This proves (i) at $v$. In the orientation of
$g$ the edge of $L$ enters $v$, and the edges of $M$ and $R$ follow $F$, so
exactly one of them leaves $v$. The outdegree is one.

Let $v$ be a black hole. It is incident with one edge of $L$ and two edges of
$R$, one of which enters $v$ in $F$ while the other leaves. The first is
agreeing and the second is opposing, since in $U$ both enter $v$. In $f$ the
edge of $L$ leaves $v$ with weight two, and the two edges of $R$ enter $v$
with weights three and one. In $g$ the edge of $L$ and the agreeing edge
enter $v$ with weight one each, and the opposing edge leaves $v$ with weight
three. This gives (i), the divergences $2-4=-2$ and $3-2=1$, and outdegree
one in the orientation of $g$.

The edges of $L$ join black vertices to white vertices and cover all
vertices, so the colour classes have equal size. In $G-M$ the holes have
degree three and all other vertices have degree two. The degree sums over the
two classes are equal because $G-M$ is bipartite. Therefore the two classes
contain equally many holes, which is one each. An edge joining two vertices
of the same colour is no edge of $G-M$, so it lies in $M$.

For (iv), assume that $(F,U)$ is admissible. Both orientations are strong,
because some arc crosses every cut in each direction. By the table, every edge
has weight one in exactly one of $f$ and $g$. Deleting an edge of weight one
leaves weight at least one in each direction across every cut, hence at least
one arc in each direction. So every edge is deletable in one of the two
orientations.
\end{proof}

By (iii) the two colour classes form a $2$-bisection of $G$, and the
orientation of $g$ shows that it is orientable.
Whether a signed pair is admissible depends only on certain cyclic cuts with
four edges.

\begin{lemma}\label{jt:lem:cuts}
Let $(F,U)$ be a signed pair of a cyclically $4$-edge-connected cubic graph
$G$. If $(F,U)$ is not admissible, then $G$ has a cyclic cut with four edges
that separates the two holes and whose edges all have weight one in $f$.
Each of these four edges is an edge of $M$ or an opposing edge of $R$, and
none of them belongs to $L$.
\end{lemma}

\begin{proof}
Let $h\in\set{f,g}$ and let $X$ be a non-empty proper subset of $V(G)$ for
which $h$ has weight at most one in some direction across $\cut{X}$. Replacing
$X$ by its complement if necessary, assume that the weight leaving $X$ is at
most one. By \Cref{jt:lem:local}(i) the weight of $h$ leaving any vertex of
$X$ is at least two, so in the orientation of $h$ each vertex of $X$ has an
outgoing arc whose head is in $X$. Following such arcs gives a circuit with
all vertices in $X$. Each vertex outside $X$ receives weight at least two, of
which at most one comes from $X$, so it has an incoming arc whose tail is
outside $X$. Following these arcs backwards gives a circuit outside $X$. The
cut is therefore cyclic, and $\abs{\cut{X}}\ge4$.

By \Cref{jt:lem:local}(ii), if both holes or neither lie in $X$, then
$\divg_f(X)=\divg_g(X)=0$. Otherwise $\abs{\divg_f(X)}=2$ and
$\abs{\divg_g(X)}=1$. The sum of the two directional weights of $g$ across the
cut is at least four and their difference is at most one, so each is at least
two. Hence $h=f$. The two directional weights of $f$ also have sum at least
four, and one of them is at most one, so they are different. It follows that
the holes are separated, the difference is two, and the sum is exactly four.
The cut has four edges, all of weight one in $f$. By the table of weights they
are edges of $M$ or opposing edges of $R$.
\end{proof}

\subsection{Common intervals}

Let $G$ be a cycle permutation graph with rims $A$ and $B$ of length $n$. A
set of labels is a \emph{common interval} of $G$ if it is an interval of both
cyclic orders. For a set $I$ of labels let
$V_I=\set{A_u,B_u : u\in I}$. A \emph{common adjacency} is a pair of labels
adjacent on both rims.

By \Cref{pre:snark}, in a permutation snark the number $n$ is odd, there is
no common adjacency, and $n\ge5$ with equality only for the Petersen graph.
The cyclic $4$-edge cuts of a permutation snark are described by common
intervals.

\begin{lemma}\label{jt:lem:intervals}
Let $G$ be a permutation snark on $2n$ vertices.
\begin{enumerate}
\item No common interval has size two or three.
\item $G$ is cyclically $4$-edge-connected. The cyclic $4$-edge cuts of $G$
  are exactly the cuts $\cut{V_I}$ for a common interval $I$ with
  $4\le\abs{I}\le n-4$. Such a cut consists of two edges of each rim.
\end{enumerate}
\end{lemma}

\begin{proof}
The elements of a common interval of size two are a common adjacency. In a
linear order of three elements exactly one of the three pairs is not
adjacent, so two linear orders of the same three elements have an adjacent
pair in common. This proves (i).

By \Cref{pre:cuts}(iii) the graph $G$ is cyclically $4$-edge-connected, and
a cyclic cut with four edges consists of two edges of each rim. By
\Cref{pre:cuts}(iv) its shores are $V_I$ and $V_{I'}$ for a common interval
$I$ and its complement $I'$, which is a common interval as well. If
$\abs{I}=1$, then $V_I$ induces a single edge and contains no circuit. So by
(i) both $I$ and $I'$ have size at least four.

Conversely, let $I$ be a common interval with $4\le\abs{I}\le n-4$. Two edges
of each rim and no spoke lie in $\cut{V_I}$. The subgraph induced by $V_I$
has $2\abs{I}$ vertices and at least $2(\abs{I}-1)+\abs{I}\ge2\abs{I}$ edges,
so it contains a circuit. The same holds for the complement.
\end{proof}

Since $n$ is odd, exactly one of $I$ and its complement has even size, for
each cyclic $4$-edge cut $\cut{V_I}$. Assume now that $G$ has a cyclic
$4$-edge cut. Among all such cuts choose a common interval $D$ of smallest
even size $m$, and let $\overline D$ be its complement, of odd size $k=n-m$. Thus
\begin{equation}\label{jt:eq:min}
\begin{gathered}
  m\ge4,\quad k\ge5,\quad\text{and every common interval $I$ of even size}\\
  \text{with $4\le\abs{I}\le n-4$ satisfies $\abs{I}\ge m$.}
\end{gathered}
\end{equation}
We say that a common interval $I$ \emph{splits} a set $Z$ of labels if $Z$
meets both $I$ and its complement.
The minimality in \eqref{jt:eq:min} has the following consequence.

\begin{lemma}\label{jt:lem:nosplit}
No common interval $I$ with $4\le\abs{I}\le n-4$ splits both $D$ and $\overline D$.
\end{lemma}

\begin{proof}
Suppose that $I$ splits both. On each rim exactly two edges join $I$ to its
complement. The set $D$ is an interval of that rim and is split by $I$, so one
of these edges has both ends in $D$. In the same way one has both ends in $\overline D$.
So on each rim exactly one of the two edges lies inside $D$, and
\[
  D_1=D\cap I,\qquad D_2=D\setminus I
\]
are both common intervals.

Suppose first that $\abs{D_1}$ and $\abs{D_2}$ are even. By
\Cref{jt:lem:intervals}(i) both are at least four. The complement of $D_1$
contains $\overline D$, so its size is at least five. Since $\abs{D_1}<m$, this
contradicts \eqref{jt:eq:min}.

Suppose next that $\abs{D_1}$ and $\abs{D_2}$ are odd. The labels are
partitioned into three common intervals $D_1$, $D_2$, $\overline D$ of odd size. On each
rim there is exactly one edge between any two of them. Assign three different
colours to the three pairs of blocks, and on both rims colour the edge between
two blocks with the colour of the pair. Let $Z$ be a block, let $a$ and $b$ be
the colours of the two pairs containing $Z$, and let $c$ be the third colour.
On each rim, the edges with at least one end in $Z$ form a path with
$\abs{Z}+1$ edges, whose first and last edges are the two edges leaving $Z$.
This number is even, so colouring the path alternately with $a$ and $b$ is
consistent with the colours of its first and last edges. Give colour $c$ to
the spokes with label in $Z$. Doing this for all three blocks gives a
$3$-edge-colouring of $G$, a contradiction.
\end{proof}

\subhd{The reduced graph}
Delete $V_D$ from $G$. On each rim this leaves a path on $k$ vertices. Join
its ends by a new edge, the \emph{cap} $e_A$ on the rim $A$ and the cap $e_B$
on the rim $B$. Let $H$ be the resulting graph. Since $k\ge5$, it is a cycle
permutation graph on $2k$ vertices whose rims are the two closed paths. The
edges of $\cut{V_D}$ are called the \emph{boundary edges}. There are two of
them on each rim, and the ends of the cap $e_A$ are the ends outside $V_D$ of
the two boundary edges on $A$. The same holds for $e_B$.

\subhd{Extension through the even block}
Suppose that every edge of $H$ carries one of three symbols. Let $\sigma_A$
and $\sigma_B$ be the symbols of $e_A$ and $e_B$, which may be equal, and let
$\sigma$ be a symbol different from both. Give each edge of $G-V_D$ its
symbol in $H$. Give $\sigma$ to all spokes with label in $D$. On the rim $A$
the edges with at least one end in $V_D$ form a path with $m+1$ edges whose
first and last edges are the boundary edges. Label this path alternately with
$\sigma_A$ and the symbol different from $\sigma_A$ and $\sigma$, starting
with $\sigma_A$. As $m+1$ is odd, both boundary edges on $A$ receive
$\sigma_A$. Treat the rim $B$ in the same way with $\sigma_B$ in place of
$\sigma_A$. In the
resulting labelling of $E(G)$, every vertex of $V_D$ is incident with all
three symbols, and every other vertex is incident with the same symbols as in
$H$.
A first use of this extension is the following.

\Needspace{4\baselineskip}
\begin{lemma}\label{jt:lem:H}
The graph $H$ is a permutation snark.
\end{lemma}

\begin{proof}
If $H$ had a $3$-edge-colouring, then its extension through the even block
would be a $3$-edge-colouring of $G$.
\end{proof}

\subsection{Reduced graphs other than the Petersen graph}

We first show that an admissible signed pair of $H$ extends through the even
block to one of $G$.

\begin{lemma}\label{jt:lem:extend}
If $H$ has an admissible signed pair, then $G$ has one.
\end{lemma}

\begin{proof}
Let $(F',U')$ be an admissible signed pair of $H$, given by the matchings $M'$
and $L'$, a bipartition of $H-M'$ and directions of the circuits of $H-L'$.
Put $R'=E(H)\setminus(M'\cup L')$, and $f'=F'+2U'$. Label the edges of $H$ by
the symbols $\mathsf M$, $\mathsf L$, $\mathsf R$ according to the set that
contains them, and extend this labelling through the even block. Let $M$, $L$,
$R$ be the sets of edges of $G$ with symbols $\mathsf M$, $\mathsf L$,
$\mathsf R$. Every vertex of $V_D$ is incident with one edge of each set, and
every other vertex is incident with the same symbols as in $H$. So $L$ is a
perfect matching and $M$ is a matching missing exactly the two holes of $H$.

\subhd{Paths through the block}
Let $\pi$ be one of the pairs $\set{\mathsf M,\mathsf R}$ and
$\set{\mathsf L,\mathsf R}$. Consider the edges with symbol in $\pi$ that have
at least one end in $V_D$. Each vertex of $V_D$ is incident with exactly two
of them. They therefore form circuits inside $V_D$ and paths whose internal
vertices are in $V_D$ and whose first and last edges are boundary edges. We
call these paths the \emph{$\pi$-paths}. Consecutive edges on such a circuit
or path have different symbols. The two boundary edges on a rim have the
symbol of the cap of that rim. We claim that
\begin{equation}\label{jt:eq:pairing}
\begin{gathered}
  \text{if the cap of a rim has a symbol in $\pi$, then the two boundary}\\
  \text{edges on that rim are the first and last edge of one $\pi$-path.}
\end{gathered}
\end{equation}
If only one cap has its symbol in $\pi$, then exactly two boundary edges have
a symbol in $\pi$ and there is only one $\pi$-path. So assume that both caps
have their symbols in $\pi$ and that \eqref{jt:eq:pairing} fails. Then there
are two $\pi$-paths, and each joins a boundary edge on $A$ to a boundary edge
on $B$. Interchange the two symbols of $\pi$ along one of them. Each vertex of
$V_D$ is still incident with all three symbols. On each rim exactly one of the
two boundary edges has changed its symbol, so the two boundary edges on each
rim now have the two different symbols of $\pi$. We use this labelling on the
edges with an end in $V_D$ and define a new one on $G-V_D$. On each rim, the
edges with at least one end outside $V_D$ form a path with $k+1$ edges whose
first and last edges are boundary edges. Since $k+1$ is even, the symbols of
the boundary edges extend to an alternating labelling of this path with the
two symbols of $\pi$. Give the third symbol to all spokes with label in $\overline D$.
The result is a $3$-edge-colouring of $G$, a contradiction. This proves
\eqref{jt:eq:pairing}.

By \eqref{jt:eq:pairing}, the first and last edges of a $\pi$-path have the
same symbol. The symbols alternate along the path, so a $\pi$-path has an odd
number of edges. The circuits inside $V_D$ are even.

\subhd{The signed pair of $G$}
Take $\pi=\set{\mathsf M,\mathsf R}$. By \eqref{jt:eq:pairing} the graph $G-L$
arises from $H-L'$ by replacing each cap in $H-L'$ with a path joining the
same two vertices outside $V_D$, and by adding circuits inside $V_D$. Direct
each circuit of $G-L$ that has a vertex outside $V_D$ so that it agrees with
$F'$ on the edges of $G-V_D$ and passes through each $\pi$-path in the
direction in which $F'$ passes through the corresponding cap. Direct the other
circuits arbitrarily. This defines $F$.

Now take $\pi=\set{\mathsf L,\mathsf R}$. The graph $G-M$ arises from $H-M'$
in the same way. The ends of a cap in $H-M'$ have different colours, and the
path replacing it is odd. The circuits inside $V_D$ are even. So the
bipartition of $H-M'$ extends to a bipartition of $G-M$. This defines $U$, and
$(F,U)$ is a signed pair of $G$ with the same holes as $(F',U')$.

Let $e$ be a boundary edge, let $v$ be its end outside $V_D$ and let $e'$ be
the cap on the same rim. The edges $e$ and $e'$ have the same symbol. In $F$
the edge $e$ is directed at $v$ as $e'$ is in $F'$, if the symbol is $\mathsf
M$ or $\mathsf R$. In $U$ the edge $e$ is directed at $v$ as $e'$ is in $U'$,
if the symbol is $\mathsf L$ or $\mathsf R$, because $v$ has the same colour
in both bipartitions. Writing $f=F+2U$, we obtain
\begin{equation}\label{jt:eq:capweight}
  \abs{f(e)}=\abs{f'(e')} .
\end{equation}
Every edge of $G-V_D$ has the same value in $f$ and in $f'$.

\subhd{Cuts}
Suppose that $(F,U)$ is not admissible. The graph $G$ is cyclically
$4$-edge-connected by \Cref{jt:lem:intervals}, so \Cref{jt:lem:cuts} gives a
cyclic $4$-edge cut of $G$ separating the holes on which $f$ has all weights
one. By \Cref{jt:lem:intervals} it is $\cut{V_I}$ for a common interval $I$
with $4\le\abs{I}\le n-4$. The labels of the two holes are in $\overline D$, and exactly
one of them is in $I$. So $I$ splits $\overline D$, and by \Cref{jt:lem:nosplit} it does
not split $D$. Replacing $I$ by its complement if necessary, assume that
$I\cap D=\varnothing$. Then $I$ is a non-empty proper subset of $\overline D$.

Consider the cut $C$ of $H$ with shore $V_I$. Both rims of $H$ meet both
shores, so $C$ contains at least two edges of each rim and
$\abs{C}\ge4$. An edge of $H$ other than a cap lies in $C$ if and only if it
lies in $\cut{V_I}$. A boundary edge lies in $\cut{V_I}$ if and only if its
end outside $V_D$ is in $V_I$. A cap lies in $C$ if and only if exactly one of
its ends is in $V_I$, that is, if exactly one of the two boundary edges on its
rim lies in $\cut{V_I}$. Hence $\abs{C}\le\abs{\cut{V_I}}=4$. Equality holds,
so on no rim do both boundary edges lie in $\cut{V_I}$. By
\eqref{jt:eq:capweight} all four edges of $C$ have weight one in $f'$. The cut
$C$ separates the holes of $(F',U')$, so $\abs{\divg_{f'}(V_I)}=2$ by
\Cref{jt:lem:local}(ii). The directional weights of $f'$ across $C$ are
therefore three and one, which contradicts the admissibility of $(F',U')$.
\end{proof}

\subsection{The Petersen graph as reduced graph}

In this subsection $H$ is the Petersen graph, so that $k=5$ and $n=m+5\ge9$.
We first bound the number of cyclic $4$-edge cuts that separate two given
vertices.

\begin{lemma}\label{jt:lem:twocuts}
If $H$ is the Petersen graph, then any two vertices of $G$ are separated by at
most two cyclic $4$-edge cuts.
\end{lemma}

\begin{proof}
For each cyclic $4$-edge cut $\cut{V_I}$ we choose one of the two common
intervals $I$ and its complement, the \emph{designated} one. If $n=9$, the two
sizes are four and five, and we designate the one of size four. If $n\ge11$,
the even one has size at least $m=n-5$ by \eqref{jt:eq:min}, so the odd one
has size five. We designate the odd one.

We claim that designated intervals of different cuts are disjoint. Let $I$
and $I'$ be different designated intervals with $I\cap I'\ne\varnothing$, and
let $s\in\set{4,5}$ be their common size. Then $\abs{I\cup I'}\le2s-1<n$. Some
label is outside $I\cup I'$, and cutting each cyclic order at such a label
shows that $I\cap I'$ and $I\setminus I'$ are common intervals. They are
non-empty and their sizes have sum $s$. By \Cref{jt:lem:intervals}(i) neither
size is two or three. This is impossible for $s=4$. For $s=5$ the sizes are
one and four. Then $n\ge11$, and the common interval of size four has a
complement of size $n-4\ge7$. By \eqref{jt:eq:min} this gives $4\ge
m=n-5\ge6$, a contradiction.

If $\cut{V_I}$ with $I$ designated separates vertices $v$ and $w$, then
exactly one of their labels is in $I$. By disjointness each of the two labels
is in at most one designated interval, so at most two cuts separate $v$ and
$w$.
\end{proof}

When the reduced graph is the Petersen graph, an admissible signed pair is
obtained from a matching of the following form.

\begin{lemma}\label{jt:lem:threepaths}
Let $H$ be the Petersen graph. If $G$ has a matching $M$ of size $n-1$ such
that $G-M$ is the union of three internally disjoint paths of odd length with
the same two ends, then $G$ has an admissible signed pair.
\end{lemma}

\begin{proof}
All vertices of $G$ have degree at least two in $G-M$, so the two common ends
$p$ and $q$ are the holes and the paths $P_1,P_2,P_3$ contain all vertices of
$G$. Every circuit of $G-M$ is the union of two of the paths, so $G-M$ is
bipartite. Number the edges of each path from $p$, starting with $1$. For
$i\in\set{1,2,3}$ let $L_i$ consist of the odd-numbered edges of $P_i$ and the
even-numbered edges of the other two paths. Each internal vertex of a path is
incident with one odd-numbered and one even-numbered edge. The first and the
last edge of each path are odd-numbered, so $p$ and $q$ are each incident with
exactly one edge of $L_i$, which belongs to $P_i$. So $L_i$ is a perfect
matching of $G-M$.

Let $C$ be an edge cut separating $p$ and $q$, and let $i\ne j$. The cut $C$
contains an edge $e$ of $P_i$. If $e$ is odd-numbered it is in $L_i$, and if
it is even-numbered it is in $L_j$. So $C$ meets $L_i$ or $L_j$. Thus at most
one of $L_1,L_2,L_3$ is disjoint from $C$. By \Cref{jt:lem:twocuts} at most
two cyclic $4$-edge cuts separate $p$ and $q$. Hence there is an index $i$ for
which $L_i$ meets all of them. Take the signed pair given by $M$, $L_i$, a
bipartition of $G-M$ and any directions of the circuits of $G-L_i$. It is
admissible by \Cref{jt:lem:cuts}.
\end{proof}

\subhd{Matchings from lists}
Let $(l_0,l_1,\dots,l_r)$ with $r\ge1$ be a list of distinct labels such that
$l_{i-1}$ and $l_i$ are adjacent on $A$ for odd $i$ and adjacent on $B$ for
even $i$. The \emph{matching of the list} consists of the edges
$A_{l_{i-1}}A_{l_i}$ for odd $i$, the edges $B_{l_{i-1}}B_{l_i}$ for even $i$,
and all spokes whose labels are not in the list. For $0<i<r$ the two edges
given by the pairs containing $l_i$ lie on different rims, so this is a
matching. It has $r+(n-r-1)=n-1$ edges. The vertices it misses are $B_{l_0}$
and the copy of $l_r$ on the rim that does not contain the last of the $r$ rim
edges. This is $B_{l_r}$ if $r$ is odd and $A_{l_r}$ if $r$ is even.
We show that a suitable list gives a matching as in \Cref{jt:lem:threepaths}.

\begin{lemma}\label{jt:lem:petersen}
If $H$ is the Petersen graph, then $G$ has a matching as in
\Cref{jt:lem:threepaths}.
\end{lemma}

\begin{proof}
On each rim, the labels in $\overline D$ form an interval with two end labels. These are
the labels of the ends of the cap on that rim. The Petersen graph has no
common adjacency, so the two pairs of end labels are different. They have at
most one label in common.

\subhd{Four distinct end labels}
Name the labels in $\overline D$ so that they are $0,1,2,3,4$ in this order on $A$. The
rim of $H$ on the side $A$ has the adjacencies $01,12,23,34,40$, and the last
one is the cap. By the absence of common adjacencies, the adjacencies of the
other rim of $H$ are the remaining five pairs $02,24,41,13,30$. The cap $e_B$
is given by one of these pairs and has no label in $\set{0,4}$, so it is $13$.
Hence $B$ can be oriented so that the labels in $\overline D$ occur in the order
$3,0,2,4,1$. Orient $A$ so that they occur in the order $0,1,2,3,4$. Let
$x\in D$ be the label following $4$ on $A$, and let $d$ be the length of the
arc of $B$ from $1$ forward to $x$. Then $1\le d\le m$. The arc of $A$ from
$x$ forward to $0$ has length $m$, and the arc of $B$ from $x$ forward to $3$
has length $m+1-d$.

If $d$ is odd, take the matching $M$ of the list $(x,4,2)$. It is a list as
required, since $x4$ is an adjacency of $A$ and $42$ one of $B$. The vertices
missed are $B_x$ and $A_2$. The graph $G-M$ consists of the spokes with labels
$x,4,2$, the path $A-A_xA_4$ and the path $B-B_4B_2$. Along these two paths
the labels in $\overline D\cup\set{x}$ occur in the orders
\[
  x,0,1,2,3,4\qquad\text{and}\qquad 4,1,x,3,0,2 .
\]
So $G-M$ is the union of the following three paths from $A_2$ to $B_x$. The
first goes along $A$ to $A_4$, through the spoke to $B_4$ and along $B$
through $B_1$ to $B_x$. The second goes along $A$ through $A_0$ to $A_x$ and
through the spoke to $B_x$. The third goes through the spoke to $B_2$ and
along $B$ through $B_0$ and $B_3$ to $B_x$. Their lengths are
\[
  2+1+(1+d)=d+4,\quad (2+m)+1=m+3,\quad 1+2+(m+1-d)=m+4-d .
\]
As $d$ is odd and $m$ is even, all three are odd. The three paths use disjoint
parts of the two rims and different spokes, so they are internally disjoint.

If $d$ is even, take the matching $M$ of the list $(x,4,1,0,2,3)$. The pairs
$x4$, $10$, $23$ are adjacencies of $A$, and $41$, $02$ are adjacencies of
$B$. The vertices missed are $B_x$ and $B_3$. The edges of $A$ in $G-M$ form
the arc from $A_x$ to $A_0$ outside $\overline D$, of length $m$, and the single edges
$A_1A_2$ and $A_3A_4$. The edges of $B$ in $G-M$ form the arc from $B_1$
through $B_x$ and $B_3$ to $B_0$ and the single edge $B_2B_4$. The spokes in
$G-M$ have the labels $x,0,1,2,3,4$. So $G-M$ is the union of the following
three paths from $B_x$ to $B_3$. The first is the arc of $B$ from $B_x$ to
$B_3$. The second goes along $B$ to $B_1$ and then through
\[
  A_1,\ A_2,\ B_2,\ B_4,\ A_4,\ A_3,\ B_3 .
\]
The third goes through the spoke to $A_x$, along $A$ to $A_0$, and through
$B_0$ to $B_3$. Their lengths are
\[
  m+1-d,\qquad d+7,\qquad 1+m+1+1=m+3 .
\]
As $d$ and $m$ are even, all three are odd. The three paths have only their
ends in common.

\subhd{A common end label}
Let $s$ be the common end label. Then $\overline D\setminus\set{s}$ is a common interval
of size four, and its complement has size $n-4\ge5$. By \eqref{jt:eq:min} we
have $m=4$ and $n=9$. The sets $\set{s}$, $\overline D\setminus\set{s}$ and $D$ are
common intervals that partition the labels. Orient each rim so that $s$ is
followed by $\overline D\setminus\set{s}$ and then by $D$. Name the labels so that $A$
reads $0,1,\dots,8$. Then $s=0$, $\overline D\setminus\set{s}=\set{1,2,3,4}$ and
$D=\set{5,6,7,8}$. On $B$ the four labels $1,2,3,4$ are consecutive, and their
three adjacencies among each other avoid $12,23,34$. So these adjacencies are
$13,14,24$, and the order is $2,4,1,3$ or $3,1,4,2$. In the same way, the
order of $D$ on $B$ is $6,8,5,7$ or $7,5,8,6$. This gives four possibilities
for $B$. For each of them the following table gives a list $(y,x,z)$ in which
$yx$ is an adjacency of $A$ and $xz$ is an adjacency of $B$, together with two
numbers $a$ and $b$ explained below.
\begin{equation}\label{jt:tab:lists}
\begin{array}{cccc}
\toprule
\text{order of }B & (y,x,z) & a & b\\
\midrule
0,2,4,1,3,6,8,5,7 & (4,3,6) & 6 & 2\\
0,2,4,1,3,7,5,8,6 & (8,0,2) & 2 & 2\\
0,3,1,4,2,6,8,5,7 & (1,0,7) & 2 & 2\\
0,3,1,4,2,7,5,8,6 & (5,4,2) & 2 & 6\\
\bottomrule
\end{array}
\end{equation}

Let $M$ be the matching of the list. The vertices missed are $B_y$ and $A_z$.
The graph $G-M$ consists of the spokes with labels $x,y,z$ and the paths
$A-A_yA_x$ and $B-B_xB_z$, each of length eight. Let $a$ be the distance from
$A_x$ to $A_z$ on the first path and $b$ the distance from $B_x$ to $B_y$ on
the second. Their values are given in \eqref{jt:tab:lists}. For instance, in the first
row the first path has the label order $3,2,1,0,8,7,6,5,4$ and the second has
the label order $3,1,4,2,0,7,5,8,6$. The vertex $A_z$ divides the first path
into segments of lengths $a$ and $8-a$ with ends $A_x$ and $A_y$, and $B_y$
divides the second into segments of lengths $b$ and $8-b$ with ends $B_x$ and
$B_z$. Therefore $G-M$ is the union of three internally disjoint paths from
$A_z$ to $B_y$, each containing exactly one of the spokes with labels $x$,
$y$, $z$. Their lengths are
\[
  a+1+b,\qquad (8-a)+1,\qquad 1+(8-b) .
\]
Since $a$ and $b$ are even in every row, all three lengths are odd.
\end{proof}

\subsection{Proofs of the theorem and of the corollary}

\begin{proof}[Proof of \Cref{thm:joint}]
We prove by induction on $n$ that every permutation snark $G$ on $2n$ vertices
other than the Petersen graph has an admissible signed pair. By definition,
such a pair consists of $F$ and $U$ given by matchings $M$ and $L$, a
bipartition of $G-M$ and circuit directions as in the theorem. Since $M$
misses exactly two of the $2n$ vertices, $\abs{M}=n-1$.

Suppose that $G$ has no cyclic $4$-edge cut. By \Cref{thm:matching} there is a
matching $M$ of size $n-1$ such that $G-M$ is bipartite and has a perfect
matching $L$. Choose any bipartition of $G-M$ and any directions of the
circuits of $G-L$. By \Cref{jt:lem:intervals} the graph $G$ is cyclically
$4$-edge-connected, so the resulting signed pair is admissible by
\Cref{jt:lem:cuts}.

Suppose that $G$ has a cyclic $4$-edge cut. Define $D$ and $H$ as above. By
\Cref{jt:lem:H} the graph $H$ is a permutation snark, and it has $2k<2n$
vertices. If $H$ is not the Petersen graph, then it has an admissible signed
pair by induction, and \Cref{jt:lem:extend} gives one for $G$. If $H$ is the
Petersen graph, then \Cref{jt:lem:petersen,jt:lem:threepaths} give an
admissible signed pair of $G$.
\end{proof}

\begin{proof}[Proof of \Cref{jt:cor}]
By \Cref{thm:joint} the signed pair $(F,U)$ is admissible. So the
orientations of $f=F+2U$ and $g=2F-U$ form a Frank pair by
\Cref{jt:lem:local}(iv). The statements on the orientation of $g$ and on the
two colour classes are \Cref{jt:lem:local}(iii).
\end{proof}

\Needspace{5\baselineskip}
\subhd{Formalization}
The \href{https://github.com/gexahedron/graph-puzzles-lean/tree/0e7bb8f4203f84932da84618cc79dd9c1f12d556/GraphPuzzles/FrankPermutation}{Lean proofs} cover
\Cref{thm:frank,thm:matching,thm:joint} and \Cref{cor:oddness,jt:cor}.
The running times are proved only in the paper.

\Needspace{10\baselineskip}
\begingroup
\setlength{\bibsep}{2pt}

\endgroup
\end{document}